%% file: main.tex
\PassOptionsToPackage{hypertexnames=false}{hyperref}
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm,microtype,enumitem,booktabs}
\usepackage[font=small,labelfont=bf]{caption}

\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{RGB}{22,61,102}
\definecolor{pine}{RGB}{17,95,80}
\usepackage[colorlinks,linkcolor=ink,urlcolor=ink,citecolor=pine,linktocpage,bookmarksnumbered,
pdftitle={Dynamical Mordell-Lang on surfaces in characteristic zero},
pdfauthor={Kun He and Wenjie Jian},
pdfsubject={Orbit visits to closed sets on arbitrary quasi-projective surfaces under morphisms}]{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=1.8em,topsep=4pt,itemsep=3pt}
\allowdisplaybreaks[2]
\newcommand{\PP}{\mathbb P}
\newcommand{\A}{\mathbb A}
\newcommand{\G}{\mathbb G_m}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\cO}{\mathcal O}
\newcommand{\cL}{\mathcal L}

\newcommand{\cT}{\mathcal T}
\newcommand{\eps}{\varepsilon}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ang}[2]{\langle #1,#2\rangle}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\supp}{Supp}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Crit}{Crit}
\newcommand{\boundG}{\textup{(G)}}
\newcommand{\boundL}{\textup{(L)}}
\newcommand{\radicalD}{\textup{(D)}}
\title{Dynamical Mordell--Lang on surfaces\\in characteristic zero}
\author{Kun He\\[3pt]\small Renmin University of China\\
\small\href{mailto:hekun2023@ruc.edu.cn}{\texttt{hekun2023@ruc.edu.cn}}
\and Wenjie Jian\\[3pt]\small Beijing Institute of Technology\\
\small\href{mailto:1120233310@bit.edu.cn}{\texttt{1120233310@bit.edu.cn}}}
\date{}
\usepackage{needspace,etoolbox}
\newcommand{\keepstatement}[1]{\BeforeBeginEnvironment{#1}{\Needspace{4\baselineskip}}}
\forcsvlist{\keepstatement}{theorem,lemma,proposition,corollary,definition,remark,restatable}
\pretocmd{\subsection}{\Needspace{7\baselineskip}}{}{}
\pretocmd{\section}{\Needspace{8\baselineskip}}{}{}
\begin{document}
\pagenumbering{roman}
\maketitle
\begin{abstract}
We prove the dynamical Mordell--Lang conjecture for regular self-maps of arbitrary quasi-projective surfaces over fields of characteristic zero.
For every point and closed subset, the visit times form a finite set together with finitely many one-sided arithmetic progressions.
The surface may be singular and the map may contract curves.
We study curves through infinitely many points of a dense orbit by tracing ordered tuples of predecessors and comparing their ramification.
Using the arithmetic and geometric inequalities in OpenAI's preprint on Vojta's conjecture, we control canonical intersections on resolutions and show that only finitely many interior points can carry positive limiting multiplicity.
At periodic points in this finite set we distinguish finite return maps from germs contracting a curve.
In the latter case, dynamics on exceptional divisors and a uniform comparison of truncated branch expansions exclude infinitely many visits to a fixed curve by a dense orbit.
\end{abstract}
\vfill
\begin{center}
\begin{minipage}{0.88\linewidth}
\small\noindent\textbf{AI use and verification.}
OpenAI's Codex assisted with proof development, source comparisons, drafting and revision. Separate AI readers examined the first version. The extensions and their integration in this version were checked in the drafting session. These checks constitute neither human peer review nor formal verification. We use the cited preprint results of OpenAI and, in an alternative argument, Dolce and Tropeano. We have not independently verified their proofs.
\end{minipage}
\end{center}
\vspace{2\baselineskip}
\clearpage
\setcounter{tocdepth}{2}
\tableofcontents
\clearpage
\pagenumbering{arabic}
\input{sections/introduction}
\input{sections/overview}
\input{sections/chains}
\input{sections/collisions}
\input{sections/fibres}
\input{sections/projective}
\input{sections/pcf}
\input{sections/tuples}
\input{sections/open}
\input{sections/rigidity}
\input{sections/volume}
\input{sections/boundary}
\input{sections/local}
\input{sections/hyperbolic}
\input{sections/equal}
\input{sections/canonical}
\input{sections/limitcurve}
\input{sections/reduction}
\input{sections/mass}
\input{sections/support}
\input{sections/isotropic}
\input{sections/finite}
\input{sections/returns}
\input{sections/exceptional}
\input{sections/truncation}
\input{sections/assembly}
\input{sections/conclusion}
\clearpage
\appendix
\input{sections/incidence}
\input{sections/angular}
\clearpage
\begingroup
\raggedright
\bibliographystyle{alpha}
\bibliography{refs}
\endgroup
\end{document}

%% file: sections/introduction.tex
\section{Introduction}

Let $x_n=f^n(x)$ for a morphism $f$ from an algebraic variety to itself.
If $x_u$ belongs to a closed subset $W$ of the target with $f^v(W)\subseteq W$ for some $v>0$, then every $x_{u+iv}$, $i\ge0$, belongs to $W$. The dynamical Mordell--Lang conjecture asks whether this mechanism accounts for all but finitely many visits to any given closed set in characteristic zero. Indeed, a whole progression of visits produces such a $W$ by taking the closure of its points. We use the time formulation, with $\N=\{0,1,\ldots\}$. This is the cyclic formulation in Benedetto et al.\ \cite[\S4.2, Conjecture 4.1]{BG}, with progressions of difference zero recorded separately as singletons. For infinite orbits it agrees with the suborbit formulation of Bell, Ghioca and Tucker \cite[Conjecture 1.2]{BGT}, since the orbit then has no repetitions.

Two examples illustrate the difference between compact and open surfaces. For $f$ on $\PP^2$ given by three forms of degree $d>1$ without common zero, every point has a finite inverse image, and degrees of hypersurfaces multiply by $d$ under pullback. On $\A^2$ the map $(s,t)\mapsto (s,st)$ contracts a line and omits almost all of that same line. Its extension in the given plane coordinates has indeterminacy at infinity. Conversely a morphism on $\PP^2$ need not have a totally invariant line that could serve as the line at infinity in an affine argument. Xie \cite[\S9.1, (1) and (4)]{Xie} singles out endomorphisms of $\PP^2$ of degree at least two and endomorphisms of affine surfaces over $\C$.

\subsection{Main theorem}

Our two inputs from OpenAI \cite[Theorems A and 14.1]{OAI} serve different purposes. The geometric estimate controls curves on surfaces of general type. The arithmetic inequality will also be used on varieties whose canonical class need not be big.

\begin{restatable}{theorem}{surfaceDML}\label{main}
Let $k$ be a field of characteristic zero, let $\Omega/k$ be an algebraically closed extension and let $X$ be a quasi-projective $k$-scheme of finite type of dimension at most two.
For every $k$-morphism $f:X\to X$, point $x\in X(\Omega)$ and closed subset $V\subseteq X_\Omega$, there are a finite set $S\subset\N$ and finitely many pairs $(u_i,v_i)\in\N\times\Z_{>0}$ such that
\begin{equation}\label{times}
              \{n\in\N:f^n(x)\in V\}
                  =S\cup\bigcup_i (u_i+v_i\N).
\end{equation}
\end{restatable}

The map can have positive-dimensional fibres. No smoothness, irreducibility, dominance or polarization assumption is needed. For an integral surface over $\Omega$ with a dense orbit the conclusion says that \emph{every infinite subset of that orbit is dense}. The result is qualitative and concerns morphisms on the given variety. We do not assert it for a rational map merely because a chosen orbit avoids indeterminacy.

\paragraph{What changes on an arbitrary open surface.}
The first version treated projective and affine surfaces and the case of a geometrically integral surface with a nonconstant regular function. The complement of $p=[0:0:1]$ in $\PP^2$ has only constant regular functions by normality. Yet
\[
                 [x:y:z]\longmapsto [x^2:y^2:xz]
\]
is a dominant self-morphism of this complement. It contracts the remaining part of $x=0$, and the directions $x=0$ and $y=0$ give distinct limits at $p$. Thus neither finiteness on the open surface nor regularity on the completion can be assumed. The product $\A^1\times\PP^1$ illustrates another possibility, with a nonconstant function and complete fibres.

We retain the separate proofs for the first classes of surfaces. They are used below when a fibration appears or when a configuration of curves can be contracted projectively. The new case calls for keeping track of curves even after they have become points. A contracted curve still gives a valuation of the target field. We count such valuations together with ordinary prime divisors and recover a finite set of possible centres. This is where using the arithmetic inequality in addition to the geometric one becomes important.

\subsection{Curve bounds used in the proof}

We first record the two surface consequences of the geometric theorem in OpenAI's preprint \cite[Theorem 14.1, Eq.~(14.2)]{OAI}. The genus of an integral curve is the genus of its smooth projective model.

\begin{lemma}[Degree and finiteness bounds]\label{curveinput}
Let $Y$ be a smooth integral projective surface over $\C$ and let $H$ be an ample divisor on $Y$.
\begin{description}[leftmargin=3em,style=multiline,labelwidth=2.5em]
\item[\boundG] If $K_Y$ is big, then for every integer $q\ge0$ there is a constant $M(Y,H,q)$ such that $H\cdot C\le M(Y,H,q)$ for every integral curve $C\subset Y$ of genus at most $q$.
\item[\boundL] Let $D$ be a reduced simple normal crossings divisor with $K_Y+D$ big. There are only finitely many integral curves $C\not\subset D$ whose normalization $\nu:L\to C$ satisfies
\[
                    2g(L)-2+\#\nu^{-1}(D)\le0 .
\]
\end{description}
\end{lemma}
\begin{proof}
For a pair $(Y,D)$ as in \boundL, allowing $D=\varnothing$, OpenAI's theorem gives a proper closed subset $E\subsetneq Y$ and a constant $b>0$, both independent of $C$. If $C\not\subset E$, apply the curve estimate to the composite $L\to C\hookrightarrow Y$. Normalization has degree one onto its image, so
\[
                b\, H\cdot C\le 2g(L)-2+\#\nu^{-1}(D).
\]
The last term counts distinct points on $L$. Two branches at the same boundary point can therefore contribute twice. Since $H\cdot C>0$, every curve in \boundL\ lies in $E$. Each such curve is an irreducible component of $E$ because $Y$ is a surface. This proves finiteness.

For \boundG\ take $D=\varnothing$. Let $M_E$ be the maximum of zero and the $H$-degrees of the curve components of $E$. The inequality gives the asserted bound with
\[
                 M(Y,H,q)=\max\{M_E,(2q-2)/b\}.
\]
This also covers $q=0,1$, when all the curves in question lie in $E$.
\end{proof}

The degree bound \boundG\ suffices for the projective and affine cases and the case of a nonconstant regular function. We use it on fixed surfaces parametrizing tuples of predecessors, and also on a fixed cyclic cover in the multisection argument of \Cref{multi}. For the latter application \boundL\ gives a second proof. Over the multiplicative group there is a third proof using the following stability result of Dolce and Tropeano \cite[Corollary 6.2]{DT}.
\begin{description}[leftmargin=3em,style=multiline,labelwidth=2.5em]
\item[\radicalD] For a complex curve function field $F$, an abelian variety $J/F$ and $u\in F^\times$, there is an integer $M\ge1$ such that for every $n\ge1$,
\[
             J(F(u^{1/n}))=J(F(u^{1/\gcd(n,M)})).
\]
\end{description}
The roots are taken in a fixed algebraic closure. In the arguments for surfaces with a nonconstant regular function the only multisection test requiring one of these estimates is over the multiplicative group.

\paragraph{Arithmetic input.}
For a smooth projective integral variety $M$ over a number field $k$, a very ample class $A$, a positive integer $r$ and rational $\eps>0$, OpenAI \cite[Theorem A, empty divisor]{OAI} gives a proper closed subset $Z$ such that outside $Z$, for $[k(x):k]\le r$,
\begin{equation}\label{arithinput}
 h_{K_M}(x)\le \frac{\log|\operatorname{disc}(k(x))|}{[k(x):\Q]}
                +\eps h_A(x)+O(1).
\end{equation}
The discriminant is absolute. We use logarithmic heights, with any fixed presentations by differences of generated bundles, since bounded changes are harmless. The counting term vanishes. In \Cref{canonical} we specialize a family separately for each of its curves. The exceptional set in \eqref{arithinput} must be chosen on one total space before these specializations.

\subsection{Relation to earlier work}

\paragraph{Interpolation and inverse curves.}
Bell, Ghioca and Tucker \cite[Theorem 1.3]{BGT} prove the conjecture for étale endomorphisms. One can sometimes interpolate even a ramified map if a suitable periodic residue class avoids the ramification. We give a second argument for periodic residues that lie on ramified cycles of divisors. Xie's proof for polynomial maps of the affine plane over $\overline{\Q}$ \cite[Theorem 0.1]{XiePlane} and his extension to $\C$ \cite[Theorem 3.2]{Xie} use the restrictions on inverse curves imposed by integral points. We use that approach, including the idea of detecting a bounded family by incidence \cite[Proposition 8.5]{XiePlane}. We have to allow several boundary components on a fixed model and singularities inside the affine surface. Our treatment of the space of classes uses Boucksom, Favre and Jonsson \cite{BFJ} and the valuation theory of Abboud \cite{Abb}. The local arguments below are given independently of the regularization assertion in \cite[Theorem 12.1(1)]{Abb}.

\paragraph{Products and general coefficients.}
Xie also lists the equal-degree split problem on $\PP^1\times\PP^1$ in \cite[\S9.1(2)]{Xie}. For a split product of an affine curve and a projective curve over $\overline{\Q}$, Xie, Yang and Zheng \cite[Theorem 1.1]{XYZ} obtained the time-set conclusion. Zhang's September 7 preprint \cite[Theorem 1.1]{Zhang} states the split result for products of complex irreducible curves. Mishra's September 14 preprint \cite[Theorems 1.1 and 1.3]{Mishra} states the result for arbitrary endomorphisms of products of smooth projective connected curves and a relative étale extension with smooth projection. We give the two-factor argument needed here. Fakhruddin \cite[Theorem 1.1]{Fak} treats generic endomorphisms of projective space in characteristic zero.

\paragraph{Affine endomorphisms.}
In higher-dimensional affine space one often restricts the map or the target. Yang and Zheng \cite[Definition 1.2 and Theorem 1.3]{YZ} consider dominant maps extending to endomorphisms of the standard projective completion and show periodicity for a curve with infinitely many orbit points when its normalization is $\G$. On December 17, Goel \cite[Theorem A]{Generic} posted a result on very general polynomial maps of affine space of degree at least two in arbitrary dimension. Our dimension restriction permits special coefficients throughout.

\paragraph{Projective structure.}
The structure theorem of Jia, Xie and Zhang \cite[Corollary 1.3]{JXZ} gives the starting point for the projective proof. Here one has to control each given orbit, including one meeting a prescribed ramification curve infinitely often.

\paragraph{Collisions.}
In a second preprint dated December 17, Goel \cite[Theorems A and D]{Goel} treats independent times for curve targets under rational maps of degrees at least two and proves a genus growth statement for pairs of points that first coincide at a prescribed iterate. The inverse-tree, inertia and intermediate-cover argument in the constant case is due to Goel. We develop it for the changing sequence of maps along a moving base point. Our proof uses simultaneous finite-level correspondences and open projections on the inverse limit. We prove the special cases needed here directly. We make no priority claim for the overlapping cases.

\paragraph{Local dynamics.}
We use the spaces of semivaluations of Gignac and Ruggiero \cite{GR}, their description by resolution graphs and their classification results for finite germs. We give the angular estimates in \Cref{angular}, including the passage from a finite graph to the limit. The inverse invariance required of exceptional divisors in the ramified finite case is proved separately in \Cref{finite}. It is specific to a forward invariant boundary containing the branch values.

%% file: sections/overview.tex
\section{Proof strategy and reductions}\label{strategy}

The main question about a dense orbit is whether a single curve can be visited infinitely often. Call an integral curve with this property a \emph{recurrent curve} for the orbit. The adjective always refers to visits, without any assumption on the forward images of the curve. We organize the proof around the following four assertions, all over $\C$ for normal integral surfaces and dominant morphisms with a dense orbit.
\begin{enumerate}[label=\textup{\textbf{\Alph*.}}]
\item On a projective surface there is no recurrent curve (\Cref{proj}).
\item On an affine surface there is no recurrent curve (\Cref{aff}).
\item If the ring of regular functions has transcendence degree one, there is no recurrent curve (\Cref{open}).
\item On a nonprojective surface with only constant regular functions there is no recurrent curve (\Cref{Dmain}).
\end{enumerate}

\begin{proof}[Proof of \Cref{main} from A--D]
Base change to $\Omega$ and take reductions. The schemes, morphism, point and target descend to a finitely generated subfield of $\Omega$ which embeds in $\C$. Each individual membership test is preserved in both directions. We may therefore work over $\C$.

A finite orbit is eventually periodic. Otherwise take the stable value $Z$ of the descending chain of tail closures. We have $\overline{f(Z)}=Z$ by continuity and density of the tail. Each component is dominated by a component and their number is finite, so the closures of the component images give a permutation. Take a power fixing them and split into residue classes, starting sufficiently late. Each resulting orbit lies in a stable component. On a curve the target contains the component or cuts out finitely many points. The same reduction applies to a nondense orbit in an integral surface, since its stable closure has smaller dimension. Every resulting progression is transferred back by an affine change of time with positive integer slope.

We are left with a dominant endomorphism of an integral surface with dense orbit. Its composite with the normalization lifts uniquely to the normalization by dominance. Lift $x$ arbitrarily and pull back $V$ in full. The lifted orbit is dense by dimension. Normalization is finite and preserves quasi-projectivity. On an integral variety every arithmetic subsequence of a dense orbit is dense, since the finitely many forward images of a lower-dimensional closure cannot cover a dense tail. Thus the absence of recurrent curves gives the assertion for every proper target.

Apply A or D if the ring of regular functions consists of constants. Otherwise, by Schröer \cite[Corollary 6.3]{Sch}, the normal surface has a finitely generated normal ring of global functions. Its spectrum has dimension one or two. In dimension one apply C. In dimension two the canonical morphism to the spectrum is dominant and generically finite and intertwines $f$ with the endomorphism induced by pullback. The image orbit is dense and the closure of the image of a proper target has dimension at most one. Apply B on the spectrum.
\end{proof}

\subsection{From visits to coverings}

Write $C_0$ for a recurrent curve. Infinitely many visits admit predecessors on a single component $C_1$ of $f^{-1}C_0$. Iteration gives a chain
\[
             \cdots\longrightarrow C_2\longrightarrow C_1
                                   \longrightarrow C_0 .
\]
All curves are distinct, and the same finitely generated field supplies infinitely many points on each. On the smooth projective models $L_j$ the maps have degrees $k_j$ bounded by the topological degree $\delta$ of $f$. The genera are at most one, so the total ramification per step is at most $2\delta$. On an affine surface the models are rational and have one or two places at infinity. These are strong constraints even for curves of very large degree. A separate argument with the space of divisors rules out bounded degree.

Suppose as a first example that $f^*H\equiv dH$ with $H$ ample and $d>1$. Then
\[
         k_j(H\cdot C_{j-1})=d(H\cdot C_j).
\]
At a new record for the degree, $k_j\ge d+1$. Even for a large fixed $h$ we may choose $d+1$ different points in a general fibre of $L_j\to L_{j-1}$ and lift each $h-1$ further steps. The resulting curve of tuples has bounded genus depending on $h$ and $d$. Its first projection has unbounded degree against $H$. The exclusion of such curves thus depends on the geometry of a \emph{fixed} surface of tuples.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.64cm,>=Latex,thick]
\foreach \y in {-1,0,1}{
\draw[ink,->] (0,\y)--(2,\y);
\draw[ink,dashed,->] (2.15,\y)--(4.4,\y);
\draw[pine,->] (4.6,\y)--(6.6,0);
\foreach \x in {0,2.1,4.5}\fill[ink] (\x,\y) circle(1.9pt);}
\fill[pine] (6.7,0) circle(2pt);
\node at (0,1.7) {$L_{j+h-1}$};
\node at (2.1,1.7) {$L_{j+h-2}$};
\node at (4.5,1.7) {$L_j$};
\node at (6.7,1.7) {$L_{j-1}$};
\draw[<->] (0,-1.6)--node[below] {$h-1$ steps} (4.5,-1.6);
\draw[<->] (4.6,-1.6)--node[below] {one step} (6.7,-1.6);
\end{tikzpicture}
\caption{Three paths for $d=2$. At the penultimate level the three images must still be distinct. Distinctness only at the far left would allow all three paths to pass through one ramified predecessor on the right.}\label{paths}
\end{figure}

\subsection{Ramification on a projective surface}

After the projective structure theorem, the main case has Picard number one. Suppose a critical divisor has infinitely many distinct forward images. At a positive proportion of these images, at most $d$ of the immediate inverse points belong to the postcritical curves. One of the $d+1$ paths in \Cref{paths} must therefore be unramified all the way back over the generic point. Comparing the common endpoint along two paths transfers the ramification on the other path to a projection of the tuple surface.

If that surface is of general type, \boundG\ controls the curves just constructed. Otherwise a nef test class of nonpositive canonical degree leaves only a bounded amount of ramification on a resolution. A difficulty is that much of the pullback of a large divisor may sit over points. We estimate its multiplicities at blowup centres by the drop in arithmetic genus. Near equality in the Hodge index estimate forces the normalized multiplicities for several depths to approach one another. Two fixed functions then have small pole divisors after long pullback. Algebraic independence would make their joint pole class big, forcing a lower bound of the opposite size. Dependence gives an invariant pencil.

One can see the purpose of the multiplicity estimate in the plane with a single blowup. Write $H$ for the class of a line and $E$ for the exceptional curve. A plane curve of degree $m$ with multiplicity $r$ at the centre has strict class $mH-rE$. Its pairing with $H-E$ is $m-r$, which can stay small for large $m$. If the degrees of two such curves both tend to infinity and their pairings with the same test class stay bounded, their multiplicities divided by their degrees both approach one. Subtracting their normalized total transforms then costs little against the test class, even at the exceptional divisor. In \Cref{tuples} the model and number of centres vary with the depth. We control the large multiplicities in squared norm and use the canonical degree to bound the sum of the test coefficients on the remaining centres.

If all critical divisors are preperiodic, the supply of wandering branch values disappears. We instead choose a finite place avoiding certain periodic points. A periodic residue orbit either permits interpolation or approaches a ramified cycle of divisors. In the latter case, compatible limits on the $L_j$ have increasing field degrees. Total ramification is bounded, so the chain eventually becomes unramified at these limits. Intersection orders would then be positive integers decreasing geometrically. This argument does not use the curve bounds of \Cref{curveinput}.

\subsection{Collisions on moving fibres}

With a fibration, let $b$ be the base degree, $a$ the fibre degree and $m_j$ the degree of $L_j$ over the base. Then
\begin{equation}\label{m}
                 k_jm_{j-1}=b m_j,\qquad k_j\le ab .
\end{equation}
If $a\le b$, a record $m_j$ forces a collision of two different base points at the last step. For a nonspecial rational base map a fixed depth of first collisions has only high-genus components. A pair of paths as in \Cref{paths} cannot map to one of these curves with unbounded degree.

The remaining bases often admit an étale lift to a multiplicative group or an elliptic curve. The horizontal curves then give Galois covers over the open base. A collision \emph{within} a fibre gives a graph of a deck transformation. This graph yields a multisection on the surface of fibre collisions. For high-genus collision fibres, \boundL\ bounds the degree of these multisections via a logarithmic fibration argument. This is the only use of \boundL. A fixed cyclic cover ramified at the two missing base points converts this application into one of \boundG. On the elliptic base no marks are necessary. To identify the other fibres one must iterate a rational map $R$ with changing coefficients. The correct composition begins with $R$ followed by $\sigma R$, where $\sigma$ extends pullback by the base map. We twist the entire tower so that the covers at consecutive depths are compatible. Ramification in the tower produces a finite table of orbifold weights, hence an explicit description of the exceptional maps.

For example take $g(t)=t^2$ and $R_t(Y)=Y^2+t$. At the second step the output is $(Y^2+t)^2+t^2$. Over two opposite base values $t,-t$ with $t\ne0$ the first fibre maps differ, but both use the same coefficients from the second step onwards. Even if each of the two fibre orbits has many possible predecessors, the base values already agree. The two questions are therefore different. One concerns the first equality of the base values and the other concerns the first equality of points within a common fibre.

For a complete rational generic fibre, even bounded $m_j$ leaves open the possibility that the second coordinate has arbitrarily large degree. In equal degrees the forward and backward height comparisons are both borderline. We compare the maps above two base points that eventually meet. A uniform bound on the degrees of the resulting correspondences, followed by descent of their common functions, produces a constant quotient. The classical function-field inequality of Vojta detects low-genus components for each fixed relation. Uniformity across the resulting correspondences comes from counting ordered pairs using the genus growth of first collisions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex,thick,x=1.16cm,y=0.75cm]
\node (x) at (0,0) {$x$};
\node (y) at (2,0) {$y$};
\node (v) at (4,0) {$v$};
\node (vv) at (0,-1.7) {$v'$};
\draw[ink] (x)--node[above,font=\small] {$z,w$} (y);
\draw[ink] (y)--node[above,font=\small] {$w,u$} (v);
\draw[ink] (x)--node[left,font=\small] {$z,u$} (vv);
\node (out) at (6,-1.7) {$R_u^{[H]}(v)=R_u^{[H]}(v')$};
\draw[pine,->] (v) -| (out);
\draw[pine,->] (vv) -- (out);
\end{tikzpicture}
\caption{Compatibility of three correspondences in \Cref{rigidity}. Blue edges relate variables above the indicated pairs of base points. The two routes from $x$ to the fibre at $u$ can end at different points $v,v'$. Green arrows indicate that a fixed number $H$ of further fibre steps removes the ambiguity. The genus bound is applied to the three-edge tree, before any endpoints are identified.}\label{treediagram}
\end{figure}

\subsection{Infinity on an affine surface}

A general affine morphism need not act regularly on a projective completion. We keep the affine surface fixed and vary the model at infinity. A place of a curve determines orders on every boundary divisor. Normalized intersection with the curve is a convex combination of at most two such functionals. Individual branches need not have finite norm. Distinct curves nevertheless have nef limits on each fixed model, which yields a norm bound in the completed intersection space.

Write $\lambda$ for the first dynamical degree. Pullback divided by $\sqrt\delta$ preserves the intersection form. When $\lambda^2>\delta$, there are two distinguished directions. Backward accumulation either forces concentration near a single forward eigenvaluation, or contains the pullback eigenclass. In the latter case we approximate this class by actual divisors, controlling their values on branches uniformly. A height inequality then tests both tails of the chain. When $\lambda^2=\delta$, bounded and unbounded normalized growth lead respectively to a compact set of valuations and an invariant isotropic ray. The common local question is how a branch can pass repeatedly through a sequence of boundary centres. We track both its transverse order and its order along the boundary. This also treats branches centred at the same closed point even when their normalized orders tend to a divisorial valuation.

A local example explains the distinction. At a free point of a boundary component $E=(s=0)$ with coefficient one in $H$, take the parametrized branches $s=u^m$, $t=u$. Each branch is centred at the same point $s=t=0$, yet dividing its orders by $m$ gives convergence to $\ord_E$. Indeed, for a fixed nonzero local equation, first factor off its $s$-power. The restriction of the remaining factor to $E$ has some finite order $l$ in $t$. When $m>l$ its order on the branch is exactly $l$. A proof using only a general point of $E$ would miss all these branches. The parameter ratio $w(t)/w(s)=1/m$ and its transformation near a fixed closed centre account for this phenomenon in \Cref{local}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.33\linewidth}p{.39\linewidth}p{.20\linewidth}@{}}
\toprule
Obstruction & Geometric test & Result used\\ \midrule
Wandering critical curve & Fixed-depth tuple surfaces & \boundG\\
Ramified periodic cycle & Local limits on normalizations & None\\
Fibre collisions over an elliptic curve & Degrees of elliptic multisections & \boundG\ or \boundL\\
Fibre collisions over $\G$ & Degrees of two-pointed multisections & \boundG, \boundL\ or \radicalD\\
Affine branches at infinity & Intersection form and orders & None locally\\
Equal degrees on complete fibres & Correspondences over merging base points & None locally\\ \bottomrule
\end{tabular}
\caption{Curve estimates from \Cref{curveinput} and the alternative based on \radicalD. The affine boundary analysis can produce a fibration. For such fibrations the multisection test, when needed, is applied separately from the equal-degree comparison.}\label{inputs}
\end{table}

\subsection{Open surfaces with only constant regular functions}

An ample divisor at infinity measured the whole degree of an affine curve. At the opposite extreme a negative definite boundary can be orthogonal to the limit of the inverse curves. In this case little of the degree is visible at infinity. We use the full intersection space of \Cref{boundary}, including the directions over points of the open surface.

\paragraph{Where the degree goes.}
The reductions in \Cref{reduction} leave $\sqrt\delta<\lambda\le\delta$. In this range \Cref{limitcurve} identifies a single limit $\Xi$ for normalized inverse curves, tested on every fixed blowup. On blowing up a point, the coefficient subtracted from the class is the limiting multiplicity. Each such subtraction raises the canonical intersection by the same amount. The arithmetic bound in \Cref{canonical} therefore controls the \emph{sum} of these coefficients. This is stronger than square summability. It permits a uniform comparison with intersections on one finite model, even for curves chosen after the model.

\paragraph{Which paths contribute.}
For a prime divisor $V$ on any model, take the infimum $m(V)$ of the intersections of its strict transforms with the traces of $\Xi$. A positive value persists under the map on divisorial valuations. In \Cref{masssec} we repeat the construction of \Cref{paths}, now separating paths several steps before their common endpoint. At special fibres some paths merge. The product of ramification index and residue degree bounds how many can use the same valuation. A second calculation bounds the ramification of the coordinate projections independently of the depth. These two counts force finiteness of the forward curve images of critical primes with positive limiting intersection. For example, if five paths have to be distinct before the last step, an extension of ramification index two and residue degree two can account for at most four paths. A second valuation must occur even if all five points have the same centre on the original surface.

\paragraph{Why points matter.}
Above a point $p$ we compute the same measure in two ways. The forward images of contracted curves supply its possible support. The branches of the inverse curves test this support by having to return to a fixed finite list of terminal branches. Together they imply finiteness statements for the exceptional directions and the curves of zero intersection (\Cref{supportsec,isotropic}). The key application is a periodic point reached by a contracted curve. Its return germ can itself contract a curve, or it can be finite.

\paragraph{Local returns.}
In the finite case we extract a particular set of exceptional curves. On the resulting model a ramified return has at most two transverse boundary branches on a smooth cover. Bounded degree of compatible limits on inverse curves controls the direction even when both coordinates contract at the same rate (\Cref{finite,returns}). For a nonfinite germ the lift on an exceptional curve may have indeterminacy at an intermediate step. We prove a statement about just the two endpoints of the iterate. Branches which stay away from the attracting divisor require a different argument. Finitely many Puiseux truncations suffice to compare two hypothetical visits at every subsequent time, even though their required changes of parameter may differ (\Cref{exceptional,truncation}).

\Cref{assembly} puts the alternatives together at one place. In particular, the auxiliary avoidance argument of \Cref{avoid} will only have to be applied to projective varieties. On the open surface itself the inverse limits come from the actual orbit. \Cref{choiceorder} records which choices can be postponed.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{.25\linewidth}p{.37\linewidth}p{.30\linewidth}@{}}
\toprule
Situation & Fixed before choosing the place & Obtained from the orbit later\\
\midrule
Finite ramified return & Exceptional curves, periodic points of their intersections with the target, quotient charts & Compatible limits on normalizations and their bounded field degrees\\[3pt]
Nonfinite return with wandering centre & A starting centre, bad set $S$, and iterate charts up to length $|S|+1$ & Residue period and gaps between successive visits outside $\bar S$\\[3pt]
Infinite skewness & Initial branch, relative precision, finite list of truncations and unit conditions & Two parameters of visits and a separate comparison series for each iterate\\
\bottomrule
\end{tabular}
\caption{Order of choices in the local arguments. The residue period can be arbitrarily large compared with the lengths of the charts prepared in advance. In the last row the comparison series vary, but the precision stays fixed.}\label{choiceorder}
\end{table}

%% file: sections/chains.tex
\section{Inverse curves and integral points}\label{chains}
From now on the ground field is $\C$ unless specified. We work on a normal integral surface $U$ with dominant endomorphism $f$ and dense orbit $(x_n)$. Write $\delta=[\C(U):f^*\C(U)]$. We record what persists on changing the surface and what is uniform over a whole chain.

\paragraph{Changing the system.}
For a generically finite dominant equivariant morphism, a dense orbit projects to a dense orbit. Conversely any lift of the starting point has dense orbit upstairs, since the image of a proper closed set has closure of smaller dimension. For passing up take the full inverse image of the target, and for passing down take the closure of its image. In the latter direction only inclusion of the visit sets is needed. We also use this argument with a generically finite rational map when a tail is in its domain and the intertwining identity holds there. In a fibration over a curve the dense base orbit has no repetitions, so finitely many exceptional base values can always be passed by deleting a prefix. When replacing the dynamical system by a power, choose a residue class retaining infinitely many visits and start the construction again. When using an iterate merely to test a valuation on a given chain, retain that chain and its limit set.

We use Bell--Ghioca--Tucker \cite[Theorem 1.3]{BGT} in the following form. For an étale endomorphism of a complex quasi-projective variety, visits to a closed subset satisfy \eqref{times}. This includes automorphisms of singular varieties. The orbit may also be contained in a proper subvariety of the ambient variety on which the theorem is applied.

\begin{lemma}[One field for a chain]\label{chain}
A recurrent curve $C_0$ extends to distinct recurrent curves $(C_j)_{j\in\Z}$ with $\overline{f(C_j)}=C_{j-1}$. Their smooth projective models $L_j$ and the induced maps $F_j:L_j\to L_{j-1}$ are defined over a single finitely generated field $K/\Q$. Write $S_j$ for the points omitted from $L_j$ by the normalization of $C_j$ in $U$. Then
\[
   2g(L_j)-2+\# S_j\le0,\quad k_j:=\deg F_j\le\delta,\quad
   \deg\operatorname{Ram}(F_j)\le2\delta,\quad F_j^{-1}S_{j-1}\subset S_j .
\]
When all curves are incomplete, after moving the origin sufficiently far in the positive direction, the sets $S_j$ for $j\ge0$ have constant size one or two, and each $F_j$ for $j>0$ gives a bijection on marks with local degree $k_j$ at each mark.
\end{lemma}
\begin{proof}
For positive indices keep nested infinite sets of times $n$ with $x_{n-i}\in C_i$ for $0\le i\le j$. Discard $n<j+1$ and select a component of $f^{-1}C_j$ containing infinitely many corresponding $x_{n-j-1}$. It dominates $C_j$ since the successors are distinct. For negative indices use forward images and take closures. A repetition would trap a tail in a finite union of curves.

Fix a field of definition of the original data including $x$. The $K$-points on each curve are dense, hence the curve descends to $K$ (on each affine chart take the kernel of polynomial evaluation on these points degree by degree). Normalizations have infinitely many $K$-points upon discarding singular points. The Mordell theorem over finitely generated fields gives genus at most one, in the form recalled in \cite[proof of Lemma 4.4]{Pak}. The generic discrete valuation of $C_j$ restricts to a positive multiple of that of $C_{j-1}$. The residue degree is $k_j$, at most $\delta$ by the fundamental inequality. Riemann--Hurwitz gives the ramification bound.

Spread $U,f,x$ over a normal integral finitely generated $\Z$-algebra $R$ with fraction field $K$, localizing so that $x$ is a section and $f$ a morphism on the model. All iterates are sections. Fix one incomplete curve. After further localization its closure is an affine model, since its normalization is a projective curve minus a nonempty finite set and the curve itself is affine. Indeed one can spread an affine presentation and the inverse isomorphisms on the generic fibre. Sections with generic point on the curve factor through its closure. The normalization coordinates at smooth hits are integral over $R$, by spreading their monic equations, and belong to $K$, hence to $R$. These localizations depend on the curve, never on the individual hits.

In positive genus a nonconstant regular function on the punctured normalization now contradicts Lang \cite[Theorem 4]{Lang}. In genus zero with at least three punctures, after a finite extension and localization put three at $0,1,\infty$. The parameter and its complement are units. The units of a normal finitely generated $\Z$-domain form a finitely generated group, by taking orders on the finitely many boundary divisors of a normal projective compactification over $\Z$ and using the number field unit theorem for the kernel. The unit equation \cite[Theorem 1.1]{BS} gives only finitely many points. Finally regularity on the open curves gives the inverse inclusion of marks. Their numbers are nondecreasing with $j$, so equality eventually holds, forcing the asserted local degrees.
\end{proof}

\begin{proposition}[Bounded families]\label{bounded}
For every chain in \Cref{chain}, the degrees of the strict closures of $C_j$, $j\ge0$, on a fixed smooth projective model against an ample divisor are unbounded.
\end{proposition}
The proof in \Cref{inc} uses the incidence divisor on the parameter space of effective divisors. Its key point is that taking images of \emph{all} members through a point remains surjective on the members through its successor, even at exceptional orbit points outside a finite set. Boundedness is independent of the projective model. A rational change of projective coordinates is given by forms of fixed degree, and cancelling common zeros on a normalized curve can only lower the degree. This works away from finitely many exceptional curves, in both directions. A big and nef pullback from a projective completion works as well, by writing a multiple minus an ample class as an effective divisor and excluding its finite support.

\begin{lemma}[Tuples of lifts]\label{tuplebound}
Fix $h,s\ge1$. The smooth projective model of any component dominating $L_{j-1}$ of the $s$-fold fibre product of $L_{j+h-1}$ over $L_{j-1}$ has genus at most $1+(\delta^h+1)\delta^{hs}$. Conditions on distinctness imposed at a general point may be retained by taking the closure of the selected component.
\end{lemma}
\begin{proof}
The composite has degree $t\le\delta^h$ and at most $2t$ branch values. Outside these the product is étale. Each component has degree at most $t^s$, hence ramification degree at most $2t^{s+1}$. Apply Riemann--Hurwitz using $g(L_{j-1})\le1$. Distinctness is open in the fibre product.
\end{proof}

\paragraph{Heights.}
We use absolute logarithmic heights over a fixed finitely generated field with a big polarization in the sense of Moriwaki \cite[Corollary 3.3.5, Proposition 3.3.7 and Theorem 4.3]{Mor}, or ordinary heights over a number field. We recall precisely the rules used. Heights of line bundles add under tensor product up to $O(1)$, and pull back under morphisms up to $O(1)$, by using graph models and the projection formula. An effective divisor has height bounded below off its support. Ample heights are bounded below and have the Northcott property for bounded field degree. For fixed real combinations extend by linearity, using finitely many representatives. The effective lower bound then applies to nonnegative combinations. On a fixed curve, two positive-degree heights have ratio tending to the ratio of degrees along points of unbounded ample height tending to infinity. Indeed rational upper and lower approximations with positive-degree differences give the two inequalities by ampleness. The same argument bounds a degree-zero height by $\eps$ times an ample height plus $O_\eps(1)$ in absolute value.

If $f^*H\sim dH$ for an ample $H$ with $d>1$, the error in $h_H(fx)=d h_H(x)+O(1)$ is uniform also on algebraic points. Predecessors of a fixed point thus have bounded height, and on an infinite forward orbit $h_H(x_n)\asymp d^n$ for large $n$. Indeed the limit of $d^{-n}h_H(x_n)$ exists by summing a geometric series and a zero limit would imply bounded height. These rules will only be applied on projective models where the relevant maps are morphisms, or on a resolved graph with the points explicitly lifted.

%% file: sections/collisions.tex
\section{First collisions for a semilinear sequence}\label{coll}

Let $K$ be an algebraically closed field of characteristic zero, $\sigma$ an automorphism and $R\in K(Y)$ of degree $a\ge2$. We will use either constant coefficients with $\sigma=1$, or $K=\overline{\C(B)}$ for a smooth projective curve $B$, with $\sigma$ extending pullback by a nonconstant $g:B\to B$. Such an extension is onto because the image of the function field has finite index. Write
\[
 R^{[0]}=\id,\qquad R^{[n]}=\sigma^{n-1}R\circ\cdots\circ\sigma R\circ R,
 \qquad \tau(z)=\sigma^{-1}(R(z)).
\]
Here $\sigma R$ acts on coefficients and $\tau$ is only a set map. Let $D_n$ be the reduced closure of
\[
 R^{[n]}(x)=R^{[n]}(y),\qquad R^{[n-1]}(x)\ne R^{[n-1]}(y)
\]
in $(\PP^1)^2$. Its components project finitely onto both lines with the same degree, denoted $p(C)$.

\begin{theorem}[Semilinear first collisions]\label{goel}
Either there exist $h\ge1$ and $\eta>0$ such that for all $n\ge h$ and every component $C$ of $D_n$,
\begin{equation}\label{genusgrowth}
                 2g(C)-2\ge\eta a^n p(C),
\end{equation}
or there is a function $\nu:\PP^1(K)\to\Z_{\ge1}\cup\{\infty\}$ equal to one except at finitely many points and satisfying
\begin{equation}\label{weight}
                    \nu(\tau z)=e_R(z)\nu(z).
\end{equation}
Here $e_R$ is the local degree and positive multiples of $\infty$ are $\infty$.
\end{theorem}

The constant case and the method with inertia on the inverse tree are due to Goel \cite[Theorem D and \S\S2--6]{Goel}. We give the argument, including the compatibility of the changes of coefficients. If every component at some depth $h$ has genus at least two, apply $R^{[n-h]}$ on both coordinates. The image is a component $C'$ of $\sigma^{n-h}D_h$ and the degree $u$ satisfies $u p(C')=a^{n-h}p(C)$. Riemann--Hurwitz proves \eqref{genusgrowth} with the minimum of $(2g(C')-2)/(a^h p(C'))$ at depth $h$. We henceforth assume a component of genus at most one at every depth.

\subsection{Compatible covers and simultaneous edges}

Twist the equations at depth $n$ by $\sigma^{-n}$. Put $R_i=\sigma^{-i}R$ and $H_n=R_1\circ\cdots\circ R_n$. Now $H_{n+1}=H_n\circ R_{n+1}$. The inequality defining first collision tests the composition starting with index $2$. The maps $(R_{n+1},R_{n+1})$ send low-genus components onto low-genus components one level earlier. Finite branching gives compatible choices $C_n$ of such components at all depths.

Use the geometric generic fibre $T_N$ of $H_N$, with $a^N$ leaves, arranged as a rooted tree by the intervening covers. The Galois groups of the normal closures act transitively, with surjective restriction maps. Write $G$ and $T$ for the inverse limits of the groups and leaf sets. For $0\le i<N$ put an oriented edge between leaves when the ordered pair belongs to
\[
                              \sigma^{-i}C_{N-i}.
\]
The endpoints agree for the first $i$ edges from the root and differ at the next one. This is one orbit $E_{i,N}$ of size $a^N p(C_{N-i})$, since the indicated irreducible curve is a component of the fibre product over the root line. Projection onto the preceding level preserves this definition for $i<N-1$, since $R_N=\sigma^{-i}R_{N-i}$, and is surjective with equal fibre sizes by transitivity. The limit $E_i$ is a transitive compact $G$-space by compactness. Both projections to $T$ are open surjections because they are maps of homogeneous spaces of a compact group induced by inclusions of closed stabilizers.

From any path we can reach paths with at least $2^h$ different prefixes of length $h$. At step $i=0,\ldots,h-1$, stay or take an $E_i$ edge. The choice changes the next letter and later moves preserve it. The same lower bound holds for each connected component of the undirected graph at level $h$ using all the indicated edge sets.

\subsection{Inertia and reciprocal lengths}

Fix a point $b$ of the root line. Choose compatible inertia generators using a prolongation of its valuation and compatible roots of unity. Write $l_N(x)$ for the length of the cycle of a leaf $x$. A cycle corresponds to a point $z$ above $b$ with length $e_{H_N}(z)$. Relabel $z$ by $w=\sigma^N z$. Then
\[
      H_N(z)=\tau^N(w),\qquad
      e_{H_N}(z)=\prod_{j=0}^{N-1} e_R(\tau^j w).
\]
Parent labels are obtained by $\tau$. For a fixed prefix of length $N$ labelled $w$, the $a^r$ continuations have labels $v$ with $\tau^r v=w$, each occurring with multiplicity $\prod_{j<r}e_R(\tau^j v)$. Their lengths are the old length multiplied by this multiplicity. Indeed a cycle of length $lm$ over a cycle of length $l$ visits each of its leaves $m$ times, as is seen from the local parameter maps given by $m$th and $l$th powers. This use of inertia involves only the algebraic covers $H_N$.

For an edge $(x,y)$ let $l=l_N(x)$, $l'=l_N(y)$ and $M=\lcm(l,l')$. The edge cycle has length $M$. Its contributions to ramification of the two projections add to $M/l+M/l'-2$. Each projection has total ramification at most $2p(C_{N-i})$. Summing over cycles yields
\[
       \frac1{|E_{i,N}|}\sum_{(x,y)\in E_{i,N}}|1/l_N(x)-1/l_N(y)|
                       \le4a^{-N}.
\]
Use the compatible uniform probabilities on $T$ and $E_i$. Both marginals on $T$ are uniform, nonempty open sets have positive measure and paths have measure zero. The reciprocals decrease along paths. Their limit $h_b$ satisfies
\begin{equation}\label{edge}
                  h_b(x)=h_b(y)\quad\text{almost everywhere on }E_i
\end{equation}
by bounded convergence.

Let $P$ be the union of the strictly positive forward images under $\tau$ of the critical points of $R$, and $S$ the union of cycles containing a critical point. For $b\notin S$ lengths are bounded by $D=\prod_{c\in\Crit R}e_R(c)$, since a critical point cannot recur. At a given level at most $J$ geometric labels in $P$ can lead to $b$, for a constant $J$ independent of $b$ and the level, since each infinite critical orbit contributes at most one and the finite orbits have bounded total size. At most $JD$ prefixes remain in $P$ at that level. After leaving $P$ the lengths are constant on all continuations. Thus at most $JD$ infinite paths never leave.

Call a path exceptional here if $h_b$ is not almost everywhere constant in any neighbourhood of it. There are only finitely many. If $(x,y)\in E_i$ and $h_b=c$ almost everywhere near $y$ on $V$, project $E_i\cap(T\times V)$ onto the first factor. The result is an open neighbourhood of $x$. Any cylinder in it that has left $P$ has value $c$, since a different value would contradict \eqref{edge} on a nonempty open set of edges using the second marginal. Such cylinders cover the neighbourhood except for finitely many paths. Thus exceptionality propagates along edges in either direction, impossible by the $2^h$ prefix bound. We obtain a locally constant representative, unique by full support, invariant on every edge and determined by a finite prefix by compactness.

Take $2^h>JD$. If a critical orbit were infinite, a sufficiently late point $b$ on it would avoid the first $h$ sets of branch values. At depth $h$ all lengths are one. At some later level a nonempty cylinder has limiting reciprocal strictly below one. Edge invariance gives at least $2^h$ prefixes of length $h$ admitting this value, whereas at most $JD$ have not left $P$. Thus $P$ is finite.

There is now a uniform prefix length $l$ for $b\notin S$, since outside $P$ all lengths are one. For $w$ whose forward orbit avoids $S$, fix a length-$l$ prefix at $b=\tau^l w$ labelled $w$. The continuation rule implies that the eventual length of a random inverse path from $w$ is almost surely a single integer $\nu(w)$. It equals one outside $P$. Conditioning on each possible first step of positive probability gives \eqref{weight} on this set.

\subsection{Critical cycles and an intermediate cover}

It remains to show $\tau^{-1}S=S$. Otherwise a point of $S$ has infinite backward orbit, since a finite complete backward orbit of a cycle is permuted by the map. Choose three distinct points eventually entering $S$, and take $h$ large enough that these and every point in $P$ eventually entering $S$ have done so by $h$.

At level $n>h$ mark each leaf over $b$ with label $z$ as follows, writing $e$ for its cycle length. If $b\notin S$, give it $e\nu(z)$ when $z$ avoids $S$ forwards and $e$ otherwise. In the latter case $z\notin P$. These marks are the reciprocals of the almost sure limits on the cylinders and are constant along edges by \eqref{edge}.

For $b\in S$, let $L_n(b)$ be the product of the local degrees going $n$ steps back around that cycle. Mark the leaf by $\infty$ if $e\ge L_n(b)/a^h$, and by $e$ otherwise. If $z$ first enters the cycle after $j$ steps, then
\[
                 L_{n-j}(b)\le e\le D L_{n-j}(b).
\]
All $j\le h$ yield infinite marks. Conversely an infinite mark on a cycle of length $s$ implies $2^{\lfloor j/s\rfloor}\le D a^h$, so only a bounded number of \emph{geometric points} receive infinite marks, uniformly in $n$. Finite marks here come from $z\notin P$ and lengths remain constant. The lengths on an infinitely marked cylinder stay above or at the threshold. Thus \eqref{edge} on each positive-measure edge cylinder again forces equality of marks.

Use the partition of $T_n$ into components for all edge sets together. This partition is invariant under monodromy and independent of $b$. The stabilizer of a leaf lies in that of its block, which acts transitively on the block. The intermediate field gives
\[
       H_n=U_n\circ V_n,\qquad q_n=\deg V_n\ge2^n,
\]
with intermediate curve rational since dominated by a line. For a point $u$ over $b$ on the intermediate line, inertia traverses a cycle of blocks. Every leaf cycle over $u$ meets all blocks in this cycle. Its common mark divided by $e_{U_n}(u)$ defines an integer or infinity $m(u)$. We have $e_{V_n}(z')\le m(V_n z')$ at every point $z'$ on the source line, with equality for finite marks whose relabelled point lies outside $P$. The function $m$ is one off a finite set. With $1/\infty=0$, put
\[
        D'_n=\sum_{z'}\left(1-\frac{e_{V_n}(z')}{m(V_n z')}\right).
\]
The three selected labels give $D'_n\ge3$, while finiteness of $P$ and the geometric point bound give $D'_n=O(1)$. Riemann--Hurwitz yields
\[
          q_n\left(2-\sum_u(1-1/m(u))\right)=2-D'_n .
\]
The expression in parentheses cannot approach zero from below. With at least five nontrivial weights it is at most $-1/2$, with four its negative values are at most $-1/6$, and with three the closest negative value is $-1/42$ from $(2,3,7)$, by ordering the weights and testing first weights $2,3,\ge4$. This contradiction proves complete invariance. Setting $\nu=\infty$ on $S$ finishes the proof of \Cref{goel}.

\subsection{Coordinates for the weight table}\label{types}

Summing \eqref{weight} in the form
$1-1/\nu(z)=1-e_R(z)/\nu(\tau z)$ and using total ramification $2a-2$ gives $\sum(1-1/\nu)=2$. Ordering the weights as above gives precisely
\[
 (\infty,\infty),\quad (2,2,\infty),\quad
 (2,2,2,2),\quad(3,3,3),\quad(2,4,4),\quad(2,3,6).
\]
The alternatives in \Cref{goel} are disjoint. At $R^{[n]}(x)=R^{[n]}(y)$ with local degrees $u,v$, one has $u\nu(x)=v\nu(y)$. The ramification index over $x$ on a normalized branch is $v/\gcd(u,v)$, dividing $\nu(x)$ when finite. Summing gives $2g(C)-2\le p(C)(-2+\sum(1-1/\nu))=0$.

For constant coefficients call a map \emph{special} if it admits the table. We spell out the coordinate descriptions, including the varying-coefficient case. For that case put $K_0=\C(B)$, assume $R\in K_0(Y)$ and $\sigma|_{K_0}=g^*$, and set $b=\deg g$.

\paragraph{Infinite weights.}
The source marks of infinite weight map onto their $\sigma$-transforms with full local degree. For two such marks choose $L$ taking $0,\infty$ to them over the extension $K'$ generated by the two marks. Then $\sigma K'\subset K'$ and
\[
                     (\sigma L)^{-1} R L=\lambda Y^{\pm a}
                     \quad(\lambda\in K'^\times).
\]
For one such mark normalize it to $\infty$ and the two others to $\pm1$ with a source coordinate $L$ and target coordinate $\sigma L$. The resulting polynomial $Q$ satisfies $Q^2-1=(Y^2-1)A^2$ because the odd zeros are exactly $\pm1$, both simple. Substituting $Y=(v+v^{-1})/2$ gives two Laurent factors $Q\pm (v-v^{-1})A/2$ of product one interchanged by $v\mapsto v^{-1}$. Hence $Q=\pm T_a$, where $T_a((v+v^{-1})/2)=(v^a+v^{-a})/2$. In this case $K'=K_0(L)$ satisfies $\sigma K'\subset K'$ since $RL=(\sigma L)Q$ determines $\sigma L$ uniquely by surjectivity of $Q$. Here and below coordinates of a projective matrix mean its entry ratios. For a polynomial $R$, infinity necessarily has infinite weight by \eqref{weight}, and in the two-mark case the other point is the unique finite totally ramified point, defined over $K_0$.

\paragraph{Finite weights.}
Let $m$ be their least common multiple. Choose $A(Y)$ with $\ord_z A\equiv m/\nu(z)\pmod m$ by multiplying the linear factors at the marks in a chart with no mark at infinity. The exponents sum to a multiple of $m$. The smooth model $E$ of $W^m=A(Y)$ is connected because some weight is $m$, and has genus one by Riemann--Hurwitz. The divisor of $(\sigma A)(R)/A$ is divisible by $m$ by \eqref{weight}, so the ratio is an $m$th power on the line. Thus $R$ lifts to an isogeny up to translation $E\to\sigma E$ commuting with the deck generator $W\mapsto\zeta_m W$.

For $b>1$ the invariant $j(E)$ is constant. In fact the geometric height of an algebraic function is its pole degree on a finite defining cover divided by the degree of the cover. Passing to a common extension and using $[K_0:\sigma K_0]=b$ gives $h(\sigma u)=b h(u)$. Isogenous elliptic curves have equal geometric $j$-heights. Factor out the largest full multiplication subgroup of the kernel, leaving a cyclic isogeny of degree $N$. The two $j$-functions on $X_0(N)$ have equal degrees by duality \cite[Theorem 6.1 and \S8]{MF}. Pull back to a common defining curve, or observe that both are constant for a constant modular point. Hence $h(j)=b h(j)$. The same constancy is automatic in the constant-coefficient case.

In the constant case or for $b>1$, choose as origin a point above a weight $m$ and identify $E$ with a constant elliptic curve, using the twisted identification on the target. The deck generator is a nonidentity constant origin-preserving automorphism $\alpha$. A homomorphism of fixed positive degree between constant elliptic curves is constant, since its kernel lies in a fixed torsion group and there are finitely many origin-preserving identifications of the quotient. The translation term is fixed by $\alpha$, hence constant as well. Taking the quotient by $\alpha$ gives $RL=(\sigma L)Q$ with constant $Q$, and again $K_0(L)$ is stable under $\sigma$.

Thus constant special maps are power maps up to scaling and inversion, signed Chebyshev maps and elliptic quotients (Lattès maps), up to fractional linear conjugacy. For variable coefficients every finite extension just constructed with $\sigma K'\subset K'$ corresponds to a finite base cover carrying a lift of $g$ of degree $b$, by the tower formula. For degree-one bases we will only use the polynomial classification or handle complete fibres separately.

%% file: sections/fibres.tex
\section{Bounding horizontal degrees}\label{horizontal}

Suppose $t:U\to B^\circ$ is dominant onto a smooth curve with smooth completion $B$, the geometric generic fibre is integral, and $tf=gt$ with $\deg g=b\ge1$. Let $a$ be the degree on the generic fibre, so $\delta=ab$. Under a recurrent orbit all $C_j$ are horizontal because the base orbit has no repetitions. Write $m_j=\deg(L_j/B)$. Comparing degrees gives \eqref{m}. We give two complementary bounds for $m_j$.

\paragraph{Base changes.}
A finite cover $B'\to B$ carrying a lift $g'$ can be used over the full inverse image of $B^\circ$ provided it is forward invariant. Normalize the fibre product. It is finite surjective over $U$ and integral since the morphism to the smooth base curve is flat by torsion freeness, with geometrically integral generic fibre. The product map lifts to the normalization by dominance. A lifted initial point gives a dense orbit, and a component of the inverse target is recurrent if the original target is. All arguments in generic coordinates take place after discarding finitely many base values. Over a punctured base preserved with its full inverse image, a lift preserves the inverse puncture set in the same way. If this set is nonempty and $b>1$, Riemann--Hurwitz forces $B'$ rational with at most two punctures. The same holds for an infinite-order base automorphism, since an elliptic automorphism preserving a nonempty finite set has finite order.

\begin{lemma}[Different base values]\label{basecollision}
If $B=\PP^1$, $g$ is nonspecial of degree $b>1$ and $a\le b$, the $m_j$ for $j\ge0$ are bounded.
\end{lemma}
\begin{proof}
At a strict record $j>0$ we have $k_j>b\ge a$. Two predecessors of a general point have different base values, since at any one base value the fibre degree is $a$. Take the depth $h$ of \Cref{goel} for $g$ and lift the pair a further $h-1$ steps. The corresponding component in \Cref{tuplebound} has bounded genus and maps onto a component of $D_h$ for $g$, since the base points are distinct immediately before merging. Its degree over the first base line is at least $m_{j+h-1}\ge m_j/b^{h-1}$. This is bounded by Riemann--Hurwitz applied to the fixed finite list of curves of genus at least two, ruling out arbitrarily large records.
\end{proof}

\subsection{Low-genus multisections}

\begin{lemma}\label{multi}
Let $B^\circ=B$ be an elliptic curve or $B^\circ=\G$ in $B=\PP^1$. Let $p:Y\to B$ be a dominant morphism from an integral projective surface. Suppose every component of the geometric generic fibre has genus at least two. The degree over $B$ of each integral multisection with normalization $L$ and
\[
                    2g(L)-2+\#(L\to B)^{-1}(B\setminus B^\circ)\le0
\]
is bounded by a constant depending only on $p,B^\circ$. We give proofs using \boundL\ and \boundG\ for both bases and an alternative using \radicalD\ for $\G$.
\end{lemma}
\begin{proof}
Resolve $Y$ with simple normal crossings boundary over the punctures, counting the finitely many excluded curves separately. Write $U'=p^{-1}B^\circ$. Every multisection in question is over the open base a connected étale cover on normalization, an isogeny after choosing origins or a power map after scaling. This follows from Riemann--Hurwitz and the count of punctures.

Apply Stein factorization to $p$. The intermediate curve over the open base has nonnegative logarithmic Kodaira dimension by logarithmic Riemann--Hurwitz. Kawamata's addition theorem for curve fibres \cite[Theorem 6.3]{FujAdd} gives $\bar\kappa(U')\ge1$. When it is two, \boundL\ gives finiteness. When it is one the log surface minimal model and semi-ampleness theorem \cite[Theorem 1.1]{Fuj} gives a morphism $q:Y\to D$ with connected general fibre of log canonical degree zero. Indeed compose the contractions with the semi-ample fibration and take Stein factorization. A general fibre avoids the finitely many contraction images. Its open part is elliptic or a twice punctured line. It maps nontrivially to $B$, since otherwise $p$ factors through $q$ and its generic components have genus at most one. It therefore maps finite étale to $B^\circ$.

After shrinking $D$ to $D^0$, the map $(p,q)$ over $B^\circ\times D^0$ is finite étale. It is proper by base change from the projective map, and the images in $D$ of the bad loci are constructible and miss the generic point. A fixed multiplication cover $\beta:B_1^\circ\to B^\circ$ kills the permutation monodromy of the first factor, for instance by taking multiplication by the factorial of the covering degree. By the product fundamental group and Riemann existence \cite[Theorem 3.4]{LEC}, the pullback is a disjoint union of $B_1^\circ\times D_i^0$ for finite étale $D_i^0\to D^0$. The smooth completions of $D_i^0$ have genus at least two, as they complete open subsets of the geometric generic fibre over $B_1^\circ$.

Exclude the finitely many curves entirely outside this open set. Each connected component of a pulled-back normalized multisection has genus at most one on completion. It maps constantly to the completed $D_i^0$, so is a section generically, by generic injectivity of normalization on the original curve and its base change. There are at most $\deg\beta$ components since all cover the original open curve. This proves the bound.

\paragraph{Removing the marks by a fixed cover.}
Here is a separate proof of the general-type step using \boundG\ of \Cref{curveinput}. On the elliptic base the boundary is empty, and an ample degree bound controls degree over the base by comparison with the pullback of a point. For $\G$ write $A=[0]+[\infty]$, $D=(p^*A)_{\rm red}$. Choose a fixed $r$ so large that $K_Y+D-p^*A/r$ is big, by openness. Make the base change $t=s^r$, and on each dominating component take a smooth projective resolution $Y'$ with simple normal crossings boundary $D'$ lying over $A$, leaving the smooth open pullback unchanged. Write $\pi:Y'\to Y$ and $p':Y'\to\PP^1_s$ for the projections. Pullback of logarithmic differentials is regular into logarithmic differentials because a local boundary equation pulls back to a unit times a monomial in boundary parameters. Its determinant is generically nonzero in characteristic zero. Thus
\[
 K_{Y'}+D'\ \ge\ \pi^*(K_Y+D),\qquad
 D'\le (p')^*A=\pi^*p^*A/r
\]
with the first inequality up to linear equivalence. In particular $K_{Y'}$ is big. Over the torus the base change is étale. A multisection parametrized on normalization by $t=u^m$ pulls back to curves with function fields given by the components of $u^m=s^r$. They are rational of degree $m/\gcd(m,r)\ge m/r$ over the new base, since generic injectivity is preserved by base change. Apply \boundG\ with genus zero on the finitely many fixed $Y'$ and compare ample degrees with the pullback of a point as before.

\paragraph{Radical extensions.}
For the alternative with $B^\circ=\G$ put $K_0=\C(t)$. The residue field of the generic point of the multisection is exactly $K_m=\C(t^{1/m})$ for $m=\deg(L/B)$. Take a fixed finite $F/K_0$ defining all smooth generic components and a base point on each. After resolving $Y$ the generic fibre is smooth. An embedding of the residue field gives a point $P$ on one such component with $F(P)=FK_m$. Abel--Jacobi embeds it as a closed subcurve of its Jacobian $J_i$ without changing this field. By \radicalD\ with $u=t$, we have $F(P)\subset F(t^{1/\gcd(m,M_i)})$. Hence $m\le[F:K_0]\max_i M_i$.
\end{proof}

\begin{proposition}[Equal base values]\label{deck}
In the two open bases of \Cref{multi}, suppose that $g$ preserves the open base with full inverse image, the generic fibre has rational coordinate $y$, and $a\ge2$. If the fibre map satisfies \eqref{genusgrowth}, the horizontal degrees are bounded.
\end{proposition}
\begin{proof}
For the elliptic base $L_j\to B$ is an isogeny up to translation. For $\G$ the zeros and poles of $t$ are among the marks in \Cref{chain}, so $t=u^{m_j}$ in suitable coordinates. Both open covers are Galois. Form the closure of the depth-$h$ fibre collision relation in a projective product over $B$, retaining only the components dominant over the base. Each surface component has geometric generic components of genus at least two. A pair of points of $C_j$ over the same general base value first merging at step $h$ gives a graph of a deck transformation of $L_j/B$ in this relation. Indeed the self-product of the open normalized cover is a union of these graphs. The image multisection is birational to $L_j$, since its first point recovers the generic point of $C_j$. Thus $m_j\le M$ by \Cref{multi}, enlarging $M$ for any lower-dimensional components.

If $j>0$ and $m_j>M$, take the last $i<j$ with $m_i\le M$, or $i=0$ if none. Among predecessors on $L_j$ of a general point of $L_i$, at most $b^{j-i}$ different base values occur. Within one such fibre every pair merges by step $h-1$, since otherwise the last $h$ steps up to first coincidence would give a forbidden pair at a level strictly above $i$. There are at most $a^{h-1}$ points there, also when $j-i<h$. By \eqref{m},
\[
                 b^{j-i}m_j/m_i\le b^{j-i}a^{h-1}.
\]
Thus $m_j\le a^{h-1}\max(M,m_0)$ without assuming monotonicity. At each use the general point need only avoid the bad values and singularities for the finite segment under consideration.
\end{proof}

\subsection{Products and monomials}

\begin{corollary}\label{split}
For a product of two nonconstant self-maps of curves each of which is a projective line or an elliptic curve, \eqref{times} holds without using the curve bounds of Section~1.
\end{corollary}
\begin{proof}
It suffices to exclude a recurrent curve for a dense orbit. Both coordinate orbits are infinite. For unequal degrees the heights cannot remain comparable along a subsequence. On a line a degree-one map gives at most linear growth by the height of a matrix product. On an elliptic curve an automorphism becomes a translation after a power and gives at most quadratic growth by the quadratic height (equivalently use the parallelogram identity for a symmetric height with bounded error and sum second differences). In degree $d>1$ the growth is comparable to $d^n$, on the elliptic curve by choosing a fixed point as origin and a symmetric polarization, taking a multiple to remove any torsion difference. A recurrent curve would dominate both factors, so the two heights on it are comparable.

For equal degree one use étaleness. For equal $d>1$ a product ample class pulls back numerically to $d$ times itself. Therefore $H\cdot C_j$ and $m_j$ are proportional by \eqref{m} and the projection formula. A nonspecial line factor contradicts \Cref{basecollision,bounded}. Otherwise the descriptions in \Cref{types} lift the action to the product of elliptic curves and power maps on lines. The lifted dense orbit misses zero and infinity on the power factors. On the resulting product of group curves the maps are étale, so \cite[Theorem 1.3]{BGT} applies.
\end{proof}

One cannot discard a varying multiplier in a monomial by conjugating each fibre separately. We give the compatibility calculation used below.
\begin{lemma}\label{mono}
Suppose on generic coordinates the map is
$(t,z)\mapsto(g(t),\lambda(t)z^a)$ with $a>1$ and a nonzero rational function $\lambda$. There is no recurrent curve for a dense orbit in either of the following cases:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the base is $\G$, with $g(t)=ct^{\pm b}$,
\item the base is $\A^1$, $g$ is a nonspecial polynomial and $a=b>1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Take a chain. Neither invariant section $0,\infty$ can contain a late orbit point on the good tail. On $L_j$ put
\[
       w_j(p)=\frac{\ord_p z_j}{e_p(t_j)},\qquad c_\xi=\ord_\xi\lambda ,
\]
where subscripts on coordinates denote restrictions. The identity on divisors and $t_{j-1}F_j=g t_j$ give, for $t_j(p)=\xi$ in the open base,
\[
         w_j(p)=\frac{e_\xi(g)w_{j-1}(F_j p)-c_\xi}{a}.
\]
In (a) these orders are integers and $e_\xi(g)=1$. In (b) denominators are bounded by a fixed $M$ by \Cref{basecollision}. At most one finite point is totally ramified for a polynomial, and it cannot be fixed here since that would give a power map. Thus $e_\xi(g^n)/a^n\le(1-1/a)^{\lfloor n/2\rfloor}$ in (b). Iteration gives uniform convergence to
\[
                   w(\xi)=-\sum_{i\ge0}
                   e_\xi(g^i)c_{g^i\xi}/a^{i+1}.
\]
Indeed the initial term is bounded by $\max|w_0|\,e_\xi(g^j)/a^j$, and the tail by the corresponding geometric sum times $\max |c_\xi|/a$. Bounded denominators separate distinct values by at least $1/M^2$ (use $M=1$ in (a)). Comparing all later levels over each $\xi$ proves exact stabilization uniformly. One level shows finite support. Choose $H(t)$ with orders $M!\,w(\xi)$ at all open points by multiplying powers of linear factors. In $v=z^{M!}/H(t)$ the multiplier $\lambda^{M!}H^a/(H\circ g)$ has no zeros or poles there. It is a Laurent unit in (a), giving an étale torus map, and constant in (b), giving a split map. The change is generically finite on a good tail, so \cite[Theorem 1.3]{BGT} or \Cref{split} gives the contradiction.
\end{proof}

%% file: sections/projective.tex
\section{Projective surfaces and pencils}\label{proj}

We first dispatch the cases with a curve coordinate. The main issue for a rational pencil is that its members on the original surface need not be Cartier. The normalized graph supplies both a morphism to the base and a marked point on the geometric generic fibre. The two sections following this one show how ramification either produces such a pencil or gives a contradiction directly.

\begin{theorem}\label{A}
A dominant endomorphism of a normal integral projective surface with a dense orbit has no recurrent curve for that orbit.
\end{theorem}
\begin{proof}[Proof using \Cref{ruled,pencil,pcfthm,wandering}]
The endomorphism is surjective by properness and finite. Indeed pullback on numerical Cartier classes is injective by testing against a curve dominating each target curve, hence surjective. A contracted curve would have zero intersection with every class, contradicting ampleness. An automorphism is covered by \cite[Theorem 1.3]{BGT}. Otherwise apply Jia--Xie--Zhang \cite[Corollary 1.3]{JXZ}, after a power.
\begin{enumerate}
\item An invariant nonconstant rational function contradicts density because all visits to its domain after the first have the same value, by the rational identities for every iterate evaluated where both sides are defined.
\item A generically finite surjective equivariant lift to an abelian surface or a projective line bundle over an elliptic curve is dominant by dimension. On an abelian surface it is a translated isogeny, hence étale. For the bundle use \Cref{ruled}.
\item Descent through a generically finite surjective morphism to a split map of $\PP^1\times\PP^1$ is covered by \Cref{split}.
\item The remaining descent is by a birational morphism to a normal rational projective surface $X$ with rational singularities and Picard number one. Such a surface is $\Q$-factorial \cite[Remark 3.6]{Fuj}. Numerical equivalence of Cartier divisors implies linear equivalence by pulling back to a smooth rational resolution. There the blowup description gives the assertion, and normality makes pullback injective. The induced map still has degree $>1$. It acts on the numerical divisor lattice by an integer $d>1$ with $d^2=\delta$. Thus $f^*H\sim dH$ for a very ample $H$. Apply \Cref{pcfthm} if the critical curves are all preperiodic. Otherwise \Cref{wandering} forces an invariant pencil for a power in the presence of a recurrent curve, and \Cref{pencil} excludes it.
\end{enumerate}
The changes here are equivariant morphisms, so the dense-orbit reductions of \Cref{chains} apply to each.
\end{proof}

\subsection{A marked generic fibre}

\begin{lemma}\label{marked}
Let $Z$ be normal projective with a finite endomorphism $F$ satisfying $F^*H\equiv dH$ for an ample $H$, $d>1$. Suppose it covers a degree-$d$ map $g$ of a smooth projective curve $B$, with geometrically integral generic fibre a projective line and a section whose full inverse image on the generic fibre is itself. There is no recurrent curve for a dense orbit.
\end{lemma}
\begin{proof}
The fibre degree is $d$ and the fibre map in the coordinate with pole at the section is polynomial. By \eqref{m} and numerical polarization the ratio $(H\cdot C_j)/m_j$ is constant, so $m_j$ is unbounded by \Cref{bounded}. The base has genus zero or one. A nonspecial line map is impossible by \Cref{basecollision}. Otherwise we may pass by \Cref{types} to an elliptic base or a power map on a line. The pulled-back ample class is still a numerical polarization. In the power case the dense base orbit stays in $\G$ and the chain may be formed on its inverse image. Taking closures restores the same degree equations. Apply \Cref{bounded} again to the new chain. The section remains marked.

Apply \Cref{goel}. The high-genus alternative contradicts \Cref{deck}. The Chebyshev alternative gives a split map after a finite base cover with a lift. This base again has genus at most one and \Cref{split} applies to the tail in generic coordinates. Only the monomial alternative remains. Over $\G$ it follows from \Cref{mono}. We detail the geometry for the elliptic base.

Write $\pi:Z\to B$ for the fibration. The map
\[
                   (\pi,F):Z\longrightarrow B\times_{g,B,\pi} Z
\]
is finite by properness and finiteness of $F$, and onto by integrality and dimension. Each fibre maps onto the next. A reducible fibre would therefore have reducible fibres over all inverse base points. There are $d^n$ distinct such points at depth $n$, impossible by generic smoothness and geometric integrality. If the multiplicity of the irreducible fibre over $t$ is $r_t$, then $r_t=e_F(Z_t^{\rm red}) r_{g(t)}$ by étaleness on the base. The same argument excludes multiple fibres. Normal surfaces are Cohen--Macaulay, so the Cartier fibres have no embedded points. Flatness gives arithmetic genus zero, hence all fibres are smooth lines. The section defines a relative line bundle of degree one, and evaluation of its rank-two direct image gives the projective bundle description.

The unique finite totally ramified centre extends to a section by properness, as does the given point at infinity. Both pull back to $d$ times themselves as divisors, since no vertical curve is contracted. The two sections meet over a finite set of base points preserved in both directions because in each fibre the preimage of either marked point is exactly its corresponding mark. Hence the meeting set is empty. On the complement the map is étale by étaleness on the base and the fibrewise power form in coordinates given by the two disjoint sections. A dense orbit misses both sections, so Bell--Ghioca--Tucker finishes the proof.
\end{proof}

\begin{proposition}\label{pencil}
In case 4 of the proof of \Cref{A}, suppose $tf=gt$ for a rational pencil $t:X\dashrightarrow\PP^1$ with geometrically integral general member and nonconstant $g$. No dense orbit has a recurrent curve.
\end{proposition}
\begin{proof}
Let $D$ be the polar Weil divisor of $t$, write $t=A/B$ as sections of the reflexive sheaf $\cO_X(D)$ with no common prime, and choose $r>0$ making $rD$ Cartier. The base locus of $[A^r:B^r]$ is the indeterminacy set $I$ of $t$, by normality applied to $t$ or $1/t$. It is finite and nonempty, since a morphism to a curve would give a nonzero fibre class of square zero in Picard number one. Write $g=[P:Q]$ with coprime forms of degree $b$. The pairs
\[
                  [f^*A^r:f^*B^r],\qquad [P(A,B)^r:Q(A,B)^r]
\]
represent the same function, neither with common prime factors, by finiteness and coprimality respectively. The powers on the right are taken in the reflexive powers and are sections of $\cO_X(rbD)$. The zero and pole Cartier divisors therefore coincide on the two sides. Every linear combination of $A,B$ vanishes in divisor support at each base point, since otherwise it locally trivializes the reflexive sheaf there, making the pencil defined. Factoring $P,Q$ into linear forms shows the right base set is $I$. Thus $f^{-1}I=I$, and comparison of divisor classes gives $b=d$.

Normalize the graph to obtain $Z$ with projections $p,\pi$. The finite product map preserves the graph and lifts to a finite endomorphism on $Z$. The sum $p^*H+\pi^*\cO(1)$ is ample by finiteness to the product and scales by $d$. Over each point of $I$ the graph contains the whole line, since otherwise proper quasi-finiteness locally and normality give an isomorphism there. Every fibre of $p$ is connected by normality and proper birationality \cite[Tag 0AY8]{Stacks}. Thus $p^{-1}I$ is exactly the union of the exceptional curves, with no isolated points. They are horizontal by finiteness to the graph and their union is totally invariant. The geometric generic fibre is smooth by normality and generic smoothness. With genus $q$ and $r_0\ge1$ distinct exceptional marks, the map of degree $d$ to the next geometric fibre permutes the two lists of marks bijectively and is totally ramified there. Thus
\[
                         (d-1)r_0\le(1-d)(2q-2).
\]
We get $q=0$ and $r_0\le2$. Take a power fixing one horizontal component, then use its normalization as finite base cover with the induced base map. The diagonal generic mark now gives a section, extended by properness, with the required unique preimage. For the $l$th power the base and fibre degrees and polarization factor are all $d^l$. The lifted map and base degrees still satisfy \Cref{marked}, proving the assertion.
\end{proof}

\subsection{Bundles over an elliptic curve}

\begin{proposition}\label{ruled}
The conclusion of \Cref{marked} holds for every surjective endomorphism of a projective line bundle over an elliptic curve.
\end{proposition}
\begin{proof}
A morphism from a line to an elliptic curve is constant, so there is a base action $g$. Write $a,b$ for the fibre and base degrees. Use a projective bundle $\PP_B(\mathcal E)$ in the quotient convention (a generic section exists by Tsen's theorem and extends). Write $U_0$ for a fibre and take $\xi^2=0$, $\xi\cdot U_0=1$. These classes span the numerical space and $K_Z\equiv-2\xi$ by adjunction on a fibre and a section. A horizontal prime $C$ of degree $m$ satisfies
\[
                  2p_a(C)-2=(1-1/m)C^2 .
\]
Since its normalization has genus at least one, any negative curve is a section. Two distinct negative sections would have negative intersection. If one exists, say $S$, then $F^*S$ has negative square and must contain $S$. Consequently $F_*S=bS$, and $F_*F^*=ab\,\id$ implies $F^*S\equiv aS$. Intersection with $S$ forces its coefficient at least $a$, leaving nothing else by ampleness. Comparing squares gives $a=b$, and pullback is scalar in the basis $S,U_0$. For $a>1$ apply \Cref{marked}, and for $a=1$ use the automorphism case.

Otherwise pull back by multiplication by two, lifting $g$ by dividing its translation term by two. A negative section upstairs would be unique and invariant by deck transformations, hence descend to a negative section. The new vector bundle has even degree and can be twisted to degree zero. It has a line subbundle of nonnegative degree. Indeed $h^0(\mathcal E(p))\ge2$ by Riemann--Roch. If no nonzero section vanished, two independent sections would be pointwise independent and trivialize the determinant of degree two. Saturating a vanishing section and twisting back proves the claim. Its quotient gives a section of nonpositive square and hence of square zero.

All horizontal primes of square zero are smooth elliptic curves by adjunction and have class $m\xi$, so are pairwise disjoint. If their total degree is at least three, split a finite selection by a multiplication cover, using dual isogenies and lifting $g$ as before. Three disjoint sections trivialize the bundle. The fibre action is constant because the space of degree-$a$ maps is the affine resultant complement in projective space and the base is complete. Apply \Cref{split}.

Otherwise let $D$ be their nonempty finite union. A pullback of such a prime has square zero with all component squares and mutual intersections nonnegative, and no vertical component. Thus $F^{-1}D\subset D$, with equality by surjectivity and counting components. Every other horizontal curve meets $D$ since orthogonality to $\xi$ forces square zero. A dense orbit stays in the complement. On it a recurrent horizontal curve would have genus at least one with a puncture, contradicting \Cref{chain}.
\end{proof}

%% file: sections/pcf.tex
\section{Preperiodic critical divisors}\label{pcf}
Finiteness gives a local normal form away from a finite set. We will also need relative properness to reduce geometric inverse points of arbitrarily high level at a preassigned auxiliary place.

\begin{theorem}\label{pcfthm}
Let $X$ be normal integral projective of dimension two and $f:X\to X$ finite surjective with $f^*H\sim dH$, $H$ ample and $d>1$. If every prime in the codimension-one ramification divisor has finite forward orbit, then no dense orbit has a recurrent curve. This assertion is independent of \boundG, \boundL\ and \radicalD.
\end{theorem}

\begin{lemma}[Avoiding periodic points]\label{avoid}
Let a projective variety, a finite endomorphism, a point $x$ and a finite union $\cT$ of cycles disjoint from its orbit be defined over a finitely generated field $K/\Q$. One may embed $K$ in a finite unramified extension of $\Q_p$, $p>2$, so that the whole reduced orbit avoids the reduction of $\cT$. One may also impose finitely many good reduction conditions valid on a dense open of a model carrying the data.
\end{lemma}
\begin{proof}
Use the auxiliary-prime method of \cite[\S3]{Huang} and \cite[Theorem 2.3]{BG}. Enlarge $K$ finitely to split the points of $\cT$ and $\mathcal U=f^{-1}\cT\setminus\cT$. Spread out with a projective model, a finite morphism and disjoint sections preserving the one-step support relation. If $\mathcal U$ is empty it suffices to separate $x$ from $\cT$.

First work over a number field. Choose a good auxiliary place $v_0$ and take $m>\#X(\kappa(v_0))$ on its special fibre. The reductions of $\mathcal U$ are strictly preperiodic, so no residue-field point reaches them in $m$ steps. In the finite Galois splitting field of the support of $f^{-m}\mathcal U$ choose a place over $v_0$ and an element of its decomposition group lifting residue Frobenius. It fixes no geometric point of that support. Indeed every such predecessor extends over the valuation ring by relative properness of the model (also by finiteness over the target section). Its image specializes to the prescribed point of $\mathcal U$. A fixed predecessor would reduce to a $\kappa(v_0)$-point. No unramifiedness in this splitting field at $v_0$ is needed.

By Chebotarev infinitely many good places have conjugate Frobenius. Discard finitely many so that the depth-$m$ support splits into distinct sections after extension, exhausting the fibre support, and the local field is unramified over $\Q_p$, $p>2$. Thus there is no residue-field depth-$m$ predecessor of $\mathcal U$. Also separate $x_0,\ldots,x_m$ from $\cT$ in reduction. At a later first entry the preceding point would belong to $\mathcal U$ and have an $m$-step predecessor, impossible. This argument only required separation of the first $m+1$ points in characteristic zero.

For general $K$, take a smooth integral parameter variety over a number field with function field $K$, spreading the data and the one-step conditions over an open subset. Take an algebraic point $s_0$ there and a good place $v_0$ for its number field with the whole family defined near its reduction. Fix $m$ from this residue field. In a small ball about $s_0$ choose an algebraic $s_1$ avoiding the finitely many proper closed conditions $x_i\in\cT$ for $0\le i\le m$, with the same reduction. In local étale coordinates one can take algebraic coordinates in the ball and invert the chart by Hensel's lemma. The enlarged number field inside the completion has the same completion since it contains the original dense field. Apply the number-field construction to $s_1$ with this auxiliary place and $m$. At the resulting new good place, choose a generic point in the residue ball of $s_1$ by avoiding countably many proper algebraic conditions over the number field in a smooth chart. Each has empty interior, so completeness suffices. Evaluation embeds $K$ and preserves the reduced map, initial point and table, hence every reduced iterate.
\end{proof}

\begin{proof}[Proof of \Cref{pcfthm}]
Write $R$ for the reduced critical divisor and $B=\bigcup_{j\ge1} f^jR$ with reduced structure. Let $\Sigma=\Sing X\cup\Sing B$. Among the periodic components of $B$, let $D$ be the union of the cycles containing a component of $R$, and $A$ the other cycles.

\paragraph{A finite exceptional set.}
We have
\[
                f(\Sigma)\subset\Sigma,\qquad f(A\cap R)\subset\Sigma.
\]
Indeed, above a smooth target bidisc missing $B$ the finite map is étale by purity \cite[Tag 0BMB]{Stacks}. At a smooth point of $B$ on the smooth surface take $B=(s=0)$. A connected finite étale cover of the punctured bidisc is $(u,v)\mapsto(u^e,v)$ there by the cyclic fundamental group. Its finite normal extension is the same model on the whole bidisc by uniqueness of normalization, equivalently by the tame local description \cite[Tags 0EYG and 0EYH]{Stacks}. Thus each source point is smooth and the reduced inverse divisor has one smooth local branch. Since $B\subset f^{-1}B$, a point on $B$ above this bidisc is smooth on $B$, and if ramified the entire local branch is critical. This proves both inclusions. On the smooth complement of $\Sigma$ the divisor $D$ is Cartier and, for a common multiple $l$ of its component periods, $(f^l)^*D\ge2D$ wherever both sides are defined there, by multiplication of generic ramification indices.

\paragraph{A contracting residue cycle.}
Suppose $C_0$ recurrent. Fix $K$ containing the data of $C_0,H,f,x$ and the full finite cycles meeting $\Sigma\cup(C_0\cap D)$. Keep the field from the choice of place fixed throughout the subsequent construction of the chain. Apply \Cref{avoid} to the cycles of periodic points of $\Sigma$ and $C_0\cap D$. These intersections are finite as no recurrent curve is periodic. Spread also the two inclusions, entry of $\Sigma$ into its periodic part and of $B$ into $A\cup D$ after fixed times, forward invariance of $A,D$, the image of $R$ in $B$, smoothness off $\Sigma$, étaleness off $R$ when both endpoints avoid $\Sigma$, and the ideal inclusion for $D$. These are finitely many conditions obtained by shrinking the model, using constructibility for the open-locus assertions. The reduced orbit avoids $\Sigma$ since it avoids its eventual cycles.

If its eventual cycle misses $R$, the return map in smooth residue coordinates scaled by $p$ reduces coefficientwise to an invertible affine transformation. Indeed the constant displacement is divisible by $p$, the linear part is invertible and higher terms after scaling are divisible by $p$. Raise to a common power killing the finite affine actions. Poonen \cite[Theorem 1]{Poonen} then gives analytic interpolation on the closed unit time disc, since $1>1/(p-1)$. On each of finitely many time classes the local defining equations of $C_0$ become restricted analytic functions of time. Infinite vanishing forces identical vanishing, contradicting density of the subsequence.

Otherwise the cycle enters $A\cup D$. A critical point on $A$ would lead into $\Sigma$, so the entire cycle lies in $D$. Late points have positive valuation on a local equation of $D$ along the integral section, independent of a unit change. They never actually enter $D$ by density. The ideal inclusion gives
\[
                      v_D(x_{n+l})\ge2v_D(x_n)
\]
for every large $n$. Consequently all local accumulation points lie on $D$ and reduce away from $\Sigma$.

\paragraph{Compatible limits.}
Form the chain of \Cref{chain} over a fixed field containing the data, using the nested time sets. For each finite initial segment discard singular hits and lift to the normalizations. Over the chosen local field each $L_j$ is compact on rational points. A diagonal subsequence of times tending to infinity, eventually in each nested set, gives points $z_j$ above $Q_j\in C_j\cap D$ with $F_jz_j=z_{j-1}$. Reduction classes are clopen, so these points on $X$ avoid $\Sigma$. Each $z_j$ is algebraic over $K$ by the finite intersection. The point $Q_0$ cannot be periodic by the choice of place. Thus its successive compatible predecessors are all distinct. Polarization bounds their heights, so
\[
                    [K(z_j):K]\ge[K(Q_j):K]\longrightarrow\infty .
\]
Since the ramification divisor of $F_j$ is defined over $K$ and has degree at most $2\delta$, eventually $F_j$ is unramified at $z_j$. Let $r_j$ be the order of a local equation of $D$ pulled back to $L_j$ there. These are positive finite integers. At all sufficiently late levels the last $l$ maps are unramified at the chosen points, so $r_{j-l}\ge2r_j$. Iterating along one residue class is impossible.
\end{proof}

%% file: sections/tuples.tex
\section{Wandering ramification and ordered tuples}\label{tuples}

Let $X$ be a normal rational projective surface with rational singularities and Picard number one. Let $f$ be finite with $f^*H\sim dH$, $H$ very ample and $d>1$. Write $s=d+1$. Define $Y_n\subset X^s$ as the reduced closure of
\begin{equation}\label{many}
       f^n(x_1)=\cdots=f^n(x_s),\qquad
       f^{n-1}(x_i)\ne f^{n-1}(x_k)\quad(i\ne k).
\end{equation}
All projections are finite. We will prove a geometric dichotomy and then need the unmarked input only on finitely many fixed surfaces.

\begin{proposition}\label{wandering}
Suppose a critical prime $R$ has pairwise distinct forward images. Either a positive iterate preserves a rational pencil with geometrically integral general member, or every two-dimensional component of $Y_n$ is of general type for all sufficiently large $n$. In the second case no curve is recurrent for a dense orbit.
\end{proposition}
\begin{proof}[Proof of the last assertion]
Put $e_j=H\cdot C_j$. By \Cref{bounded} take unbounded strict records $e_j$ for $j>0$. Then $k_j e_{j-1}=d e_j$ gives $k_j\ge s$. Fix one depth $n$ as in the second alternative and choose $s$ distinct points in a general fibre of $F_j$. Lift each a further $n-1$ steps. By \Cref{tuplebound} this gives a curve of bounded genus mapping into $Y_n$ with first projection onto $C_{j+n-1}$, whose degree is at least $e_j/d^{n-1}$. Distinctness in \eqref{many} holds at the generic point since normalization there is one-to-one. Discard the finitely many possible first image curves from low-dimensional components or exceptional loci of resolutions. The remaining image curves lift to smooth models of a finite list of surfaces of general type and have bounded genus by Riemann--Hurwitz. By \boundG\ of \Cref{curveinput} their ample degrees there are bounded, hence also their degrees against the pullback of $H$ under first projection, by comparison with a large multiple of an ample class. This contradicts the lower bound.
\end{proof}

\subsection{A projection with ramification}

Put $B_j=f^jR$ and let $\mathcal P$ be all positive images of critical primes. For large $j$, $B_j$ is no one-step branch curve and the only curve in $\mathcal P$ mapping onto it is $B_{j-1}$. Indeed each of finitely many critical orbits that meets this sequence follows it after the first meeting. Call such a $j$ good if $H\cdot B_j\ge H\cdot B_{j-1}$. The ratio of successive degrees is $d$ divided by a positive integer and each decrease is by a factor at most $d/(d+1)$. Multiplying ratios and using the lower bound one gives lower density at least $\log(1+1/d)/\log(d+1)$. Thus some gap $h>0$ occurs twice, at $(u,u+h)$ and $(v,v+h)$ with $u<v$. Fix these indices.

Suppose there are arbitrarily large $n$ with a surface component not of general type. Resolve such a component by a smooth $T$ with projections $p_i:T\to X$ and write $p=p_1$. The classes $p_i^*H$ agree numerically since $f^n p_i$ agree. Denote their big nef class by $L$. As $K_T$ is not big, separation from the open big cone gives a nonzero nef class $\alpha$ with $\alpha K_T\le0$. Indeed the dual of the pseudoeffective cone on a surface is the nef cone. Normalize by $\alpha L=1$, possible by bigness. Use a finite general linear projection $\lambda:X\to\PP^2$ for $H$. The Jacobian divisors $R_i$ of $\lambda p_i$ are effective with
\[
                        0\le\alpha R_i=\alpha(K_T+3L)\le3 .
\]

For each of the four good indices set $D_{n,j}=(f^{n-j})^*R$ and $E_{n,j}=H\cdot D_{n,j}=d^{n-j}(H\cdot R)$. These divisors are effective Weil divisors with integral multiplicities and are $\Q$-Cartier. Keep in $p^*D_{n,j}$ only the primes mapping to curves under $p$, denoting this part by a subscript. Then
\begin{equation}\label{ramtuples}
                     (p^*D_{n,j})_{\rm dom}\le\sum_i R_i .
\end{equation}
At such a prime the common endpoint dominates $B_j$ and every $p_i$ has curve image by finiteness of $f^n$. Work at the generic points, away from singularities. The penultimate points remain distinct because the diagonal of a finite étale cover near the generic point of $B_j$ is open and closed. At most $d$ of them lie on $B_{j-1}$ by goodness. Another one lies outside $\mathcal P$ generically and every further predecessor on that path is unramified, since otherwise it would be postcritical. If the common endpoint has ramification index $e$ along the prime, this coordinate projection has index $e$, contributing at least $e-1$ after $\lambda$. For the prime $A$ under consideration, $e=e_R(f^j)\ord_A(p^*D_{n,j})$ by the first coordinate path. Thus the left coefficient is at most $e/2\le e-1$ since $f^j$ ramifies along $R$. This proves \eqref{ramtuples}.

\subsection{Exceptional multiplicities on one model}

Fix a smooth resolution $\pi_0:S_0\to X$. Extract on a further point blowup $\eta:S\to S_0$ the restrictions of the valuations of all $p$-exceptional curves of $T$. These restrictions are divisorial because the function field extension is finite, hence residue transcendence degree one is preserved. Explicitly, for each restriction resolve a function of order zero with transcendental residue as a map to the projective line. Its centre can no longer be a closed point. Resolve the rational lift to obtain $\tau:T'\to T$ and $q:T'\to S$ with $\pi q=p\tau$, $\pi=\pi_0\eta$. Set $\beta=q_*\tau^*\alpha$. For $D=D_{n,j}$ denote its strict transform on $S$ by $D'$. Then $\beta$ is nef and
\begin{equation}\label{test}
             H\cdot\beta=1,\qquad K_S\cdot\beta\le0,\qquad
             0\le \beta\cdot D'\le3s ,
\end{equation}
using full pullbacks for $H$. The canonical inequality follows from the effective Jacobian of $q$ and $\tau_*K_{T'}=K_T$. For the last bound $\tau_*q^*D'=(p^*D)_{\rm dom}$, since every old exceptional prime now dominates an exceptional curve on $S$ and thus contributes nothing to this pullback. Apply \eqref{ramtuples}.

Put $c=H^2$. On $H^\perp$ in the numerical space of $S_0$ use the negative intersection pairing as Euclidean inner product by the Hodge index theorem. With $E_z$ the full exceptional transforms of successive blowups in $\eta$, write
\[
    \beta=\eta^*(H/c+w)-\sum_z b_z E_z,\qquad
    D^0/E=H/c+v_D,\qquad
    D'=\eta^*D^0-\sum_z m_z E_z .
\]
Here $D^0$ is strict on $S_0$, $E=H\cdot D$, and $w,v_D\perp H$. Nefness and \eqref{test} give
\begin{equation}\label{l1}
 b_z\ge0,\qquad \|w\|^2+\sum b_z^2\le1/c,\qquad
 \sum b_z\le-K_{S_0}\cdot(H/c+w)\le C .
\end{equation}
The last constant is independent of the number of blowups.

Write $D^0=\sum_i c_i C_i$ with distinct primes. The $c_i$ are bounded by a fixed $M$ since no critical prime can recur on a path to the wandering $R$. For a fixed very ample $H_0$ on $S_0$ we have $H_0\cdot C_i=O(H\cdot C_i)$, using effectivity of a large multiple of $H$ minus $H_0$ and enlarging the constant for its finitely many nonexceptional components. Testing against $rH_0\pm K_{S_0}$ ample gives $\sum_i c_i^2(2+|K_{S_0}\cdot C_i|)=O(E)$. For the multiplicities $n_{iz}$ of successive strict transforms we have
\[
 \sum_z n_{iz}(n_{iz}-1)\le C_i^2+K_{S_0}C_i+2,\qquad
 \sum_z n_{iz} n_{kz}\le C_i C_k\quad(i\ne k).
\]
Indeed the first inequality counts the drop in arithmetic genus and the second uses nonnegative intersection of distinct strict transforms. Expanding $m_z=\sum_i c_i n_{iz}$ now gives
\[
    \sum_z\left(m_z^2-\sum_i c_i^2 n_{iz}\right)
                      \le E^2(1/c-\|v_D\|^2)+O(E).
\]
All summands are nonnegative. Set $t_z=m_z/E$ for $m_z\ge\sqrt E$ and zero otherwise. Since $\sum_i c_i^2 n_{iz}\le M m_z$, we obtain
\[
 \|v_D\|^2+(1-M/\sqrt E)\sum t_z^2\le 1/c+O(1/E).
\]
Thus $\|(v_D,t)\|^2\le1/c+o(1)$. On the other hand \eqref{test} and \eqref{l1} give
\[
     \ang{(w,b)}{(v_D,t)}\ge1/c-3s/E-C/\sqrt E .
\]
Expanding the square of the difference proves $\|(v_D,t)-(w,b)\|=o(1)$ for all four divisors on the same model as $n\to\infty$.

\subsection{Cancellation and a pencil}

For the fixed exceptional curves $G_l$ of $\pi_0$, write as actual divisors
\[
              \pi_0^*D/E=D^0/E+\sum_l a_l(D)G_l .
\]
The left class is $H/c$ by Picard number one, so the coefficients on the right are recovered linearly from $-v_D$ using the fixed negative definite exceptional matrix. For two of the four divisors $D,\widetilde D$ the differences of corresponding coefficients are $o(1)$ and $\beta\cdot\eta^*G_l$ are bounded by \eqref{l1}. Also
\[
      \sum_z b_z|m_z/E-\widetilde m_z/\widetilde E|=o(1)
\]
by Cauchy--Schwarz for the truncated vectors and \eqref{l1} on their discarded parts. The two strict transforms contribute $O(1/E+1/\widetilde E)$ by \eqref{test}. The triangle inequality for effective full transforms therefore gives
\begin{equation}\label{cancel}
         \beta\cdot|\pi^*D/E-\pi^*\widetilde D/\widetilde E|=o(1),
\end{equation}
where absolute values are taken on prime coefficients.

Choose $\mu>0$ making $\mu R$ Cartier. Numerical and linear equivalence agree here, so there is a rational function $\varphi$ with
$\operatorname{div}(\varphi)=(f^h)^*(\mu R)-d^h\mu R$.
It is nonconstant since $R$ wanders. Let $m=n-v-h$ and $\psi=f^m\pi$. The divisor of $\varphi\psi$ equals $\mu\pi^*(D_{n,v}-d^h D_{n,v+h})$, and for $\varphi f^{v-u}\psi$ replace $v$ by $u$. By \eqref{cancel} both pole divisors pair with $\beta$ by $o(d^m)$.

If $\varphi$ and $\varphi f^{v-u}$ are independent, resolve their joint map on a fixed $\theta:W\to X$. The sum $A_W$ of the two pole divisors is big by generic finiteness to $\PP^1\times\PP^1$, so $r A_W-\theta^*H$ is linearly equivalent to an effective divisor for some $r>0$. Resolve the lift of $\psi$ by $\tau':S'\to S$, $q':S'\to W$. We get
\[
       d^m=\beta\cdot\psi^*H\le r(\tau')^*\beta\cdot(q')^*A_W=o(d^m),
\]
since pushing the poles down by $\tau'$ gives exactly the two pole divisors already estimated. Hence the functions are dependent. The relative algebraic closure of $\C(\varphi)$ in $\C(X)$ is preserved by $(f^{v-u})^*$, by transitivity of algebraicity. This one-variable field has rational smooth model since $X$ is rational and a general line in a parametrization dominates the model. Relative algebraic closedness gives geometrically integral generic fibre in characteristic zero. This proves the dichotomy of \Cref{wandering}.

%% file: sections/open.tex
\section{Fibrations over affine curves}\label{open}
This section proves assertion C and the fibred cases needed for assertion B. We separate the geometry of a generic fibre from the behaviour over finitely many bad base values.

\begin{theorem}\label{C}
Let $U$ be a normal integral quasi-projective surface with dominant endomorphism $f$ and a dense orbit. If $\Gamma(U,\cO_U)$ has transcendence degree one over $\C$, there is no recurrent curve.
\end{theorem}
\begin{proposition}\label{fibaff}
Let $U$ be normal integral affine of dimension two, with a dominant endomorphism $f$ and dense orbit. There is no recurrent curve for this orbit if $U$ has a nonconstant unit, or if there is an equivariant dominant morphism to $\A^1$ with geometrically integral generic fibre, base degree $b$ and topological degree $b^2$.
\end{proposition}

\paragraph{Obtaining the base.}
In \Cref{C}, put $R=\Gamma(U,\cO_U)$. By \cite[Corollary 6.3]{Sch}, $B^\circ=\Spec R$ is a smooth affine curve. Pullback is injective and induces the nonconstant base map $g$. The generic fibre has global functions $\Frac R$ by localizing a finite affine cover and its overlaps. It is normal by localization, hence smooth, and complete since a noncomplete normal curve is affine. Its constants give geometric connectedness, hence geometric integrality. Take a projective completion of the graph of the base map. Its boundary has no horizontal component by completeness of the generic fibre. Away from finitely many values we therefore have a smooth proper family.

For the unit case in \Cref{fibaff}, units modulo constants embed via their divisors in the free abelian group of the boundary of a normal completion. A basis gives a map to a torus. Pullback on this lattice is injective and gives a translated isogeny on the torus. If the image has dimension two, \cite[Theorem 1.3]{BGT} applied on the entire ambient torus excludes recurrence since a target curve has image closure of dimension at most one and every arithmetic subsequence is dense in the surface image closure. Otherwise normalize the image closure in the torus and then normalize that curve in the relative algebraic closure of its function field in $\C(U)$. This finite extension is stable under pullback since the base field maps into itself. Normality lifts the morphism from $U$, and the induced base map is regular by integrality over the original affine coordinate ring. The generic fibre is geometrically integral. In both affine cases of \Cref{fibaff} the generic fibre is affine, by base change between affine schemes.

Suppose henceforth a recurrent curve exists. Every $C_j$ dominates the affine base, so is incomplete. By \Cref{chain} its model is rational with at most two marks. It follows that $B^\circ$ is $\A^1$ or $\G$, necessarily $\G$ when there is a nonconstant unit from the base. A nonconstant self-map of either open curve extends to its completion and preserves its punctures with full inverse image. For $\G$ take a square if needed to get $g(t)=ct^b$. When $b=1$ the base action has infinite order.

\subsection{Positive genus and marked generic fibres}

Let $q$ be the genus of the completed geometric generic fibre and $r$ its number of missing points. Both lists of $r$ marks correspond under the generic map of degree $a$ since inverse images of missing points are missing. Thus each marked point is totally ramified. Riemann--Hurwitz gives $(a-1)(2q-2+r)\le0$.

If $2q-2+r>0$, then $a=1$ and the general marked fibres map isomorphically to their successors. Indeed spread the marked models and maps on a base open. Choose an infinite base orbit avoiding all bad values, by avoiding a countable set over $\C$. All fibres along it are isomorphic to a fixed marked $(D,S)$. The space of isomorphisms from $(D,S)$ to the family is of finite type with finite fibres. To see this embed by $3(K_D+S)$ and its relative version, trivialize the direct image on a smaller open, and require a projective transformation to take the embedded curve and marks onto the specified ones. The marked automorphism group is finite by the genus and mark condition. Infinitely many nonempty fibres force a dominant component. Postcomposition with the fibre maps sends the finitely many horizontal components dominantly among themselves, so take a periodic one, a power, and its smooth completion. On this cover the marked coordinate is fixed. A lifted tail would lie in a curve, contrary to density.

For a complete genus-one fibre, let $J$ be its Jacobian. The induced $u:J\to\sigma J$ is an isogeny. For $b>1$, constancy of $j(J)$ follows from the modular height argument of \Cref{types}. For $b=1$ suppose $j$ nonconstant. Each pair $j,j\circ g^n$ comes from a cyclic isogeny of some degree $N_n$ after removing a full multiplication subgroup. By \cite[Theorem 6.1]{MF} the pair generates the function field of $X_0(N_n)$ inside the base field. Its first projection has degree at least $N_n$, since the subgroups generated by $(1,i)$ in $(\Z/N_n)^2$ are distinct for the $N_n$ choices of $i$. Hence $N_n\le\deg j$. There are only finitely many such quotient invariants of $J$. A repetition would make a power of $g$ an automorphism of the finite extension $\C(t)/\C(j)$, impossible for an infinite-order $g$.

Choose an origin-preserving isomorphism $\phi:J\to E$ to a constant elliptic curve over the algebraic closure of the base field. The isogeny $\alpha=(\sigma\phi)u\phi^{-1}$ is constant. The finite field of definition generated by $\phi$ is stable under $\sigma$ since $(\sigma\phi)u=\alpha\phi$ determines $\sigma\phi$ by surjectivity. The new base is still rational by the puncture observation in \Cref{horizontal}. On the generic curve choose a rational effective divisor $D$ of degree $m>0$ over this field, for example a closed point. Without requiring a section, define $h(x)=\phi([mx-D])$. If the fibre map is $F$, then
\[
           (\sigma h)F(x)=\alpha h(x)+(\sigma\phi)([F_*D-\sigma D]).
\]
The translation is constant since the new base is rational. The projected tail is an orbit in $E$ and on every recurrent curve the projection is constant by rationality of its normalization. An infinite return to this value forces a finite projected orbit, contradicting dominance of $h$ and density.

\subsection{Rational coordinates and degree comparison}\label{comparison}
Only $q=0$ remains. In the affine case $r=1$ or $2$. Take a power fixing a horizontal mark component and base change along its normalization as in \Cref{pencil}, using its closure over the complete base and the induced generic map extended on the normalized curve. The diagonal mark on the new generic fibre maps to the diagonal mark over the next base point by construction. It is its unique predecessor, since the marks map bijectively and exhaust the inverse list. We obtain a rational marked point and hence rational coordinates. The new open base remains $\A^1$ or $\G$, and a second mark, if present, is rational as well. Put the first at infinity, the second at zero. Clearing base denominators makes $y$ regular on the entire affine surface, since the generic fibre ring is obtained by localization. The generic map in $y$ is polynomial. For complete fibres the conic over $\C(t)$ has a point by Tsen's theorem \cite[Tag 03RD]{Stacks}. Indeed, searching for a point with polynomial coordinates of degree at most $N$ and clearing denominators gives $2N+O(1)$ homogeneous equations in $3N+3$ unknowns. Hence in all cases we have coordinates
\[
            (t,y)\longmapsto(g(t),R_t(y)),\qquad
                  R\in\C(t)(Y),\quad \deg_Y R=a .
\]
The coordinates and inverse spread to fibrewise isomorphisms outside finitely many base values, with marks omitted in the affine case. Write $l_j=\deg(y|_{L_j})$, allowing zero for a constant coordinate. We have
\begin{equation}\label{degrees}
       k_j m_{j-1}=b m_j,\qquad
       |k_j l_{j-1}-a l_j|\le C m_j .
\end{equation}
Indeed two relatively prime homogeneous forms of degree $a$ representing $R$ give the upper estimate by evaluating on $L_j$. The sum of pole degrees of their coefficients is $O(m_j)$. For the lower estimate write each coordinate power of a fixed sufficiently large degree $r'$ as a combination of the two forms with homogeneous multipliers of degree $r'-a$. Taking local orders of the two identities and summing gives $r'l_j\le k_j l_{j-1}+(r'-a)l_j+O(m_j)$. All constants here are independent of $j$. By \Cref{bounded} the two sequences cannot both be bounded.

If $a>b$, then $l_j/m_j\le(b/a)l_{j-1}/m_{j-1}+C/a$. Thus $l_j=O(m_j)$. If $a<b$, use the actual orbit instead. The base height is comparable to $b^n$ for large $n$, and
\[
           h(y_{n+1})\le a h(y_n)+O(h(t_n)+1)
\]
by the same homogeneous presentation on good fibres. Summation gives $h(y_n)=O(h(t_n)+1)$. Along the infinite visits to each fixed $C_j$ the ratio tends to $l_j/m_j$, by height comparison on its normalization, so again $l_j=O(m_j)$ uniformly. The two strict inequalities thus reduce to bounding horizontal degrees.

\subsection{Comparison of base and fibre degrees}

\paragraph{Degree-one maps on complete fibres.}
If $a=b=1$ and fibres are generically complete, remove the periodic affine base points. The remaining base has no finite orbit and is preserved in both directions. The action is given generically by $A(t)\in\PGL_2(\C(t))$. Outside a finite set $S$ the surface is a trivial projective line bundle and $A,A^{-1}$ give local projective isomorphisms between good consecutive fibres. If $p,g^n p$ both avoid $S$, the $n$-step product gives a local projective isomorphism at $p$, even if some intermediate values are bad. Indeed $f^n$ is a morphism and over a neighbourhood with both endpoints trivialized its fibre degree is constant by flatness, hence one. A degree-one family gives a projective isomorphism locally, as seen from the invertible coefficient matrix.

On each two-sided orbit meeting $S$ take a finite interval containing its bad points with endpoints good. Start with the standard rank-two lattice over the local ring, up to homothety, and transport it along $A$ using the isomorphisms of local rings induced by $g$. At the far endpoint the class is standard by the product assertion. Use standard lattices elsewhere. Only finitely many lattices differ from the standard one. Representatives define a vector bundle by using local lattice bases as rational frames and gluing on punctured neighbourhoods where the basis changes are invertible. Its projectivization carries an automorphism over $g$, since the prescribed classes match at each point. A tail agrees with its orbit on the common open set. Taking the target closure there and applying \cite[Theorem 1.3]{BGT} excludes recurrence.

\paragraph{At least one degree greater than one.}
For complete fibres with $a>b$ we use \Cref{fast} below, independent of the present fibred results. For $a=1<b$, \eqref{degrees} gives $m_j\le m_{j-1}$ and the height estimate finishes. In the remaining cases with $a>b$ the surface is affine with base $\G$ by the hypotheses of \Cref{fibaff}. For $2\le a\le b$ a nonspecial polynomial base gives bounded $m_j$ by \Cref{basecollision}, settling $a<b$ for that base. A special polynomial is a power or signed Chebyshev up to affine conjugacy by \Cref{types}. For a power remove the zero fibre, which a dense orbit misses. For Chebyshev lift via $v\mapsto(v+v^{-1})/2$, with $v\mapsto\pm v^b$. In both cases restart over $\G$.

Now $a\ge2$ and we have either the multiplicative base or a nonspecial polynomial with $a=b$. Apply \Cref{goel} to the fibre map. If $b=1<a$, only the affine polynomial case remains by \Cref{fast}, and infinity has infinite weight whenever a weight table exists. Thus the finite-weight case in \Cref{types} is used only for $b>1$. In the weight case the monomial form over $\G$ is covered by \Cref{mono}. The Chebyshev and finite-weight forms give a split system by \Cref{types,split}. More precisely, for a monomial form obtained after finite cover, reclassify the new base. It is still multiplicative if it lies over $\G$. Over an affine line with $a=b$ it can be multiplicative, a nonspecial polynomial (use \Cref{mono}(b)), or a special polynomial, in which case pass again to $\G$. A negative exponent can first be made positive by squaring. This reclassification avoids assuming that nonspeciality is preserved under all changes of base.

In the high-genus case the multiplicative base gives bounded $m_j$ by \Cref{deck}. Strictly unequal degrees now give a contradiction by \eqref{degrees} and the height estimates. In equal degrees $a=b\ge2$, bounded $m_j$ and \Cref{bounded} force unbounded $l_j$, excluded by \Cref{rigid} below. This use of the same argument for affine and complete rational fibres avoids a separate leading-coefficient analysis for equal degrees above one.

\paragraph{Degree one with affine fibres.}
Here $a=b=1$, $k_j=1$, $m_j=m_0$. We give the pole estimates that finish \Cref{fibaff}. In the coordinate chosen above, $y'=A(t)y+B(t)$, where $A\ne0$ and $y$ is regular. A base automorphism of the affine line with a fixed point reduces to the multiplicative case by deleting the fixed fibre. Otherwise it is conjugate to $t\mapsto t+1$.

Over $\G$ take $g(t)=ct$ with $c$ nontorsion. Each of $T=t,1/t$ has one pole on $L_j$, and these two poles exhaust the marks. For translation take $T=t$. At a pole of $T$ compare the nonnegative pole order of $y$ with the pole order of $T$ by taking their ratio $r_j$ along compatible marks, after stabilization. The denominators are unchanged under the degree-one maps. Write $s_A,s_B$ for signed pole orders of the coefficients at $T=\infty$, ignoring a zero term. If $r_j$ is above a fixed threshold, $Ay$ dominates $B$ with a pole and
\[
                          r_{j-1}=r_j+s_A.
\]
This gives a uniform bound if $s_A\ge0$.

For $s_A<0$ and a unique pole of $T$, choose an absolute value with $|T(x_n)|\to\infty$. Use a complex embedding for translation. For multiplication choose a place with $|c|>1$ or $|c|<1$ according to the end. Both exist by the product formula and Kronecker for algebraic $c$, or by the zero and pole valuations for transcendental $c$, extending the absolute value to the data. Then $h_n=\log|T(x_n)|$ eventually increases. For $v_n=\log^+|y(x_n)|$,
\[
                 v_{n+1}\le O(1)+\max(0,v_n+s_A h_n,s_B h_n).
\]
Above a fixed threshold for $v_n/h_n$ one has $v_{n+1}\le v_n$ for large $n$, and below it the next ratio is bounded. On each fixed $L_j$ the ratio on hits tends to $r_j$, by putting the unique pole of $T$ at infinity so $T$ is polynomial in the rational parameter. Thus these orders are bounded. In the translation case an additional mark at a finite value has base value $\xi-j$. Except at finitely many levels $A$ is a unit there and $B$ regular, so its pole order for $y$ is eventually constant.

There remains translation with two poles of $t$ and $s_A<0$. A single place might see just one pole. Fix $j$ and put the marks at zero and infinity. Then $t=T_j(u)$ and $y=Y_j(u)$ are Laurent polynomials, with $T_j$ having both poles. Specialize the finite data for this curve and the affine system to a number field, preserving their nonzero end coefficients and the coefficient degrees of $A,B$. To do so include a polynomial ambient presentation of $f$, the initial point, the coordinate functions, their cleared identities and all coefficients in a finitely generated domain, invert the finitely many required elements and take a closed point over $\Q$. The field and specialization may depend on $j$.

All the infinitely many hit indices, apart from finitely many singular hits, still satisfy
\[
                  T_j(u_n)=t_0+n,\qquad Y_j(u_n)=y(x_n)
\]
for some nonzero algebraic $u_n$. Indeed the homogeneous resultant after clearing powers of $u$ vanishes for every such $n$ before specialization, hence also afterwards. The first equation has no root at zero or infinity by its preserved end coefficients. Constant $Y_j$ need no bound. At finite places $t_0+n$ is bounded, so $u_n$ and its inverse are bounded uniformly over all extensions by dominance of the end terms. Both are units outside a fixed finite set of places. The finite-place contribution to $h(Y_j(u_n))$ is therefore $O_j(1)$. At every archimedean place $A(t_0+n)=O_j(1/n)$ and $B(t_0+n)=O_j((1+n)^s)$ with $s=\max(0,s_B)$, taking $s=0$ for $B=0$. After finitely many denominator zeros the recurrence gives $|y(x_n)|=O_j((1+n)^s)$ since eventually $|A|\le1/2$. Absolute heights now give
\[
        l_j h(u_n)\le s\log n+O_j(1),\qquad
        m_j h(u_n)=\log n+O_j(1).
\]
Let $n$ tend to infinity along those hits. The resulting $l_j/m_j\le s$ is independent of $j$. In every case all poles of $y$ are accounted for by the marks, contradicting \Cref{bounded}. This proves \Cref{C,fibaff} subject to \Cref{rigid,fast}.

%% file: sections/rigidity.tex
\section{A constant quotient in equal degrees}\label{rigidity}

The degree estimate \eqref{degrees} allows $l_j/m_j$ to grow linearly when $a=b$. We show that large vertical degree above bounded horizontal degree forces compatibility of the rational maps over any two base values that eventually meet. We will construct a quotient on which the fibre action is constant. This argument concerns the generic rational maps, so it applies to both open and complete rational fibres.

\begin{proposition}\label{rigid}
Assume \eqref{degrees}, $a=b\ge2$, and \eqref{genusgrowth} for the generic fibre map. For a chain of horizontal curves as in \Cref{comparison} with $m_j\le M$ for $j\ge0$, the degrees $l_j$ are bounded. The proof does not use the curve bounds of Section~1.
\end{proposition}

Work in $\Omega=\overline{\C(t)}$. For $z,w$ transcendental over $\C$ in $\Omega$ put $z\sim w$ when $g^n z=g^n w$ for some $n\ge0$. Write $R_z^{[n]}$ for the successive composition along $z,gz,\dots,g^{n-1}z$. Each class is infinite since the $b^n$ inverse points of $g^n z$ are distinct. All constants in \eqref{genusgrowth} are unchanged on replacing $t$ by any $z$, via a $\C$-isomorphism of algebraic closures.

\subsection{Producing correspondences}

Suppose $l_j$ is unbounded. We first record why the growth of $l_j$ detects low genus. Over a fixed complex curve function field $K$, let $D$ be a smooth projective geometrically integral curve of genus at least two and $x$ a nonconstant function on it. For points $P_i$ defined over extensions $K_i/K$ of bounded degree whose smooth base curves have bounded genus, $\deg_{K_i} x(P_i)$ is bounded. Indeed Vojta \cite[Theorem 0.2 and \S1]{Vojta} gives, for any fixed $\eps>0$,
\[
 h_{\omega_D}(P_i)\le (2+\eps)
       \frac{2g(B_{P_i})-2}{[K(P_i):K]}+O(1),
\]
where $B_{P_i}$ is the smooth base curve of $K(P_i)$. Its genus is bounded by Riemann--Hurwitz. Here the heights are geometric, measured by degree divided by extension degree. Use a regular proper fibred model for $D$ and its relative dualizing bundle as in that theorem. For $r$ large the line bundle $rK_D-x^*\cO(1)$ has positive degree, so its height is bounded below. This yields $\deg_{K_i}x(P_i)\le [K_i:K](r h_{\omega_D}(P_i)+O(1))$. Isotrivial curves are allowed.

Let $Y_j(z)$ denote the set of all $m_j$ distinct second coordinates of $C_j$ over $z$, distinct by the generic coordinate isomorphism and separability. For each of a fixed finite list of $z$ choose one or several elements of $Y_j(z)$. Over a fixed finite extension of $\C(t)$ containing the list, the compositum of the fields of these choices has bounded degree and bounded base genus for boundedly many choices. Each $L_j\to\PP^1$ has at most $2M$ branch values. Pulling back along the fixed functions $z$ and taking the product yields boundedly many possible branch points per level, hence the genus bound. Each chosen coordinate has degree at least $l_j$ on the resulting base, since it factors through a dominant map to $L_j$. Thus if such pairs satisfy a fixed relation with finite projections for arbitrarily large $l_j$, some geometric component of the relation has genus at most one. Indeed first enlarge the fixed field to split and normalize the components. Singular points form a finite list with bounded coordinate degrees in the testing fields. Other points lift uniquely to the normalizations, where the preceding height bound applies.

Let $h$ be as in \eqref{genusgrowth}, $S_j(z)=R_z^{[h]}(Y_j(z))$, and $s_j=|S_j(z)|$, independent of $z$. There is a map
\[
              R_{g^h z}:S_j(z)\longrightarrow S_{j-1}(gz)
\]
by the chain identity. It is injective for sufficiently large $l_j$, since a failure gives two original points first merging at $h+1$, contrary to the preceding test and \eqref{genusgrowth}. Test at one transcendental value and transport by field isomorphisms to get uniformity in $z$.

For any fixed $n$ there are segments of $n$ consecutive bijections with $l_j$ at their starting level arbitrarily large. By \eqref{degrees} any fixed number of preceding $l_{j-i}$ also tend to infinity along a subsequence with $l_j\to\infty$. In $M(n+1)$ consecutive injections the sizes in $[1,M]$ can change at most $M-1$ times. This gives the segments. If $g^n z=g^n w$, the two sets transport bijectively to the same set at the end of such a segment. Choose preimages of one common value. The relation
\[
                        R_z^{[n+h]}(x)=R_w^{[n+h]}(y)
\]
therefore has a component of genus at most one. Call any integral curve of genus at most one with nonconstant projections a \emph{correspondence} from $z$ to $w$ if for some $N$ it satisfies
\begin{equation}\label{corr}
                     g^N z=g^N w,\qquad R_z^{[N]}(x)=R_w^{[N]}(y).
\end{equation}
We have one for each $z\sim w$, and the depth in \eqref{corr} can be increased freely.

\subsection{Uniform depth and compatibility}

The two projections have the same degree $e$. As in the ordered-pair argument of \cite[\S7]{Goel}, take the normalized self-product over the first coordinate. Its total degree over that coordinate is $e^2$, with total ramification at most $4e^2$. Indeed at two local indices $u,v$ the contribution is $uv-\gcd(u,v)\le v(u-1)+u(v-1)$ by the local power model, and each original projection has ramification at most $2e$.

Take $q\ge h$ with $\eta a^{q+1}>8$. Over a general first coordinate there are at most $ea^q$ ordered pairs of second coordinates equal after $q$ steps. On every remaining component they merge first after at least $q+1$ steps by \eqref{corr}. Its degree $v$ to the first coordinate is also its degree to either second coordinate. Thus \eqref{genusgrowth} and Riemann--Hurwitz give $2g-2\ge\eta a^{q+1}v$ for this component. Summation yields
\[
           \eta a^{q+1}(e^2-ea^q)\le4e^2,\qquad e\le 2a^q=:D .
\]
This bound is independent of both base values and the witnessing depth.

Attach at most three correspondences as edges of a tree, each attachment identifying one coordinate and introducing one new variable. For each chosen tuple over a geometric generic root take the component containing that tuple and normalize at each step. Both projections of every edge are finite dominant, so the component still dominates the root. At step $i$ its degrees to all coordinates agree and are at most $D^i$. The new cover of the preceding curve has degree at most $D$ and at most $2D\cdot D^{i-1}$ possible branch values by pullback, so adds ramification at most $2D^{i+1}$. Riemann--Hurwitz gives genus at most $G=1+3D^4$. Choose $H\ge h$ with $\eta a^{H+1}>2G+2$. Any two variables over the same base point on this tree that eventually merge already merge by $H$, by \eqref{genusgrowth}.

For a generic $x$ compare any two choices of $y$ along correspondences from $z$ to $w$. The two-edge tree shows they have the same $H$-step value. This value descends by separability to a rational function
\[
                 B_{z,w}(x)=R_w^{[H]}(y)
\]
of degree $a^H$ by equality of projection degrees. In particular $B_{z,z}=R_z^{[H]}$ by the diagonal. For $z\sim w\sim u$, attach a $w,u$ edge at $y$ and a $z,u$ edge at $x$. The two new variables over $u$ eventually merge by \eqref{corr}. The three-edge bound gives
\begin{equation}\label{cocycle}
                         B_{w,u}(y)=B_{z,u}(x).
\end{equation}
This avoids any assumption that the composition of two correspondences has low genus.

\subsection{A common function field}

In $\Omega(X)$ set $K_z=\Omega(B_{z,u}(X):u\sim z)$. Under the two embeddings into the field of a correspondence, $K_z,K_w$ agree by \eqref{cocycle}, generator by generator. The identifications are independent of the chosen correspondence and satisfy the composition law.

There is a single formula $L_t\in\C(t)(X)$ generating these fields after substitution. Indeed with $V=R_t^{[H]}(X)$ view $K_t$ as a subspace of $\Omega(X)$ over $\Omega(V)$ with ambient basis $1,X,\ldots,X^{a^H-1}$. All automorphisms of $\Omega$ fixing $\C(t)$ permute the labels and preserve the definition of the generators. The unique reduced row echelon matrix thus has entries in $\C(t)(V)$. Its span there is a field, by multiplication closure and finite dimensionality, and Lüroth's theorem gives a generator $L_t$. Extending constants and transporting $t$ to $z$ gives $K_z=\Omega(L_z)$. In particular $R_z^{[H]}=U_z L_z$ for some rational $U_z$, writing composition by juxtaposition.

There are fractional linear $\gamma_{z,w}$ and degree-$a$ rational functions $Q_z$ with
\begin{equation}\label{quot}
 L_w(y)=\gamma_{z,w}L_z(x),\qquad L_{g z}R_z=Q_z L_z,\qquad
 Q_w\gamma_{z,w}=\gamma_{g z,g w}Q_z .
\end{equation}
The first identity expresses the identification of rational fields. For the second let $u\sim gz$ and choose $gw=u$, so $w\sim z$. The image of a $z,w$ correspondence under $(R_z,R_w)$ is a $gz,u$ correspondence by \eqref{corr} and Riemann--Hurwitz. Hence
\[
             B_{gz,u}(R_z x)=R_{g^H w}(B_{z,w}(x))\in K_z.
\]
This proves the required inclusion of fields. Uniqueness descends $Q_t$ to $\C(t)$, and degrees give $\deg Q_t=a$. Applying the first identity to the image correspondence gives the third.

\subsection{Three critical points determine the coordinate}

Let $E_r(z)=\Crit(Q_z^{[r]})$ as a set. The last identity of \eqref{quot} transports each $E_r(z)$ bijectively to $E_r(w)$. For some $r$ it has at least three points. Otherwise the nested sets all consist of the same two points at each $z$, by Riemann--Hurwitz, and $Q_z^{-1}E_1(gz)\subset E_1(z)$. In coordinates taking the pairs to zero and infinity, the quotient actions are scalar multiples of powers with exponents $\pm a$. Postcompose $L_z$ with that coordinate and denote the result by $\widetilde L_z$. For a primitive $a^n$th root $\zeta$, take a component of
\[
                        \widetilde L_z(y)=\zeta\widetilde L_z(x).
\]
Its genus is bounded by the arithmetic genus bound for its bounded bidegree. The quotient values first coincide at $n$. The original values can meet no earlier, and they do meet by $n+H$ since $R_{g^nz}^{[H]}=U_{g^nz}L_{g^nz}$. This contradicts \eqref{genusgrowth} for large $n$.

Choose an ordered triple in $E_r(t)$ and let $M_t$ send it to $0,1,\infty$. Let $K'$ be generated over $\C(t)$ by all coordinates of $E_r(t)$. For $s\ge r$ we claim $M_t(E_s(t))\subset\PP^1(\C)$. Transport the data by any $\C$-automorphism $\rho$ of $\Omega$ sending $t$ to $w\sim t$, then return by $\gamma_{t,w}^{-1}$. The triple becomes one of finitely many triples in $E_r(t)$, and the point becomes a member of $E_s(t)$. Thus each normalized value has only finitely many images under these transports. A nonconstant element would make $t$ algebraic over the field it generates over $\C$, allowing only finitely many $w$. This proves the claim.

Consequently $E_{r+1}(t)$ is defined pointwise over $K'$. Since $Q_t^{-1}E_r(gt)\subset E_{r+1}(t)$, the field satisfies $\sigma K'\subset K'$ and the corresponding finite base cover carries a lift. The function
\[
                           Q_0=(\sigma M_t) Q_t M_t^{-1}
\]
is constant in the base. Indeed its transports have the form
\[
       \rho Q_0=\big((\rho\sigma M_t)\gamma_{gt,gw}\big)
                   Q_t\big((\rho M_t)\gamma_{t,w}\big)^{-1}.
\]
Both parentheses normalize triples from fixed finite sets, respectively $E_r(gt)$ and $E_r(t)$. This does not require $\rho$ and $\sigma$ to commute. The same finite-image argument applied to normalized coefficient ratios gives the assertion.

Finally put $F=M_tL_t$, of fibre degree $d_0>0$. On the cover we have $(\sigma F)R=Q_0 F$. For a horizontal lift $D$ of $C_j$ let $n(D)$ be its degree over the original $t$-line and $w(D)$ its degree under $F$. If it maps to $D'$ with degree $e$, then
\[
                e n(D')=b n(D),\qquad e w(D')=a w(D).
\]
As $a=b$, their ratio is constant down to a member of the finite list over $C_0$. Thus $w(D)/n(D)$ is bounded. If $c=\deg(D/C_j)$, the fixed homogeneous presentation of $F$ gives
\[
             |w(D)-d_0 c l_j|\le C n(D),\qquad n(D)=c m_j
\]
by the calculation in \eqref{degrees}, since its coefficients live on a fixed finite base cover. This bounds $l_j/m_j$, a contradiction. The proof of \Cref{rigid} is complete.

%% file: sections/volume.tex
\section{Affine surfaces and logarithmic forms}\label{aff}

\begin{theorem}\label{B}
On a normal integral affine surface $U$, a dense orbit of a dominant endomorphism has no recurrent curve.
\end{theorem}

\begin{proof}[Reduction to dynamics at infinity]
Fix an affine embedding, normalize the projective closure, and resolve at infinity with simple normal crossings boundary. Resolve the interior singularities separately, obtaining a smooth projective $X$ with $W\to U$ proper birational, an isomorphism over $U_{\rm sm}$, and boundary $B=X\setminus W$. Write $H$ for the full pullback of the hyperplane at infinity, big and nef with positive integral coefficients on precisely $B$. The boundary is connected by connectedness of an ample divisor on a normal projective surface and connectedness of resolution fibres.

Assume recurrence. The smooth model has irregularity zero. Otherwise its Albanese morphism is nonconstant. Its composition with the induced rational self-map extends to a morphism \cite[Theorem 3.2]{AV}, since exceptional rational curves map to points in abelian varieties, and factors by the Albanese property through a translated group endomorphism. The orbit tail avoids the finitely many singular points so projects to an orbit. It returns infinitely often to a point because recurrent curves are rational by \Cref{chain}. This contradicts density of the image. Also all units are constant by \Cref{fibaff}.

By \Cref{forms} below $H^0(X,K_X+B)=0$. The residue sequence
\[
      0\to\omega_X\to\omega_X(B)\to\omega_B\to0
\]
and $H^1(X,\omega_X)=0$ give $h^1(B,\cO_B)=0$ by duality. The normalization sequence expresses this dimension as the sum of component genera and the first Betti number of the dual multigraph. Thus $B$ is a tree of smooth rational curves.

For precisely these remaining surfaces \Cref{unequal,equalcase} exclude recurrence in the two cases $\lambda^2>\delta$ and $\lambda^2=\delta$ for the first dynamical degree defined below. The latter argument may return to \Cref{fibaff}. Its proof used only the earlier fibre bounds and the independent complete-fibre argument of \Cref{fast}.
\end{proof}

\subsection{An analytic limit near singular points}

\begin{proposition}\label{forms}
If $H^0(X,e(K_X+B))\ne0$ for some integer $e>0$, then \eqref{times} holds on $U$ without using the curve bounds of Section~1.
\end{proposition}
\begin{proof}
The rational lift of $f$ preserves this space by pullback. At a prime in $W$ its generic image is in $W$ by properness of the resolution over $U$. At a boundary prime with parameter $u$ a logarithmic differential pulls back locally to a multiple of $du/u$ plus a regular differential. In a wedge at most one pole remains, and the same argument applies to each tensor factor. Checking the generic points of divisors suffices by normality. Dominance in characteristic zero gives injectivity. Take an eigenform $\omega\ne0$ with $f^*\omega=c\omega$, $c\ne0$. It is regular on the full resolution above $U$.

\paragraph{Volume near the singularities.}
Extend $f$ to a polynomial map $F_0$ of ambient affine $m$-space. Set $s=\max(1,\#\Sing U)$. Principalize on $W$ the pullbacks of all singular point ideals with simple normal crossings support \cite[Theorem 1.0.1]{Wlo}, taking $M\ge1$ bounding every coefficient. Include the points, components, equations, initial point and eigenidentity in fixed finitely generated data. As in the smooth parameter construction of \Cref{avoid}, choose an embedding into a finite unramified extension $L/\Q_p$ making the point and $F_0$ integral, $c$ a unit, and
\[
                         p>2,\qquad p^{1/(2M)}>\delta^{ms}.
\]
This step only preserves finitely many integrality and unit conditions and uses no orbit avoidance.

Normalize $v(p)=1$, and write $|\cdot|_L$ for the Haar modulus. In smooth coordinates with $\omega=h(du\wedge dw)^{\otimes e}$ use measure $d\mu=|h|_L^{1/e}|du\,dw|$. For a singular point $Q$ one has
\begin{equation}\label{vol}
 \mu\{z\in U_{\rm sm}(L)\cap\cO_L^m:\min_i v(z_i-Q_i)\ge j\}
                                      \le C p^{-j/(2M)}.
\end{equation}
The inverse of the integral compact set under the proper resolution is compact. On a finite covering by relatively compact charts the ideal is monomial $u^\alpha w^\beta$ up to units, with exponents at most $M$. In a neighbourhood one generator realizes the ideal up to a unit. Thus one coordinate has valuation at least $j/(2M)-O(1)$, and the density upstairs is bounded by regularity. Away from the support the set is empty for large $j$. This proves \eqref{vol}. For any compact open ball $D$ in the smooth locus,
\begin{equation}\label{volume2}
             \mu(D)\le\delta^i\mu(f^i(D)\cap U_{\rm sm}(L)).
\end{equation}
Indeed discard the proper algebraic loci where the iterate fails to be finite étale over a good open set and their inverse images, of measure zero on the smooth charts. Partition into injective pieces and apply local change of variables \cite[Theorem 2.3]{FV}. The multiplier is a unit and there are at most $\delta^i$ inverse points on the good open.

\paragraph{An idempotent return map.}
For an infinite orbit choose a smooth point $x$ on its tail whose reduction is periodic of period $l$. On $x+p\cO_L^m$ scale by $x+pz$ and write $G$ for the return $F_0^l$ in unit coordinates. For every iterate $G^i$, each coefficient of total degree $r\ge1$ is divisible by $p^{r-1}$ because the unscaled iterate is integral polynomial. Modulo $p^N$ only finitely many coefficient lists occur. Powers in this finite semigroup are eventually periodic, so $G^{j!}$ and $G^{2j!}$ eventually have the same fixed value modulo each $p^N$. Thus $G^{j!}$ converges in the Gauss norm to an integral restricted power series map $P_0$ with $P_0^2=P_0$, $P_0G=GP_0$ by continuity of composition.

The scaled surface in the residue ball is closed and preserved by $P_0$. Take a small smooth compact open parameter ball $D$ about $x$ in this surface. Shrink and rescale its parameters so that its embedding has Gauss norm at most one, by the convergent power series at the centre. This ensures composition on the entire parameter ball in the Tate algebra. It has positive measure since the form cannot vanish identically on an analytic open set. We suppress scaling in volume estimates.

\paragraph{Excluding collapse to a singular point.}
If $P_0(D)$ consists of singular points it is a singleton $Q$, by applying the integral domain property of the Tate algebra to the product of the possible linear factors in each coordinate. Every $f^iQ$ is singular. Otherwise $f^{lj!+i}$ on $D$ would converge locally analytically to a smooth constant, with derivatives tending to zero in smooth charts. The pullback of $\omega$ would tend to zero, impossible where $\omega$ is nonzero since $c$ is a unit.

Thus $Q'=f^a Q$ is periodic for some $a\ge0$, with period $r\le s$. On $f^a(D)$ the maps $f^{lj!}$ converge uniformly to $Q'$. Since eventually $r$ divides $lj!$ and integral polynomial maps are nonexpanding, all $f^{rn}$ there converge uniformly to $Q'$. After a common $n_0$ the displacements have minimum coordinate valuation at least one. If that valuation is $h<\infty$, divide by $p^h$ and reduce. Subsequent normalized displacements evolve linearly by the derivative of $F_0^r$ at $Q'$ modulo $p$, until zero. Since they do reach zero, they do so within $m$ returns by stabilization of kernels. Thus every $m$ returns increase the minimum valuation by at least one. By \eqref{vol} and \eqref{volume2},
\[
         0<\mu(D)\le \delta^{a+rn_0+rmj} C p^{-(j+1)/(2M)}\longrightarrow0 .
\]
It is essential here that $r$ is bounded by the characteristic-zero singularity count, independently of $l$.

\paragraph{Interpolation.}
Some subball maps under $P_0$ into a smooth chart. Passing to the limit gives $P_0^*\omega=\omega$ there, since $c^{lj!}\to1$ by compactness of the unit group modulo each precision. At a point of nonvanishing the derivative has full rank. By the inverse function theorem the image contains a smooth open ball $O$ on which $P_0$ is the identity by idempotence. On a smaller nonempty compact open subball of $D$ with limit image inside $O$, one large factorial iterate $G^i$ has image inside $O$. Thus $P_0G^i=G^i$ on that subball and hence on all of $D$ by the identity theorem in its original parameters. This includes the actual point $x$.

The subsequent returns remain fixed by $P_0$ by commutation. Choose a factorial $b$ with $G^b\equiv P_0\bmod p$ coefficientwise. The map $z\mapsto z+G^b(z)-P_0(z)$ agrees with $G^b$ on this fixed set and is congruent to the identity. Apply \cite[Theorem 1]{Poonen}, undo scaling and compose with $F_0^i$ for $0\le i<lb$. Each target equation on each late time class is a restricted analytic function with finitely many zeros unless identically zero. This gives \eqref{times}.
\end{proof}

%% file: sections/boundary.tex
\section{Intersection spaces and limits of branches}\label{boundary}

We need two versions of the same limiting argument. For the remaining affine case the boundary supports a big divisor and its classes retain their actual coefficients. For the complete rational fibres of \Cref{C} the boundary may have degenerate intersection matrix. We use the full space there and again for arbitrary open surfaces in \Cref{limitcurve}. Branches measure only the restriction of a functional to boundary divisors. All blowups used to measure a boundary branch are at infinity.

\subsection{The two spaces}

Start with a normal completion $X_0$ smooth along its reduced simple normal crossings boundary, obtained without changing $U$. For the fibred case first take the graph so the map to the completed base is regular. Let $X$ be a smooth resolution also resolving the interior. On $X$ and all point blowups use numerical real divisor classes with the intersection pairing $(\ ,\ )$. In their direct limit under full pullback, a blowup adds an orthogonal direction of square $-1$ represented by the full transform of its exceptional curve. Complete in the norm
\[
                 \|z\|_H^2=2(z,H)^2/H^2-z^2
\]
for a big nef class $H$ on $X$. This gives the numerical Picard--Manin space. Projection onto a finite model, called the trace there, is pushforward. A class realized by pullback from one model is called Cartier. Every positive-square direction gives an equivalent norm by orthogonal decomposition and Cauchy--Schwarz. The cone
\[
            \mathcal C=\{z:z^2\ge0,\ (z,H)>0\}
\]
has weakly compact slice $(z,H)=1$, a closed Hilbert ball in the negative directions. Pairings within the cone are nonnegative with equality only on one isotropic ray, by the same decomposition.

All data for a sequence argument can be taken over a countable algebraically closed subfield $k\subset\C$, containing the original data and the curves. Include representatives for the numerical lattice on $X$ and any fixed fibrations used. The models over $k$ admit a countable cofinal sequence by taking common resolutions. This gives a separable Hilbert space and sequential weak compactness on bounded sets. Equivalently one can take these coordinates inside the complex space. At a blowup centre first appearing outside $k$ at most one of the distinct $k$-curves passes through it, since pairwise intersections are defined over $k$. Hence limits have zero additional coordinates. Pullbacks of the chosen finite data can be resolved over $k$.

In the affine case after the reductions in \Cref{aff}, take $H$ as there and work in the closed subspace $\mathcal H$ spanned by boundary divisors on all boundary models. Their actual coefficients are determined by numerical classes. Indeed a real relation would give an integral one by rationality of the lattice. Since $\Pic^0(X)=0$ a positive multiple would be principal, giving a unit on $U$ by normality. Every unit is constant. This also holds after further blowups at infinity. The boundary subspace contains $H$, so its orthogonal complement is negative definite. In the complete-fibre and general quasi-projective cases use the full space for $\mathcal H$, with $H$ very ample on $X$. Write $B_0$ for the reduced boundary on $X_0$ in that case. In the affine case set $B_0=H$, with its multiplicities. Always take full pullbacks of $B_0$.

\paragraph{Operators.}
Let $A=f^*$, defined on Cartier classes by resolving the rational map to the model representing the class. This is functorial in the direct limit. It preserves the boundary subspace because a target boundary divisor pulls back to a divisor at infinity, by regularity on $U$ (resolve to a target retaining the normal interior). The projection formula gives
\[
                     (Az,Aw)=\delta(z,w).
\]
Thus $A$ extends boundedly, using the equivalent norm with $AH$ as positive direction. Denote its intersection adjoint in the chosen space by $A^\dagger$. In the boundary space this is total pushforward followed by orthogonal projection. Put
\[
       d=\sqrt\delta,\quad T=A/d,\quad P=A^\dagger/d,\quad PT=1,\quad
       s_n=(T^nH,H),\quad \lambda=\lim_n(A^n H,H)^{1/n}.
\]
The last quantity is the first dynamical degree, independent of the big nef test class by comparing positive-square vectors in the cone order, as in \cite[Propositions 2.3 and 3.1]{BFJ}. Pullback preserves $\mathcal C$ by the pairing identity and positivity on $H$. Since $z-TPz$ is perpendicular to the image of $T$, we have
\begin{equation}\label{ineq}
        (Pz)^2\ge z^2,\qquad (Pz)^2=z^2\ \Longleftrightarrow\ z=TPz .
\end{equation}
Also $(Pz,H)=(z,TH)>0$ for $z\in\mathcal C$, so $P$ preserves the cone. In particular $\lambda\ge d$ by the reverse Cauchy inequality in $\mathcal C$ applied to $T^nH,H$.

When $\lambda>d$ put $\mu=\delta/\lambda$. By \cite[Theorem 3.5 and Corollary 3.6]{BFJ} there are $\Theta,\Xi\in\mathcal C$ with
\begin{equation}\label{spectral}
\begin{gathered}
 A\Theta=\lambda\Theta,\quad A^\dagger\Theta=\mu\Theta,\quad
 A^\dagger\Xi=\lambda\Xi,\quad \Theta^2=0,\quad(\Theta,\Xi)=1,\\
 \lambda^{-n} A^n z\longrightarrow(z,\Xi)\Theta,\qquad
 \lambda^{-n}(A^\dagger)^n z\longrightarrow(z,\Theta)\Xi .
\end{gathered}
\end{equation}
The errors are $O((d/\lambda)^n\|z\|_H)$ by the operator estimates in that theorem. To restrict to the numerical or boundary subspace, the pullback limit of $H$ lies in that subspace and the other eigenvector is projected to it. Projection preserves the pairing with $\Theta$, and the orthogonal complement is invariant under total pushforward, so projecting after $n$ steps agrees with iterating the projected operator. The finite traces of $\Theta$ are nef, by taking limits of nef pullbacks and pushing to lower models. In the affine case they are also effective boundary divisors.

\subsection{Orders and blowups}\label{orders}

A branch at infinity means a marked point of a normalized curve as in \Cref{chain}. Its order $w$ on a boundary divisor is the order of a local equation on the normalized branch. For a real valuation of the function field trivial on $k$, centred at infinity, use the same local evaluation. Normalize by $v(B_0)=1$. On a boundary model with $B_0=\sum h_i E_i$ the numbers
\[
                         p_i(v)=h_i v(E_i)
\]
give barycentric coordinates on its dual graph since they sum to one and are supported on a vertex or an edge. At a blowup with centre $p$ the value on the new exceptional curve equals $v(\mathfrak m_p)$, the minimum of the orders of local parameters if centred at $p$, and zero otherwise. Blowing up a crossing subdivides the edge with new coefficient $h_i+h_j$, while blowing up a free point (on a single boundary component) attaches an edge contracted by projection. In the former case the new vertex projects with weights $h_i,h_j$ divided by their sum. If needed subdivide first to separate multiple edges.

In the affine case these data describe the compact space $\mathcal V$ of normalized semivaluations of $k[U]$, including branch orders which may be infinite on a nonzero function. We use the convention $v(0)=+\infty$, $v(ab)=v(a)+v(b)$, $v(a+b)\ge\min(v(a),v(b))$, and $v(k^\times)=0$. For affine coordinates $x_i$ normalization is $-\min(0,v(x_1),\ldots,v(x_m))=1$. Each polynomial value is bounded below by minus its degree, so these closed conditions in a countable product of compact extended intervals give compactness. We recall the model description of \cite[Propositions 7.19--7.20]{Abb}. Evaluations of boundary divisors are continuous and separate points. For instance, use a boundary-supported ample divisor $B$ on a model retaining the normal interior, obtained from a large hyperplane pullback minus a relatively anti-ample effective exceptional divisor. For integral $D$ write $D=nB-(nB-D)$ with both terms globally generated. Taking minima of the values of the generating functions for $nB-D$ minus the corresponding minima for $nB$ computes $v(D)$. Conversely, for $u\in k[U]\setminus0$ choose $m$ with $mH+\operatorname{div}u$ effective. Principalize the sum of the ideals of this divisor and $(m+N)H$. The resulting boundary divisor has value $m+\min(v(u),N)$, recovering $v(u)$ as $N$ increases.

Each graph point is realized by a divisorial or monomial valuation, using local parameters at a crossing. Compactness, separation and common refinements therefore identify $\mathcal V$ with the graph inverse limit. In the affine case the graphs are trees. To see the arc structure concretely, give the initial edges positive lengths, retain lengths and linear coordinates under subdivision and assign summable positive lengths to successively attached edges on a cofinal tower. The completion of the increasing union realizes the inverse limit since projection changes distances by at most twice the sum of remaining attachment lengths. Finite paths extend only at the ends under refinement. Thus there is a unique arc between any two points. An interior point of an arc lies on a finite edge or vertex, and a branch point is divisorial. Directions at a vertex correspond to distinct closed points of its component, including crossings. This metric is used only for the topology of the tree.

On either type of boundary a finite positive sum of normalized valuations as a functional on actual boundary divisors determines its atoms and masses uniquely. Distinct valuations are separated after finitely many blowups. In fact, resolving the zero and pole curves of a function leaves only monomials in the boundary equations times units at the centres after separating from transverse nonboundary curves. A true valuation leaves any such transverse curve in finitely many steps since each continued blowup subtracts a fixed positive value from its finite order. Thus all function values are recovered. Subdividing further makes the vertex supports of the barycentric coordinates of finitely many distinct points disjoint, since repeated crossing subdivisions give a dense subdivision. Summing the vertex masses separately recovers each weight. The same reasoning using the graph description applies to affine semivaluations.

\paragraph{Types of valuations.}
We use the description by centres (compare \cite[Propositions 4.17--4.19]{Abb}). A divisorial valuation is proportional to the order of a boundary prime on a finite model. Every other real field valuation here has a closed centre on each model and residue field $k$. Indeed, on resolving the map to the line defined by any function of value zero, its residue is its value at the closed centre. Its value group has rational rank at most two, since functions with rationally independent values are algebraically independent. In rational rank two resolve the divisors of two such functions. The two parameters then have irrational ratio and the valuation is monomial, since every expansion has a unique term of least weight. One can take both axes in the boundary by continuing blowups until a crossing is reached (subtract the boundary weight from a larger transverse weight while the centre is free). We call this type irrational. In rational rank one a nondivisorial valuation has infinitely many free centres because successive crossing blowups subtract the smaller of two commensurable weights until equality, then the next centre is free unless divisorial. A nondivisorial field valuation eventually leaves the strict transform of each fixed boundary component, by the same subtraction argument.

\subsection{Limits of actual curves}

In the affine case let $Z_{v,Y}$ be the vector on the boundary space of a model $Y$ determined by $(Z_{v,Y},D)=v(D)$. The intersection form there is nondegenerate. The compatible traces define a functional $Z_v$ initially on Cartier classes. We use positive multiples without normalizing when convenient. At a point blowup the trace is the old pullback minus $v(\mathfrak m_p)$ times the exceptional class. Thus membership in $\mathcal H$ is exactly square summability of these multiplicities. If a positive finite sum belongs, so does each term, by coordinatewise nonnegativity. A semivaluation with a nonzero kernel cannot belong to the space since it is a branch of the curve defined by its prime kernel, and after resolution repeated blowups of its transverse intersection give infinitely many identical positive orders \cite[Corollary 11.9]{Abb}. One must also exclude a formal curve valuation whose restriction to the function field has zero kernel. Such a valuation has discrete value group. More generally, a nondivisorial field valuation with discrete group has a positive lower bound on the multiplicity at every successive closed centre, contrary to square summability. Thus the remaining nondivisorial atoms with finite norm and rational rank one are infinitely singular in the terminology of \cite[\S\S4.2.3--4.2.4 and Corollary 4.14]{Abb}. In the full space the same exclusion holds for each atom with positive limiting mass, since the exceptional coordinates have the same sign.

For a field valuation put $f_\#v(u)=v(f^*u)$. Resolving the map to each target model and evaluating local equations gives
\begin{equation}\label{pushv}
            A^\dagger Z_v=Z_{f_\#v}
\end{equation}
as functionals, with right side zero if the centre has entered $U$. When the left vector has finite norm this is also an identity of vectors. The same evaluation rule applies to branches with nonconstant image.

Put $e_j=H\cdot\overline C_j$ on the initial model, with strict closure understood. On every higher model take the functional $\beta_j$ of intersection with the strict curve divided by $e_j$, restricted to the chosen space. On boundary divisors $D$ it satisfies
\begin{equation}\label{mass}
      \beta_j(D)=\sum_i \frac{m_{j,i}}{e_j}v_{j,i}(D),\quad
      m_{j,i}=w_{j,i}(B_0),\quad v_{j,i}=w_{j,i}/m_{j,i},
\end{equation}
where $w_{j,i}$ are the orders of the at most two marked branches. Here $m_{j,i}$ measures only boundary order and is distinct from horizontal degree $m_j$. The masses sum to one in the affine case and are bounded in the full space by comparison with the ample $H$.

\begin{lemma}\label{limits}
From any sequence of distinct indices one can extract a subsequence converging on every finite model to $\beta\in\mathcal C$ with $(\beta,H)=1$. On boundary divisors this limit is a positive combination of at most two normalized field valuations, allowing the empty combination if all masses vanish. In the affine case $\beta=\sum_i a_i Z_{v_i}$ with each atom of finite norm. The limit set $\cL$ as $j\to+\infty$ is weakly compact and
\begin{equation}\label{onto}
                     p(\cL)=\cL,\qquad p(z)=Pz/(Pz,H).
\end{equation}
\end{lemma}
\begin{proof}
On each fixed smooth model choose a very ample class $J$ and take $r$ large enough that $rH-J$ is represented by an effective divisor. Omitting its finitely many components bounds the $J$-degrees after normalization. Bounded ample degree controls all numerical coordinates by testing against ample perturbations. A limit is nef since distinct curves have nonnegative mutual intersections and each fixed curve is eventually different. In particular the square is nonnegative. Projection to the boundary space if used removes only negative directions, so the square remains nonnegative. We do not infer nefness of the projection. On all models the traces thus have norm bounded by $\sqrt{2/H^2}$, giving a vector in the completion. Take simultaneous subsequences by countability. In the affine case use compactness of $\mathcal V$ and the multiplicity observation above.

In the full space pass also to limits of masses and barycentric coordinates. For a positive limiting mass the normalized orders on every fixed nonzero function have finite limits after extraction. Indeed take a diagonal subsequence in the extended real line, omitting the finitely many curves in any fixed divisor. Resolve the zero and pole curves against the boundary. Unbounded absolute value is possible only through increasing contact with a transverse nonboundary component at a free point of a component of coefficient $c$ in $B_0$. There are only finitely many such points for a fixed resolution. Along that component of the function divisor, each of arbitrarily many successive blowups would give limiting normalized multiplicity $1/c$, since each subtracts $1/c$ from the transverse order. The positive mass and nonnegative contributions in \eqref{mass} would force infinitely many exceptional coordinates of $\beta$ bounded away from zero. This contradicts finite norm. The valuation laws pass to the limit. Its evaluations agree with the limiting boundary data by resolving the same functions and separating transverse curves, or by taking the minima for the point ideals. More explicitly, on a projective model express a divisor as the difference of two globally generated divisors and evaluate each by the negative minimum on a generating set in rational-function coordinates. These finitely many functions restrict nontrivially to the generic points of all but finitely many curves, so the formula passes to the limit.

On the bounded set of limiting vectors the finite traces determine the weak topology. The set of tail limits is closed there by diagonal selection, hence weakly compact. On Cartier tests the projection formula on a resolved graph gives
\[
                 A^\dagger\beta_j=(k_j e_{j-1}/e_j)\beta_{j-1}.
\]
The curves dominate their successors so this uses strict transforms and the degree of the induced map. On the stabilized tail the individual orders also satisfy $f_\# w_{j,i}=k_j w_{j-1,i}$ by total ramification, with compatible labels. This identity for branches is tested on boundary divisors, or on functions restricting generically to nonzero finite functions on the curves. It does not turn a branch order into a valuation of the whole surface field. The normalization denominator in \eqref{onto} is positive on $\mathcal C$. Taking adjacent subsequences in either direction proves \eqref{onto}.
\end{proof}

\subsection{Uniform evaluation on branches}\label{uniform}

In the affine case Hilbert convergence alone need not allow evaluation on a curve branch. We will use the following stronger statement. Inequalities of boundary divisors mean coefficientwise inequalities on every model, with full pullback of Cartier divisors.

\begin{lemma}\label{uniformlemma}
For $\Theta=\sum_{i=1}^r a_i Z_{v_i}\in\mathcal H$ with $r$ finite, $a_i>0$ and $v_i(H)=1$, the traces viewed as Cartier classes satisfy
\[
             0\le\Theta_Y-\Theta\le\eps H
\]
for every $\eps>0$ and every sufficiently high model $Y$. Thus $u(v)=\lim_Y v(\Theta_Y)$ is continuous on $\mathcal V$ and equals $(Z_v,\Theta)$ when $Z_v$ has finite norm.
\end{lemma}
\begin{proof}
On any $Z$ above $Y$ put $D=\pi^*\Theta_Y-\Theta_Z=\sum d_i E_i$. It is effective exceptional by nonnegative added multiplicities. Write $H=\sum h_i E_i$, $r_i=d_i/h_i$, and
\[
            \eta=-D^2=\Theta_Y^2-\Theta_Z^2
                 =D\cdot\Theta_Z=\sum_j a_j v_j(D).
\]
This is at most $\Theta_Y^2-\Theta^2\to0$. A positive maximum $r_i$ occurs at some new component with $\Theta_Z E_i>0$. Otherwise $D E_i=H E_i=0$ on every maximizing component, and
\[
                 0=\sum_{k\ne i} h_k(r_k-r_i) E_k E_i
\]
propagates the maximum to an old component, where it is zero. Some $v_j$ has positive barycentric coordinate there, so at that vertex or a neighbour $k$ it has weight at least $1/2$. Then $r_k\le2\eta/a_j$. Expanding the square gives
\[
     \sum_{i<k} h_i h_k (E_i E_k)(r_i-r_k)^2
           =-D^2+\sum_i h_i r_i^2(H E_i)=\eta ,
\]
since the nonzero coefficients occur only above points. The $h_i$ are positive integers, hence $\max r_i\le2\eta/\min a_j+\sqrt\eta$, uniformly over $Z$. This proves the inequalities. They make the evaluations uniformly Cauchy on $\mathcal V$, and the pairing assertion follows from convergence of traces in norm.
\end{proof}

\subsection{Field extensions and inverse valuations}\label{extend}

For a finite field extension we keep the valuation scale fixed by restriction to the base. We write $K\hookrightarrow L$ for target and source function fields via $f^*$, take a normal closure $M/K$ and put $\mathcal G=\Gal(M/K)$. For a target valuation $v$ centred at infinity define
\[
       \mathcal A_v(D)=\frac{\delta}{|\mathcal G|}
                    \sum_{\sigma\in\mathcal G}((\sigma\widetilde v)|_L)(D)
\]
using any extension $\widetilde v$ to $M$. All extensions are conjugate, and residue characteristic zero gives the degree identity $\sum e_i f_i=\delta$ for ramification indices and residue degrees \cite[Corollary 2.4 and Theorem 4.1]{Kuhl}. All extensions have centre at infinity since the morphism is regular on $U$.

\begin{lemma}\label{extension}
Suppose $\Theta$ in the chosen space has evaluations $\sum r_i v_i$ on all boundary divisors for a finite list of normalized field valuations with $r_i>0$. Fix a target completion and resolve the map to it. For a Cartier boundary divisor $D$ on this source or higher, with support mapping entirely into the target boundary, we have
\begin{equation}\label{average}
                         (A\Theta,D)=\sum_i r_i\mathcal A_{v_i}(D).
\end{equation}
\end{lemma}
\begin{proof}
For a target boundary prime $E$ on any higher model, resolve the map to this model on a common source refinement. The coefficient of $E$ in the pushforward of the full transform of $D$ is
\[
                  \sum_{F\to E}[k(F):k(E)]\,\ord_F(D)
                       =\mathcal A_{\ord_E}(D).
\]
Each extension of $\ord_E$ has centre dominating $E$ by properness, hence a prime $F$, and equals $\ord_F/e_F$. Its proportion in the conjugate sum is $e_F[k(F):k(E)]/\delta$ by multiplicativity in towers and the degree identity. This proves the formula. The support condition ensures that the pushforward has no interior components, even when a source boundary curve maps into the interior on another part of the model.

Use the target trace $\Theta_Y$ in the left hand side. By projection formula the contribution of $v_i$ is $r_i$ times the convex combination of $\mathcal A_{\ord_E/h_E}(D)$ with weights $h_Ev_i(E)$ over the boundary of $Y$. As $Y$ increases, all vertices with positive weight converge to $v_i$ on each fixed model. Indeed a newly attached edge projects to its attachment point, and crossing subdivisions of an edge have projected lengths proportional to $1/(h_E h_F)$ for adjacent endpoints. This follows inductively from the sum rule for the new coefficient. The intervals still containing a given interior coordinate shrink to zero along a cofinal refinement. Resolving each given function and separating its transverse components then gives convergence on functions.

The conjugate average is continuous under this convergence. For every nonzero element of $M$ an algebraic equation with nonzero leading and constant terms bounds its possible values on both sides, since a unique least term is impossible. Extract a pointwise converging subsequence of extensions using countability. Its limit extends $v_i$, so conjugacy makes the limiting sum independent of choices. Evaluation on $D$ is continuous by the globally generated divisor description in \Cref{limits}. Finally $\Theta_Y\to\Theta$ in norm on a cofinal sequence of full models (including interior refinements in the full space), and $A$ is bounded. This proves \eqref{average}.
\end{proof}

If $A\Theta$ is proportional to $\Theta$ in this lemma, every inverse valuation ray of each $v_i$ belongs to the list. Otherwise separate the new valuation from the finitely many listed ones by blowups and use an effective test $D$ positive there and zero on the list. For a closed centre blow it up and take the exceptional component. For a divisorial centre use its strict transform after the other centres have left it. In both cases the component maps into the original target boundary by the choice of centre. This contradicts \eqref{average}. A second application in the affine case is
\begin{equation}\label{unique}
 z=Z_w,\quad Pz\ne0,\quad (Pz)^2=z^2
 \quad\Longrightarrow\quad f_\#w\text{ has a unique extension to }L.
\end{equation}
Indeed $z=TPz$ implies $A Z_{f_\# w}=\delta Z_w$ by \eqref{pushv}, and the same separation test applies. Both statements hold for all iterates.

A nondivisorial ray fixed with integer multiplier $c\ge1$ and with unique extension for this map of degree $\Delta$ satisfies
\begin{equation}\label{rank}
                 \Delta=[\Lambda:c\Lambda]\le c^{\operatorname{rank}_{\Q}\Lambda}
\end{equation}
for the value group $\Lambda$, since the residue field is $k$. The bound follows by taking representatives of any finite collection of distinct cosets and using the free abelian group they generate. In particular an infinitely singular valuation has right hand side $c$.

\subsection{Complete fibres of larger degree}\label{fastsection}

\begin{proposition}\label{fast}
In the complete rational fibre case of \Cref{comparison}, if $a>b$ there is no recurrent curve for a dense orbit, without using the curve bounds of Section~1.
\end{proposition}
\begin{proof}
Use the full space, and let $L$ now denote the general fibre class. We have $AL=bL$, $L^2=0$, $A^\dagger L=aL$. To compute the first dynamical degree, use product coordinates. The $n$-step fibre degree is $a^n$ and the coefficient degrees $D_n$ in the base satisfy $D_{n+1}\le aD_n+C b^n$ by substitution of homogeneous presentations. Thus $D_n=O(a^n)$, giving the upper bound on the product model and the fibre degree gives the lower bound. Hence $\lambda=a$. In \eqref{spectral} take $\Xi=L$, $(\Theta,L)=1$, so $A^\dagger\Theta=b\Theta$.

By \eqref{degrees} we have $l_j=O(m_j)$, hence $e_j\asymp m_j$ for $j\ge0$ by fixed birational coordinate changes. Thus $(\beta,L)$ is uniformly positive on $\cL$. If $\Theta/(\Theta,H)$ were absent, compactness and the cone equality case would give $\inf_{\beta\in\cL}(\beta,\Theta)>0$. The uniform pushforward convergence in \eqref{spectral} and surjectivity \eqref{onto} would give $\cL=\{L/(L,H)\}$, impossible since $L^2=0$. Therefore the boundary evaluations of $\Theta$ have the finite positive representation of \Cref{limits}. This describes evaluations only on actual boundary divisors, so the interior coordinates still require a separate argument. It is nonempty because a fibre over a missing base value is supported at infinity and pairs to one.

Testing $A^\dagger\Theta=b\Theta$ on boundary divisors shows that $f_\#$ permutes these atom rays. A valuation sent to the interior would contribute zero, and each target atom must be supplied by one of at most the same number of source atoms. After a power $h$ each is fixed with multiplier $b^h$ by comparing masses. Applying \Cref{extension} to $A^h\Theta=a^h\Theta$ shows every predecessor belongs to the list, hence is unique. A nondivisorial one would give $(ab)^h\le b^{2h}$ by \eqref{rank}, impossible.

On a model realizing the finitely many primes all higher point blowups at infinity have zero new coordinate for $\Theta$, by testing on the exceptional divisor. For the interior take the pullback $H_0$ of an ample divisor on $X_0$ before resolving interior singularities. By \eqref{spectral},
\[
                 a^{-n}A^n H_0\longrightarrow(H_0,L)\Theta,
                      \qquad (H_0,L)>0.
\]
Every iterate to $X_0$ is regular on $U$, so these pullbacks require no further interior blowups. Thus $\Theta$ is realized on one smooth model.

That model is rational by the product coordinates, so numerical and real linear equivalence agree. On a common graph $p,q$ the identity $q^*\Theta\sim_\R a p^*\Theta$ gives
$h_\Theta(x_{n+1})=a h_\Theta(x_n)+O(1)$
on the tail avoiding singularities. Only the finite model and finitely many representatives for the divisor classes need be defined over the height field. Summing the errors gives $h_\Theta(x_n)=c a^n+O(1)$. Along hits on $C_0$ its absolute value is bounded by a multiple of the base height plus a constant by comparison on the rational normalization. This is $O(b^n)$ for $b>1$ and $O(n+1)$ otherwise. Hence $c=0$. On $L_j\simeq\PP^1$ we have $h_\Theta=(\Theta\cdot\overline C_j)h_{\cO(1)}+O_j(1)$. The ordinary ample height on the line tends to infinity on the distinct lifted hits by Northcott, giving $\Theta\cdot\overline C_j=0$ for all $j$. The elementary observation below contradicts \Cref{bounded}.
\end{proof}

\begin{lemma}\label{orthogonal}
On a smooth projective surface of irregularity zero the integral curves orthogonal to a fixed nonzero nef class $\Theta$ of square zero have bounded degree.
\end{lemma}
\begin{proof}
In $\Theta^\perp/\R\Theta$ with negative intersection as inner product, nonzero images of distinct such primes have pairwise nonpositive inner products. Normalizing gives a separated subset of a compact sphere, hence a finite set. If infinitely many remain, two proportional to $\Theta$ are disjoint with rational ratio of classes. Since $\Pic^0=0$, some positive multiples are linearly equivalent and give a base-point-free pencil. All orthogonal curves lie in fibres, which bounds their degrees.
\end{proof}

%% file: sections/local.tex
\section{Local tests for periodic boundary valuations}\label{local}

We return to the affine setting of \Cref{aff}. Let $G=f^h$ fix a valuation ray. The local formulae, in particular the matrix in \Cref{irr}, require only this invariance. To exclude a ray using actual branches we additionally assume that the ray occurs with positive mass in some $\beta\in\cL$. Translate the indices of the original chain so the mark count is constant for $j\ge0$ as in \Cref{chain}. This preserves $\cL$. We keep that chain and compose its maps in blocks of $h$ steps. After choosing the corresponding subsequence in \eqref{mass}, actual normalized branches converge to this valuation. We follow the branches forward by $G$ until reaching one of $C_0,\ldots,C_{h-1}$. Their orders change by a common scale at each step because all marks are totally ramified. The tests below work even at a point of indeterminacy on a chosen completion.

\subsection{Direction along a component}

Suppose the ray is represented by $\ord_E$ for a boundary component $E$. Let $G_\#\ord_E=c\ord_E$, and let $g_E:E\to E$ have degree $b$, induced on the component. Thus $c$ is the transverse order and $bc\le\delta^h$. Such components are smooth rational curves. The following two tests will be used in different growth regimes.

\begin{lemma}\label{divtest}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $b<c$, branches converging to this ray cannot have $m_{j,i}$ strictly larger than all branch orders at levels $0,\ldots,j-1$ along an infinite subsequence.
\item If $b=c>1$ and some $W\in\mathcal H$ has $G^*W=cW$ and $(W,Z_{\ord_E})\ne0$, no sequence of branches at levels $j\to+\infty$ can converge to this ray.
\end{enumerate}
\end{lemma}
\begin{proof}
The centres eventually lie on $E$ because the normalized value on $E$ tends to $1/h_E$, where $h_E$ is its coefficient in $H$. Off a finite bad set on $E$, the map is regular, the source and target boundary have only that component, the map on $E$ is unramified, and the pullback of a transverse parameter is a unit times its $c$th power. Indeed remove crossings, their inverse images, indeterminacy points, ramification points and intersections with other components of the pullback of $E$. In completed local parameters the map is $(s,t)\mapsto(s^c,t)$ after taking a unit root and using the pulled-back longitudinal parameter. Put $K_j=k_j\cdots k_{j-h+1}$. At such a centre
\[
                   K_j\le c,\qquad c m_{j,i}=K_j m_{j-h,i}.
\]
For the inequality, base change the finite free completed map of rank $c$ along the target branch normalization and pass to its fraction field. The source branch gives a field quotient of degree $K_j$ by total ramification. Equivalently the image of the completed source local ring in the branch generates the fraction field of the completed branch. The equality follows by evaluating $H$. Thus a record as in (i) must have centre in the finite bad set.

In (ii) centres also range over a finite set. Enlarge the fixed finitely generated field once to define the model, $E\simeq\PP^1$, and $g_E$. Every centre has degree at most two, since the mark set on its normalized curve has size at most two over that field. Following the centre until a bad point or the terminal levels shows it is an iterated predecessor under $g_E$ of the finite bad set or the intersections of $E$ with the terminal curves. Their predecessors of degree at most two form a finite set by the degree-$b$ height recurrence and Northcott.

\paragraph{A fixed closed centre.}
Pass to a subsequence with centre $p$. Use parameters $(s,t)$ with $E=(s=0)$ and $t|_E$ a parameter at $p$. For the order $w$ of a branch put $m=w(s)$, $l=w(t)$, $\tau=l/m$. Then $\tau\to0$ because after blowing up $p$ the value $\min(m,l)/w(H)$ tends to zero whereas $m/w(H)\to1/h_E$. Eventually $\tau$ is finite and strictly positive. At $q=g_E(p)$ choose analogous parameters $s',t'$. For small positive $\tau$ the image is centred at $q$, and its pair of orders before division by the branch degree is
\begin{equation}\label{slope}
              (cm+A_p l,\ e_p(g_E) l),\qquad
              \tau'=\frac{e_p(g_E)\tau}{c+A_p\tau}.
\end{equation}
Here $A_p$ is the order at $p$ of the nonzero residue on $E$ of $G^*s'/s^c$. For an order-zero rational function along $E$ use a local fraction with neither entry divisible by $s$. For sufficiently small $\tau$ each entry is dominated by its first term on $E$, since terms in $(s)$ have order at least $m$. The same computation applies to $G^*t'$. To check the centre even at indeterminacy, apply it to finitely many target affine generators minus their values at $q$. Those with strictly positive $E$-order have positive value for small $\tau$, and the residues of the others vanish at $p$. The denominators in these calculations have finite branch order and are invertible at the generic point of the curve. Thus these coordinates give the actual generic image by separatedness and identify its specialization. Away from the finite bad set one can use $A_p=0$, $e_p=1$ and $0<\tau<1$. Fix parameters at each point once, using the second boundary component at crossings. There is consequently a common small threshold for \eqref{slope}.

For $b<c$, the ratio never increases below a sufficiently small threshold, because $e_p\le b$. At the terminal levels there are only finitely many branches and none has ratio zero. This proves (i). For $b=c>1$ a nonrepeating centre orbit visits the finite bad set at most finitely often. The other steps divide the ratio by $c$, so all successive ratios tend uniformly to zero as the initial ratio does. For an eventually periodic centre first follow the fixed prefix. Over a cycle of length $r$ the matrix on orders is
\[
                       \begin{pmatrix}c'&A_0\\0&e\end{pmatrix},
                     \qquad c'=c^r,\quad e\le c'.
\]
If $e<c'$ the cycle contracts small ratios, again impossible.

\paragraph{Equal diagonal entries.}
If $e=c'$, we must exclude a nonzero shear $A_0$. At the cycle start use monomial valuations $v_\tau$ with weights $(1,\tau)$ for small positive rational $\tau$. The actual valuation identity is
\[
               (G^r)_\# v_\tau=(c'+A_0\tau)
                    v_{c'\tau/(c'+A_0\tau)} .
\]
Indeed the leading monomials at each step have an invertible triangular exponent matrix, so distinct target monomials yield distinct leading exponents even at equal weight. Clearing denominators or taking initial forms in the fraction field gives no cancellation. Moreover $Z_{v_\tau}\to Z_{\ord_E}$ in norm. The trace converges and the squared exceptional tail is $\tau$ because the Euclidean subtraction algorithm on the two parameter weights drops their product by the square of the smaller weight at each blowup and ends at zero for rational ratio.

Choose rational $\eta>0$ small with $1+A_0\eta/c'>1/2$ and start at $\tau=\eta/N$. Iterate $N$ cycles. All intermediate slopes are $O(1/N)$ and the final valuation divided by $(c')^N$ is
\[
               (1+A_0\eta/c')\,v_{(\eta/N)/(1+A_0\eta/c')}.
\]
Pairing the corresponding vectors with $W$ gives the same value at the two ends by the eigenidentity. Norm convergence and the nonzero pairing imply $A_0=0$. Ratios are then preserved over a cycle with bounded factors between its steps. They cannot reach the finite terminal list. This proves (ii).
\end{proof}

\subsection{Irrational slopes and free centres}

\begin{lemma}\label{irr}
Let $G_\#v=\gamma v$ at an irrational valuation. Use local boundary parameters $(s,t)$ at a crossing realizing its irrational weight vector $z$. There is a fixed integral two-by-two matrix $M$ with $Mz=\gamma z$ and $\det M\ne0$ such that on a neighbourhood interval of slopes the image orders are $Mz'$ before division by the branch degree. The image centre is this same crossing. If $\gamma$ is rational, the ray cannot occur as an atom of a limit in $\cL$.
\end{lemma}
\begin{proof}
For each of $G^*s,G^*t$ and finitely many affine generators testing the target centre use a local quotient. The least monomial of each entry is unique at an irrational slope. On a compact interval of strictly positive slopes only finitely many exponents compete, so on a smaller interval the least monomials remain unchanged. Their exponent differences give the rows of $M$ and the same centre test as in \eqref{slope} works. A singular integral matrix cannot give an irrational image ratio. For rational $\gamma$ the matrix must be scalar, since a one-dimensional rational eigenspace cannot have irrational slope. Every nearby branch would preserve its slope all the way to the terminal levels, whose finitely many rational slopes cannot approach this one.
\end{proof}

\begin{lemma}\label{positive}
Let $\Theta$ be as in \Cref{uniformlemma} with effective traces and $\Theta^2=0$. The continuous $u$ there is nonnegative, and vanishes at each atom. If an atom is infinitely singular it has a neighbourhood on which $u$ is strictly positive on every algebraic curve branch.
\end{lemma}
\begin{proof}
The first assertions follow from effectivity and $0=\sum_i a_i u(v_i)$. Separate the finitely many atoms on a model and choose a later free centre $p$ of the given atom on a unique component $E$, with no other atom above $p$. The coefficient of $\Theta_Y$ at $E$ is positive, since blowing up $p$ subtracts a strictly positive multiplicity from it to give the new coefficient. In fact every new component above $p$ has positive coefficient. If one were zero, continue blowing up along the atom to another free centre. The strict zero component persists and the strict transform of $E$ still has positive coefficient. On the path between them some zero component touches a positive one. Its intersection with the trace is strictly positive, so an atom must evaluate positively on it. Only the chosen atom is available there and at a free centre its unique component has positive coefficient, a contradiction.

Any algebraic branch centred at $p$ separates from this field valuation after finitely many blowups, since after resolution following the branch indefinitely would give infinite value on its equation. All later multiplicity corrections at the branch vanish, and its evaluation is positive by the preceding coefficient argument. Such a neighbourhood is given by requiring $v(\mathfrak m_p)$ greater than a sufficiently small positive number.
\end{proof}

%% file: sections/hyperbolic.tex
\section{The case of distinct growth rates}\label{hyperbolic}

\begin{proposition}\label{unequal}
In the remaining affine case of \Cref{aff}, a recurrent curve is impossible if $\lambda^2>\delta$.
\end{proposition}

Use $\Theta,\Xi,\mu$ from \eqref{spectral}. We argue by contradiction with the chain of \Cref{chain}. There are two possible behaviours of the normalized inverse curves. We first place the forward eigenvector on the valuation tree, then deal with the case in which it attracts all inverse limits. In the complementary case we construct heights on finite models to study forward images of the same recurrent curve.

\subsection{A single forward eigenvaluation}

Choose a boundary prime $E$ with positive coefficient in a trace of $\Theta$. Then $(\Theta,Z_{\ord_E})>0$. The pushforward convergence of \eqref{spectral} applied to $Z_{\ord_E}$ has nonzero limit. Each iterate is a single positive atom by \eqref{pushv}, and stays divisorial since finite extension preserves residue transcendence degree. Normalizing on $H$ and using compactness and separation gives
\[
              \Xi/(\Xi,H)=Z_{v_*},\qquad f_\#v_*=\lambda v_*.
\]
In particular normalized forward iterates of a divisorial valuation converge to $v_*$. If $v_*$ is irrational, \Cref{irr} gives a fractional linear slope map $\varphi$ and rational slopes converging to its irrational fixed point, eventually by successive applications of $\varphi$. A scalar matrix is impossible. Hence $\lambda$ is quadratic irrational and
\begin{equation}\label{conjugate}
                    |\varphi'|=|\lambda'|/\lambda<1
\end{equation}
at the fixed point, where $\lambda'$ is the other eigenvalue. A derivative of modulus greater than one repels. Equality would give opposite eigenvalues and a projective involution. Both contradict convergence from rational slopes.

If $\Theta/(\Theta,H)\notin\cL$, compactness gives $\inf_{\beta\in\cL}(\beta,\Theta)>0$. Uniformity in \eqref{spectral} and \eqref{onto} force
\begin{equation}\label{single}
                         \cL=\{Z_{v_*}\}.
\end{equation}
Choose levels at which one branch order $m_{j,i}$ is a strict record over all earlier levels and maximum at that level. There are infinitely many by \Cref{bounded}, and the mass is at least $1/2$. These normalized branches converge to $v_*$ by \Cref{limits} and uniqueness of the atomic representation. If $v_*$ is divisorial, its transverse order is $c=\lambda$ and the degree on its component is at most $\delta/\lambda<c$, contradicting \Cref{divtest}(i). If it is irrational, take a small symmetric interval about its slope mapped into itself by \eqref{conjugate} and avoiding the finitely many slopes of $C_0$ there. By \Cref{irr} a branch entering this interval stays in it until it reaches $C_0$, a contradiction. This uses no regular lift at the irrational centre.

\paragraph{The infinitely singular case.}
We prove the needed fixed-centre assertion directly. Choose a boundary model $X'$ where the centre $q$ of $v_*$ has left the strict closure of $C_0$, by separating the valuation from its finitely many branches. Resolve $f$ to this model by $\pi:Y\to X'$ with morphism $F:Y\to X'$, retaining the normal interior. Continue along $v_*$ to a free centre $p$ on a unique boundary component $E$ exceptional for $\pi$. Then $F(p)=q$. Set $\eta=\ord_E/h_E$. The vector $Z_\eta$ is the full pullback of the trace of $Z_{v_*}$ on $Y$, since only $E$ has nonzero weight there. The divisor $F^*H$ near $p$ has only that component, so its value on $\eta$ and every normalized valuation centred at $p$ is $\lambda$. In particular this type forces $\lambda$ rational, independently of \eqref{single}.

Put $\rho=f_\#\eta/\lambda$. Both differences below are perpendicular to $H$, so \eqref{ineq} applied to their relation by pushforward gives
\[
           \|Z_\rho-Z_{v_*}\|_H\le
              \frac{\sqrt\delta}{\lambda}\|Z_\eta-Z_{v_*}\|_H
                       <\|Z_\eta-Z_{v_*}\|_H .
\]
If the centre of $\rho$ on $Y$ were not $p$, its exceptional coordinates above $p$ would vanish. The rightmost difference is supported only in those coordinates, making strict improvement impossible. Thus $\rho$ has centre $p$, and the rational self-map of $Y$ sends the generic point of $E$ to $p$.

If this lift were indeterminate at $p$, the image of the exceptional fibre on resolving it would be connected, contained in $\pi^{-1}(q)$, contain $p$, and have positive dimension. A singleton would instead give a proper quasi-finite birational graph projection locally and thus regularity. Since $E$ is the only boundary component through $p$, some exceptional prime would dominate $E$. Its normalized valuation $w$ has $f_\# w=\lambda\eta$ by the value of $F^*H$. For each nonzero $\psi\in\cO_{X',q}$ we would have
\[
        \lambda\eta(\psi)=w(F^*\psi)\ge \eta(F^*\psi)=\lambda\rho(\psi),
\]
by factoring the $E$-power out of the regular pullback at $p$. Take a nonexceptional curve through $p$ and let $\psi$ be a local equation of its image on the smooth boundary chart at $q$. The strict transform through $p$ gives $\rho(\psi)>\eta(\psi)$, impossible. Thus the lift is regular at $p$ and fixes it. Under \eqref{single} a branch of some $C_j$ is centred at $p$ (test the point ideal), forcing the closure of $C_0$ through $q$. This excludes \eqref{single} in all cases.

\subsection{From finite traces to the whole orbit}

It remains that $\Theta/(\Theta,H)\in\cL$. Thus $\Theta=\sum_i a_i Z_{v_i}$ for at most two atoms of finite norm. Its traces are effective and nef. With $u$ from \Cref{uniformlemma} define
\[
           \Theta[C]=\sum_w w(H)\,u(w/w(H)),
\]
summing over branches at infinity. This is the limit of the intersections of traces with the strict curve. We prove
\begin{equation}\label{both}
                         \Theta[C_j]=0\qquad(j\in\Z).
\end{equation}
It would be insufficient here to work only with the numerical eigenidentity on the completed space.

Put $c_0=(H,\Xi)>0$. Choose $N$ large with $\lambda^N/2>1$ and
\begin{equation}\label{domination}
                     A^N H/\lambda^N\le c_0\Theta+H/8
\end{equation}
coefficientwise. Indeed first choose a high model $Y$ with $c_0(\Theta_Y-\Theta)\le H/16$. On that fixed model the traces on the left converge coefficientwise by \eqref{spectral}, and $H$ has positive coefficient everywhere on the boundary. For large $N$ the trace is at most $c_0\Theta_Y+H/16$. Its full pullback dominates the original nef class since at a blowup the correction subtracted is the intersection with the new exceptional curve, which is nonnegative. This proves \eqref{domination} on all models.

Keep $N$ fixed. For small $\eps>0$ take a further model giving $0\le\Theta_{Y_\eps}-\Theta\le\eps H$, and put $D=\Theta_{Y_\eps}-2\eps H$. Thus
$\Theta-2\eps H\le D\le\Theta-\eps H$.
To see that pullback preserves this order, test each divisorial coefficient using \eqref{pushv}. A divisorial valuation maps to a divisorial valuation or into the interior. By \eqref{domination},
\[
        \lambda^{-N}A^N D\ge(1-2c_0\eps)\Theta-\eps H/4
                                     \ge D/2 .
\]
With $\gamma=\lambda/2^{1/N}>1$ put $D_\eps=\sum_{i=0}^{N-1}\gamma^{-i} A^iD$. This is a signed real boundary divisor on one finite model. We have
\begin{equation}\label{signed}
       AD_\eps\ge\gamma D_\eps,\qquad
       (D_\eps,\Theta)=\sum_{i=0}^{N-1}(\mu/\gamma)^i (D,\Theta)<0.
\end{equation}
For the strict sign intersect $D\le\Theta-\eps H$ on successively higher finite models with the nef traces of $\Theta$ and use $\Theta^2=0$.

For each fixed $\eps$ take a finitely generated field carrying the finite models, supporting primes and orbit. By the height rules of \Cref{chains}, on a common resolution of the graph the effective boundary difference in \eqref{signed} gives
\[
                h_{D_\eps}(x_{n+1})\ge
                     \gamma h_{D_\eps}(x_n)-O_\eps(1).
\]
The orbit tail avoids interior singularities and the support. The negative pairing in \eqref{signed} and membership of the normalized $\Theta$ in $\cL$ supply a $C_j$ of negative $D_\eps$-degree on this fixed model. Its infinitely many visits force $h_{D_\eps}\to-\infty$ along a subsequence by Northcott on its rational normalization. Thus the height on the whole tail cannot exceed the error constant divided by $\gamma-1$, since then it would tend to positive infinity. Every recurrent curve therefore has nonpositive $D_\eps$-degree.

For each $i<N$ the inequalities with $\Theta-2\eps H$ and $\Theta-\eps H$ show that evaluations of $A^iD$ approach $\lambda^i u$ uniformly. They hold first at all normalized divisorial valuations and then on the entire tree by continuity and density of the vertices on refinements, since $A^iH$ has bounded evaluation. Consequently
\[
          0\ge \sum_{i=0}^{N-1}(\lambda/\gamma)^i\Theta[C_j]\ge0
\]
for every fixed $j$, proving \eqref{both}. The field and height errors need not be uniform in $\eps$.

Each branch now has $u$-value zero. Every limit $\beta$ of distinct indices pairs to zero with $\Theta$ by continuity and \eqref{mass}. The cone equality case gives
\begin{equation}\label{twotails}
                 \beta=\Theta/(\Theta,H).
\end{equation}
Uniqueness of masses implies convergence of the branch probability measures in both tails, including the successive forward images of $C_0$.

\subsection{Tracking a single branch forwards}

Since $A^\dagger\Theta=\mu\Theta$, the atoms are permuted without loss by \eqref{pushv}. After a power $G=f^h$ we have $G_\# v_i=\mu^h v_i$ by comparison of the weights. An infinitely singular atom contradicts \Cref{positive} and \eqref{both}. If all are divisorial, $\Theta$ is realized on a finite model since each dual vector is realized as soon as the prime appears. Then \Cref{orthogonal} contradicts \Cref{bounded}. If one atom is irrational, $\gamma_0=\mu^h$ must be irrational by \Cref{irr}, so none is divisorial.

In this case $\lambda$ is irrational. The earlier free-centre calculation shows $v_*$ cannot be infinitely singular, and a divisorial transverse order is integral. Thus $v_*$ is irrational and \eqref{conjugate} holds. Since $\gamma_0=\delta^h/\lambda^h$ is irrational, its other conjugate has strictly greater absolute value. The integral matrix at each $v_i$ in \Cref{irr} therefore acts on slopes with derivative of absolute value greater than one at that irrational fixed slope. A sequence of rational slopes following this action cannot converge to it, since all sufficiently near nonzero distances strictly expand by a uniform factor.

It remains to obtain such a sequence with one consistent label. Take $C_{-nh}$ for large $n$. The mark count in this direction is eventually constant too, so label the branches compatibly under $G$ with mass fractions $p_{n,i}$. For two atoms, each has a branch of mass bounded below converging to it by \eqref{twotails}. Take disjoint neighbourhoods. The normalized action is continuous at the fixed atoms by \eqref{pushv} and positivity of their image mass. Thus late labels cannot interchange. For one atom and one branch there is nothing to choose.

Suppose there is just one atom $v$ and two labels. Denote the normalized branches by $v_{n,i}$ and put $d_{n,i}=v_{n,i}(G^*H)$. These numbers are bounded. On every subsequence with $p_{n,i}$ bounded below, $v_{n,i}\to v$ and $d_{n,i}\to\gamma_0$. The common local covering degree gives
\[
           p_{n+1,i}=\frac{p_{n,i}d_{n,i}}{\sum_j p_{n,j}d_{n,j}}.
\]
The denominator tends to $\gamma_0>0$ by extracting limits of the two masses, so $p_{n+1,i}-p_{n,i}\to0$.

On any late interval where $p_{n,1}\in[1/5,4/5]$, both slopes are uniformly near that of $v$. Write $M$ for the local matrix and choose a left eigenform $\ell M=\gamma_0\ell$ taking value one on the normalized weight vector of $v$. This is possible since the eigenvalues are distinct. For the unnormalized parameter orders $z_{n,i}$, the ratio $\ell(z_{n,1})/\ell(z_{n,2})$ is exactly constant across consecutive indices of the interval because both values are multiplied by $\gamma_0$ and divided by the same covering degree. Each $\ell(z_{n,i})$ divided by its branch order on $H$ tends uniformly to one on such intervals. Consequently the ratio $p_{n,1}/p_{n,2}$ changes by a factor tending to one over the entire interval, independently of length.

If neither label eventually had mass at least $1/4$, there would be arbitrarily late passages between below $1/4$ and above $3/4$. Vanishing step sizes give subintervals crossing from near $1/3$ to near $2/3$ within $[1/5,4/5]$, impossible by the ratio bound. A fixed label therefore does converge to the irrational slope, the contradiction above. This proves \Cref{unequal}.

%% file: sections/equal.tex
\section{Equal dynamical growth rates}\label{equal}

\begin{proposition}\label{equalcase}
In the remaining affine case of \Cref{aff}, if $\lambda=d=\sqrt\delta$ then there is no recurrent curve for a dense orbit.
\end{proposition}

We distinguish whether $s_n=(T^nH,H)$ is bounded. For unbounded $s_n$ we find a fibration with equal base and fibre degrees. For bounded $s_n$ we find a recurrent valuation and use the tree of boundary centres to show it is periodic. The second argument does not use the multisection bound.

\subsection{Unbounded normalized degrees}

Take $s_{n_i}\to\infty$, and set $z_n=T^nH/s_n$. The ratios $s_{n+1}/s_n$ are bounded above and away from zero by boundedness of $T,P$, since $PT=1$ and $\|T^nH\|_H\asymp s_n$. We have
\[
           z_n^2=H^2/s_n^2,\qquad
           (z_n,z_{n+1})=(H,TH)/(s_n s_{n+1}).
\]
The difference is perpendicular to $H$, so $\|z_{n_i+1}-z_{n_i}\|_H\to0$. Along a further subsequence let $z_{n_i}$ converge weakly to $\Theta$ and the ratio to $r>0$. Then $T\Theta=r\Theta$. If $r>1$, the pairing $(P^n H,\Theta)=r^n$ contradicts $\|P^nH\|_H=O(s_n)$ and $s_n^{1/n}\to1$. If $r<1$ use $(T^nH,\Theta)=r^{-n}$ instead. Positive square would make $T$ isometric for the norm defined by $\Theta$, contradicting unboundedness. Therefore
\[
                 T\Theta=P\Theta=\Theta,\qquad
                 \Theta^2=0,\qquad (\Theta,H)=1.
\]
Its traces are effective and nef as limits on every fixed model. The ray is unique among fixed rays with multiplier one in the cone, since two distinct rays give a fixed positive-square sum.

In fact $\Theta\in\cL$. For $\beta\in\cL$ different from $\Theta$, $(\beta,\Theta)>0$, so
\[
     (P^{n_i}\beta,H)=s_{n_i}(\beta,z_{n_i})\to\infty,\qquad
     (P^{n_i}\beta,\Theta)=(\beta,\Theta).
\]
By \eqref{onto} the normalized images stay in $\cL$ and their limits are orthogonal to $\Theta$, hence equal to it.

\paragraph{A rational ray for $d>1$.}
The at most two atoms of $\Theta$ are permuted. Take a power fixing them and making the new $d$ an integer. The multiples of this power still have unbounded normalized degrees by the adjacent ratio bounds. For each atom $v$ we have $P Z_v=Z_v$ in the updated notation, by comparing masses. Thus $T Z_v=Z_v$ by \eqref{ineq} and its extension is unique by \eqref{unique}. Infinite singularity is excluded by \eqref{rank} with $\Delta=d^2$, $c=d$, and irrationality by \Cref{irr} applied to the original chain and the chosen power. All atoms are divisorial. They are rational vectors on a common finite model by inversion of the rational intersection matrix. If there are two, their span contains no positive-square vector by unboundedness. It is negative semidefinite with a one-dimensional radical containing $\Theta$, since an intersection space with one positive direction has no totally isotropic plane. The radical of this rational matrix is rational. In either case scale to a nonzero effective integral boundary divisor $D$ on a smooth model $X$ with
\[
                         D^2=0,\qquad AD=dD .
\]
Use a smooth resolved graph $p,q:Z\to X$, $q=fp$, with $B_Z=(p^{-1}B)_{\rm red}$ simple normal crossings. The interior morphism gives $q^{-1}B\subset B_Z$ by composing to the completion retaining the normal interior. The determinant of logarithmic pullback gives $K_Z+B_Z\sim q^*(K_X+B)+R$, $R\ge0$. Since $q^*D\equiv d p^*D$,
\[
     (K_X+B)D=(K_Z+B_Z)p^*D=d(K_X+B)D+R p^*D .
\]
Here the first equality is by pushforward, including any exceptional divisors above interior points. Hence $(K_X+B)D\le0$. Nefness and $HD>0$ give $BD>0$, so $K_XD<0$.

Riemann--Roch gives at least linear growth of $h^0(nD)$, since $K_X-nD$ eventually has negative intersection with an ample divisor. Remove the fixed part of a positive-dimensional system $|nD|$, leaving a moving part $|M|$. We have $DM=0$ by nefness, and $M^2\ge0$ by intersecting two general members. Hodge index gives $M^2=0$ and $M$ proportional to $D$, hence the system has no base points and maps to a curve. Stein factorization gives a fibration $\pi:X\to\PP^1$ since irregularity is zero. Its general fibre class is proportional to $D$. A general fibre avoids the centres of $p$ and maps to a curve orthogonal to $D$, hence vertical. Thus $f$ induces a map $g$ on the base by connectedness of the generic fibre and relative algebraic closedness. Pullback of the fibre class gives $\deg g=d$.

\paragraph{The birational case.}
For $d=1$ the induced map is birational with first dynamical degree one. Unbounded $s_n$ implies unbounded ordinary degree on a smooth model by comparison with an ample class in the cone order. This also excludes bounded cohomological pullback norms, and bounded degree is invariant under fixed birational conjugacy by the same comparison on a common resolution. Diller--Favre \cite[Theorem 0.2]{DF} therefore gives a preserved rational or elliptic fibration up to birational conjugacy. Resolve the fibration alone on a smooth projective model. The meromorphic map to the base is algebraic by its projective graph. The base is a projective line by irregularity zero, and the induced map has degree one by birationality. In the full space the fibre class $L$ satisfies $AL=L$, so $(T^nH,L)=(H,L)$. On the unbounded subsequence $(\Theta,L)=0$, hence $\Theta=L/(H,L)$. On the model realizing $L$ and dominating the initial model, the traces of $T^nH$ are effective and supported above infinity. Thus the rational class $\Theta$ is represented there by a rational effective boundary divisor, by the independence of boundary classes. Scale to an integral $D$.

\paragraph{Descent to the affine surface.}
In either case a positive multiple of $D$ is linearly equivalent to a positive integral multiple of a fibre because $\Pic^0=0$. Since $\pi_*\cO_X=\cO_{\PP^1}$ this effective divisor is the full pullback of a base divisor. Some complete fibre therefore lies at infinity. Put that value at infinity on the base. The coordinate is regular on the resolution over $U$ and descends to $t\in\C[U]$ by normality and proper birational pushforward. Its generic fibre remains geometrically integral by the function field criterion. No finite value can be missed, since otherwise $t-\xi$ would be a nonconstant unit. The identity $tf=gt$ holds everywhere as an equality to the projective line. Thus $g$ has no finite pole and is polynomial of degree $d$. Now \Cref{fibaff} contradicts recurrence, taking a residue class for any power used.

\subsection{Bounded normalized degrees}

For $d=1$, the poles of every $(f^n)^*x_i$ for an affine coordinate $x_i$ are bounded by the trace of $A^nH$ on the initial completion. Its coefficients are bounded since $\|T^nH\|_H=O(s_n)$ and the boundary classes are independent. Hence the iterated coordinates span a finite-dimensional vector space by projectivity. Pullback is injective there, hence onto. Since it contains the generators of the coordinate ring, $f$ is an automorphism, covered by \cite[Theorem 1.3]{BGT}.

Suppose $d>1$. Both $T^nH$ and $P^nH$ have bounded norm. A weak cluster point $W$ of the averages of $H,TH,\ldots,T^{N-1}H$ satisfies $TW=PW=W$ by telescoping. The pairwise intersections are at least $H^2$, and square is weakly upper semicontinuous on bounded sets since the negative part is minus a squared norm. Thus $W^2\ge H^2$. In $\|\cdot\|_W$, $T$ is isometric and $P$ is its Hilbert adjoint, hence a contraction. Equality of norms for $z,Pz$ is exactly equality in \eqref{ineq}.

Choose $\beta=\sum a_i Z_{v_i}\in\cL$. Since $(W,\beta)>0$, there is an atom $z=Z_{v_i}$ with $(W,z)=c_0>0$. The $z_n=P^n z$ are bounded positive multiples of single atoms by \eqref{pushv} and $(W,z_n)=c_0$. Also $\inf_n(z_n,H)>0$. Otherwise a subsequence tends to zero on every boundary Cartier test by boundedness of normalized evaluations, hence weakly to zero by bounded norm, impossible. Every weak cluster point is therefore $a Z_v$ with $a>0$, by compactness of $\mathcal V$. Moreover $v$ occurs with positive mass in an actual curve limit. Indeed
\[
                 P^n\beta/(P^n\beta,H)\in\cL
\]
contains the contribution $a_i z_n$ in the numerator. The denominators are bounded above and bounded below by $a_i(z_n,H)$. Taking limits of the finitely many positive contributions proves the claim.

Inside the weak cluster set of $z_n$ take a minimal nonempty weakly compact forward invariant set $M$, by nested intersections. Then $PM=M$ and every forward orbit is dense in $M$. The norm $\|\cdot\|_W$ attains its minimum there by lower semicontinuity. Minimizers form a closed forward invariant subset, hence the norm is constant. Weak convergence now implies norm convergence on $M$, so $M$ is norm compact. Each element satisfies $z'=TPz'$. Thus $P$ acts as a surjective isometry on $M$, since differences also satisfy this identity. Sending $a Z_v$ to $v$ identifies $M$ homeomorphically with a compact subset $S$ of the tree. Indeed $c_0$ determines the scale, and finite traces and normalization give continuity. The action corresponds to $f_\bullet$, restriction $f_\#$ followed by normalization at infinity. By surjectivity on $M$ and \eqref{unique}, each point of $S$ has a unique predecessor in the whole tree for each positive iterate.

\subsection{Arcs with unique predecessors}

We prove the topological assertion needed to rule out a branch point of the hull of $S$. If two distinct field valuations $u',v'$ have unique predecessors $u,v$ for an iterate $G=f^h$, then every point of their arc has a unique predecessor and
\begin{equation}\label{arc}
                  G_\bullet:[u,v]\longrightarrow[u',v']
                           \quad\text{is a homeomorphism}.
\end{equation}
Interior arc points are divisorial or monomial valuations. A semivaluation with kernel cannot precede a field valuation, since the affine ring modulo a nonzero prime has transcendence degree at most one.

To prove path lifting take the compact arc with its parameter and all extensions to the normal closure of the field extension for $G$. This is a compact metrizable space in the topology of pointwise convergence because each nonzero algebraic element has bounded values by the leading and constant term argument in \Cref{extension}, and the defining restrictions are closed. Along the arc every nonzero rational function has continuous finite value by the affine semivaluation topology, using differences on fractions. The quotient by the finite Galois group is the parameter interval by existence and conjugacy of extensions.

For clarity, paths in a finite group quotient of a compact metric space lift from any chosen initial lift. Induct on the group order. At a point with proper stabilizer choose a stabilizer-invariant neighbourhood disjoint from translates by other cosets. Its image is open, and over a small compact subinterval mapping into that image the selected part of the inverse image is open and closed there, hence compact. The smaller group gives local lifting. Away from images of global fixed points, subdivide compact subintervals and concatenate, exhausting the interval in either direction. Over the closed set of times mapping to images of global fixed points the lift is unique. Lift each remaining open interval from an interior point, respecting any prescribed starting value. Continuity at the closed set follows by compactness and uniqueness of every possible limit.

Restrict the lifted valuations to the source field and normalize. They stay at infinity by regularity. Lifting the target arc gives an injective path with endpoints $u,v$, so it must be the unique source arc. Any additional predecessor at an intermediate point could be prescribed there and lifted both ways. The resulting arc has the same image and the same parametrization because applying $G_\bullet$ recovers the injective target path. This proves \eqref{arc}.

\paragraph{Three directions.}
Suppose three points of $S$ form a tripod with branch point $v$. By the compact isometric action on $M$ there is $h>0$ taking each point into its original direction at $v$. Indeed, two sufficiently close forward triples yield such a return by subtracting the earlier time using the isometry. By \eqref{arc} the three pairwise arcs map homeomorphically onto the arcs between their successors. The unique common intersection remains $v$, which is divisorial. Thus $G=f^h$ fixes this ray and all three initial directions, and each point of the target arcs has a unique predecessor under $G$.

Realize $v$ on $E$ with transverse order $c$ and degree $b$ on $E$. Uniqueness gives $bc=\delta^h$. Since $P^h Z_{\ord_E}=(c/d^h)Z_{\ord_E}$ and $P$ is a contraction in the new norm, $c\le d^h$, hence $b\ge d^h>1$. By \eqref{slope} the three directions correspond to three fixed points of $g_E$. Each must be totally ramified. Otherwise another inverse point $q$ of one of them would give another inverse ray for sufficiently small irrational monomial slopes in the fixed direction. Indeed every initial arc in that direction contains such a segment (at a free point blow up once), and the slope transformation at $q$,
\[
                       \tau\longmapsto e_q(g_E)\tau/(c+A_q\tau),
\]
covers all sufficiently small irrational slopes there. The same leading-term calculation as in \eqref{slope} applies to monomial valuations and an irrational ratio determines the image uniquely. This contradicts uniqueness on the arc. Three totally ramified points violate $3(b-1)>2b-2$.

\paragraph{Periodic atoms.}
The hull of $S$ is therefore a point or an arc. Indeed choose two points attaining the diameter in the compatible tree metric. Any point off their arc would make a tripod or increase the diameter. Its endpoints belong to $S$ and are permuted by \eqref{arc} and $f_\bullet S=S$. Minimality forces $S$ to be a finite orbit. Take an even period multiple $h$ for the corresponding vector in $M$. With $G=f^h$ and $D=d^h$ an integer greater than one, its valuation $v$ satisfies
\[
                G_\# v=D v,\qquad (W,Z_v)>0,\qquad G^*W=DW.
\]
It has a unique predecessor. Infinite singularity contradicts \eqref{rank}, and irrationality contradicts \Cref{irr}. For a divisorial valuation the transverse order and degree along the divisor both equal $D$ by uniqueness, so \Cref{divtest}(ii) excludes it as well. Each exclusion applies to the actual inverse curves by the positive-mass conclusion above. This completes \Cref{equalcase} and thus \Cref{B}.

%% file: sections/canonical.tex
\section{Canonical intersections on a fixed model}\label{canonical}

We pass to the general quasi-projective case. The argument now uses \Cref{chain,bounded,tuplebound} and the full intersection space of \Cref{boundary}. The conclusions for projective surfaces and surfaces with a nonconstant function enter again in \Cref{reduction}. A reader interested first in the local obstructions can take \Cref{critfinite,pointtable,nonfinite,zerofinite} as input and start with \Cref{finite}. We first derive from \eqref{arithinput} a bound which applies both to the surface carrying the dynamics and to resolutions of surfaces of ordered tuples. In the latter application we need uniformity in the curves for each fixed depth, with no uniformity required as the depth varies.

\begin{proposition}\label{canbound}
Let $X$ be a smooth projective geometrically integral surface over a finitely generated field $K/\Q$, with ample divisor $H$. Let $W_i$ be smooth projective geometrically integral curves over finite extensions $L_i/K$, with maps
\[
       X \xleftarrow{\ \phi_i\ } W_i \xrightarrow{\ t_i\ } \PP^1
\]
over $L_i$, where base changes are implicit. Suppose $[L_i:K]\le e$, $g(W_i)\le g$, $1\le\deg t_i\le u$, and the images in $X_{\overline K}$ are distinct curves. For each rational $\eps>0$, outside finitely many indices,
\begin{equation}\label{canineq}
          \deg\phi_i^*K_X\le\eps\deg\phi_i^*H+C .
\end{equation}
Here $C$ is independent of $i$ and $\eps$. The degrees of the maps onto their images may vary.
\end{proposition}

This estimate also follows from Peng \cite[Theorem 1.2 and Corollary 1.3, Eq.~(7)]{Peng} after base change to an algebraic closure. Take empty boundary and gonality bound $u$, drop the nonnegative differential zero divisor and bound $2g(W_i)-2$ by $2g$. The exceptional closed set contains only finitely many of our image curves. We include a direct derivation from \eqref{arithinput} to make clear the uniformity needed in the arithmetic argument.

\begin{proof}
Let $k$ be the number field of algebraic constants in $K$. Spread $X$ over a smooth geometrically integral $k$-variety $S$ with function field $K$. After shrinking, take a smooth projective compactification $M$ of the total space, unchanged over $S$ by resolution in characteristic zero. For a number field take $S=\Spec k$ and $M=X$. The canonical class of $M$ restricts on each smooth fibre to its canonical class. Fix a very ample $A$ on $M$ and an integer $c>0$ with $cH-A|_X$ ample. By Noether normalization on an affine open, closed points of absolute degree at most some $s$ are dense in $S$. Indeed one can take inverse images of $k$-points of affine space under a finite dominant morphism.

Use \eqref{arithinput} on $M$ with error $\eps/c$ and degree bound $r=seu$. The exceptional set contains on the generic fibre only finitely many of the images. For each remaining $i$ normalize $S$ in $L_i$ and restrict to a finite étale cover of an open of $S$. Spread the curve, the two maps and the line bundles there, keeping smoothness, geometric integrality, genus, degrees of the pullbacks and the condition that the image is not contained in the exceptional set. These hold after shrinking by generic flatness, constancy of degrees in smooth projective families and constructibility. The image of the omitted closed subset under the finite map is proper. Specialize over a closed point of $S$ of degree at most $s$ in the resulting open. This gives data over a number field $F$ of absolute degree at most $se$, which may depend on $i$.

Write $W,t,\phi$ for the specialized data, $m=\deg t$, and $l=2g+1$. Choose $y$ with poles bounded by $l t^*\infty$ and $F(W)=F(t,y)$. The complete system is very ample, so the functions in it generate the field. No proper intermediate field contains them all, and a finite separable extension has only finitely many intermediate fields. Avoid the corresponding proper linear subspaces over $F$. For $m=1$ use $y=t$. Thus $\deg y\le lm$.

For $z\in\Q$ of height tending to infinity choose $P$ above $z$ and set $x=\phi(P)$. Outside finitely many $z$, the point $x$ avoids the exceptional set, and the birational map $(t,y)$ to its image gives
\[
              F(P)=F(y(P)),\qquad [F(P):\Q]\le r .
\]
For any fixed divisor $D$ on this curve,
\[
               h_D(P)/h(z)\longrightarrow\deg D/m.
\]
Indeed adding or subtracting an arbitrarily small positive rational multiple of $t^*\cO(1)$ to the degree-zero difference gives the two bounds by ampleness. In particular $h(y(P))\le(l+o(1))h(z)$.

To bound the discriminant take a primitive element $\xi$ of $F/\Q$. For some integer $0\le j\le r^2$, the element $\alpha=y(P)+j\xi$ generates $F(P)$ over $\Q$, since each pair of embeddings excludes at most one choice. We have $h(\alpha)\le h(y(P))+O_i(1)$. For $r'=[\Q(\alpha):\Q]$ and positive leading coefficient $a$ of its primitive integral minimal polynomial, $\log a\le r'h(\alpha)$ by the height formula and $\beta=a\alpha$ is integral. The discriminant of the power basis of $\beta$ is divisible by the field discriminant. Bounding each conjugate difference by twice the product of the two maxima with one gives, for $d(E)=\log|\operatorname{disc}(E)|/[E:\Q]$,
\[
 d(k(x))\le d(F(P))\le(r'-1)\log 2+2(r'-1)h(\beta),
       \qquad h(\beta)\le(r+1)h(\alpha).
\]
The first inequality is the discriminant tower formula. Divide \eqref{arithinput} by $h(z)$, take the limit for this fixed specialization and multiply by $m$. We obtain
\[
 \deg\phi^* K_M\le(\eps/c)\deg\phi^* A+2ur(r+1)l .
\]
The degrees are unchanged on returning to the generic fibre. The choice of $c$ proves \eqref{canineq}.
\end{proof}

\begin{corollary}\label{sumcoeff}
Suppose the degrees $e_i$ of the image curves against $H$ tend to infinity, and their strict transforms divided by $e_i$ converge on each model to the traces of $\alpha$. Then for every smooth projective model $Y$ above $X$,
\[
 K_Y\cdot\alpha_Y\le0,\qquad
 \alpha=\alpha_X-\sum_z a_z E_z,\qquad
              a_z\ge0,\quad \sum_z a_z\le-K_X\cdot\alpha_X .
\]
Here $E_z$ denotes the full transform of the exceptional prime of the blowup at $z$, including infinitely near centres.
\end{corollary}
\begin{proof}
Fix $Y$ first. Enlarge the field by finitely many coefficients as necessary, even transcendental ones. The degrees of the composita over the enlarged field are at most $e$. The maps from the smooth complete curves lift by properness. Divide \eqref{canineq} on $Y$ by the degree onto the image and by $e_i$, using comparability of degrees on fixed models as in \Cref{bounded}. Let $i$ tend to infinity, then let $\eps$ decrease to zero. The coefficients $a_z$ are limits of normalized multiplicities. The formula $K_Y=\pi^*K_X+\sum E_z$ bounds every finite partial sum by passing to a common refinement.
\end{proof}

In particular this applies to any subsequence of the chain in \Cref{chain} of degrees tending to infinity. Each $L_j$ has a rational point over the common field, hence a map to $\PP^1$ of degree at most two by Riemann--Roch. We will also use the corollary after replacing $L_j$ by a curve finite over it with bounded degree, genus and field of definition degree.

%% file: sections/limitcurve.tex
\section{The direction of the inverse curves}\label{limitcurve}

On a general normal integral quasi-projective surface use the full space of \Cref{boundary}. Choose $X_0,X$ there with no change over the smooth interior, reduced boundary $B_0$, and a very ample class $H$ on $X$ large enough that $H-B_0$ is ample. In this and subsequent sections we assume recurrence for a dense orbit unless otherwise indicated. We use strict transforms for curves throughout. In particular $\beta_j$ denotes the system of normalized strict transforms, tested on finite models, and need not itself be a Hilbert vector.

\begin{proposition}\label{direction}
Suppose $\lambda^2>\delta$. Normalize \eqref{spectral} further by $(H,\Xi)=1$. For every chain as in \Cref{chain},
\begin{equation}\label{dir}
     \beta_j\longrightarrow\Xi\ \text{on each fixed model},\qquad
     k_j e_{j-1}/e_j\longrightarrow\lambda\qquad(j\to+\infty).
\end{equation}
In particular $\lambda\le\delta$.
\end{proposition}

\begin{proof}
If $\Theta/(\Theta,H)\notin\cL$, then $(\beta,\Theta)$ has a positive minimum on $\cL$ by \Cref{limits} and the cone equality case. By \eqref{onto} each limit is the normalized image under $(A^\dagger)^n$ of another limit for every $n$. Uniform convergence in \eqref{spectral} proves the first assertion. The second follows by testing on the Cartier class $AH$. Since $k_j\le\delta$, the opposite inequality $\lambda>\delta$ would force the positive integers $e_j$ eventually to decrease geometrically.

We have to rule out the other possibility. Assume henceforth that $\Theta/(\Theta,H)\in\cL$. The argument has two steps. First we force both tails to tend to this same ray. We then follow an individual branch in the forward direction.

\paragraph{Approximation by traces.}
Above the original smooth model all nonzero extra coordinates of $\Theta$ occur at infinity. Indeed, take the pullback $H_0$ of an ample class on $X_0$. All iterates to $X_0$ are regular on $U$, and $\lambda^{-n}A^nH_0\to(H_0,\Xi)\Theta$ with positive factor. Moreover the extra multiplicities of $\Theta$ are summable. If the degrees on the chosen subsequence tend to infinity, apply \Cref{sumcoeff}. Otherwise take a further subsequence of constant degree. All limiting multiplicities before rescaling are in one discrete subgroup of $\R$ and are square summable, hence have finite support.

Thus for each $\eps>0$ and sufficiently high $Y$,
\begin{equation}\label{tailtheta}
               0\le\Theta_Y-\Theta\le\eps B_0 .
\end{equation}
The difference means the actual exceptional correction on all higher models. Each full transform of a new boundary exceptional prime is bounded coefficientwise by the full pullback of $B_0$. This proves the assertion by summing the tail. In particular, for any fixed curve $C$ in $U$, the decreasing nonnegative intersections of the traces with its strict transforms have a limit $\Theta[C]$. The error on $Y$ is at most $\eps(B_0,C)$.

\paragraph{A height inequality with fixed step.}
We spell out how to vary the height when only the exceptional correction has actual coefficients. In the next two displays $\succeq$ means that the difference is the sum of a class with nef traces and an effective system supported at infinity or on exceptional primes over finitely many points of $X$. We use only explicit such decompositions. Put $c=(H,\Xi)$. We can fix $N$ with $\lambda^N/2>1$ and
\begin{equation}\label{orderN}
                c\Theta+H/8\succeq\lambda^{-N}A^NH.
\end{equation}
Indeed take a fixed $Y_0$ on which $c(\Theta_{Y_0}-\Theta)\le B_0/16$. On it write $H/16$ as an ample class plus an effective exceptional divisor by subtracting successively small positive multiples at the blowups. Thus $c\Theta_{Y_0}+H/16-\lambda^{-N}(A^NH)_{Y_0}$ is ample plus that exceptional divisor for large $N$ by \eqref{spectral}. The pullback of the trace of $A^NH$ dominates this nef Cartier class by effective exceptional corrections. Use also $H-B_0$ ample to get \eqref{orderN}.

For small $\eps$ choose $Y$ as in \eqref{tailtheta} and set $D=\Theta_Y-2\eps H$. Then
\begin{equation}\label{positiveheight}
      \lambda^{-N}A^ND-\tfrac12D
                  \succeq (1/2-2c\eps)\Theta+\eps H/4 .
\end{equation}
In fact $A^N(\Theta_Y-\Theta)$ is effective at infinity by pulling back the finite corrections and passing to each trace. Use \eqref{orderN} on $-2\eps H$ after pullback, and bound $-(\Theta_Y-\Theta)/2$ below by $-\eps B_0/2$. On a common model realizing the left side, the positive multiple of $H$ again permits subtracting a small effective exceptional divisor to make the remainder ample. This gives a numerical decomposition as ample plus effective with the specified support. For any actual real representative of the left side subtract this effective part. The resulting real divisor is ample and is a positive combination of ample rational divisors by rational approximation in its finite span.

The height rules of \Cref{chains} on the graph give, along the tail,
\[
            h_D(x_{n+N})\ge(\lambda^N/2)h_D(x_n)-O_\eps(1).
\]
Indeed the actual representative may be taken using the two pullbacks of a fixed representative of $D$. The exceptional supports above the interior lie over finitely many points, visited at most once. With $\gamma=\lambda/2^{1/N}$ take $D_\eps=\sum_{i=0}^{N-1}\gamma^{-i}A^iD$ using the corresponding graph pullbacks. Telescoping gives
\[
 h_{D_\eps}(x_{n+1})\ge\gamma h_{D_\eps}(x_n)-O_\eps(1),\qquad
 (D_\eps,\Theta)=(D,\Theta)\sum_{i=0}^{N-1}(\mu/\gamma)^i<0.
\]
For the sign, $\Theta_Y^2=(\Theta_Y-\Theta,\Theta)\le\eps(B_0,\Theta)$ by \eqref{tailtheta} and nefness. All these height comparisons require only finitely many representatives and one finitely generated field for each $\eps$.

By our assumption on $\cL$, one recurrent curve has negative $D_\eps$-degree. On its normalization the height tends to minus infinity along the visits by Northcott. Hence the displayed recurrence bounds the height above on the entire tail, as crossing a fixed threshold would force growth to plus infinity. Every recurrent curve consequently has nonpositive $D_\eps$-degree. For a fixed $j$, put $k_{j,i}=\deg(L_j/L_{j-i})$ for the composite, with $m_{j,0}=1$. The projection formula on strict curves gives
\[
 0\ge D_\eps[C_j]
    =\sum_{i=0}^{N-1}\gamma^{-i}k_{j,i}
       \big(\Theta_Y[C_{j-i}]-2\eps e_{j-i}\big)
    \ge\Theta[C_j]-2\eps\sum_{i=0}^{N-1}\gamma^{-i}k_{j,i}e_{j-i}.
\]
Here Cartier classes are evaluated on a model realizing them. Keeping $j,N$ fixed and letting $\eps$ decrease to zero proves $\Theta[C_j]=0$ for all $j\in\Z$. By \eqref{tailtheta} the error after division by $e_j$ is uniformly $O(\eps)$. Thus every limit in either tail is orthogonal to $\Theta$ and equals $\Theta/(\Theta,H)$.

\paragraph{Exclusion by the forward branches.}
If $\Theta$ is Cartier, work on a model realizing it. As in \Cref{orthogonal}, the negative definite quotient of $\Theta^\perp$ by its radical shows that all but finitely many of the curves are proportional to $\Theta$ numerically, and hence pairwise disjoint. Choose $j$ so negative that this holds for every index at most $j$. Two late visits to $C_j$ with time difference $l>0$ put the second point in both $C_j$ and $C_{j-l}$, away from the finite exceptional centres. This is impossible.

Otherwise \Cref{limits} gives on the actual boundary divisors a representation $(\Theta,D)=\sum_i a_i v_i(D)$ by one or two distinct atoms, $a_i>0$, $v_i(B_0)=1$. At least one is nondivisorial, since realizing all divisorial atoms would leave no further blowup coefficients. Testing $A^\dagger\Theta=\mu\Theta$ on boundary divisors shows that $f_\#$ permutes the rays without loss, by uniqueness of the representation. By \Cref{extension} applied to $A\Theta=\lambda\Theta$, every predecessor belongs to the list, so is unique. Take $G=f^h$ fixing each ray. Comparison of masses gives $G_\#v_i=\gamma_0v_i$, $\gamma_0=\mu^h$. For a nondivisorial atom with value group $\Lambda$ the residue degree is one. Hence
\[
           [\Lambda:\gamma_0\Lambda]=\delta^h>\gamma_0^2 .
\]
By \eqref{rank}, $\gamma_0$ cannot be an integer. Thus no atom is divisorial.

For rational rank two, take the monomial parameters of \Cref{irr}. Its leading-term argument only uses a crossing and a fixed ray, and applies here. The two values freely generate the group, hence the rows of the matrix $M$ span a sublattice of index $|\det M|=\delta^h$. The slope derivative at the fixed ray has modulus $\delta^h/\gamma_0^2>1$. A sequence of rational slopes following this rule cannot converge to the fixed irrational slope. In rational rank one choose a free centre on a high model also realizing $G^*B_0$. In this neighbourhood $G^*B_0$ and $B_0$ are supported on the same single component, so their order ratio is a fixed rational $\gamma_0=p/q$ in lowest terms, $q>1$. A forward branch staying there with successive boundary orders $m_n$ and local mapping degrees $r_n$ would satisfy $r_nm_{n+1}=(p/q)m_n$. Iteration forces $m_n$ to be divisible by arbitrarily high powers of $q$.

Finally such a persistent label exists. On $C_{-nh}$ the number of marks stabilizes, and is positive since the limiting boundary mass is positive. Each mark maps to a mark with the common full local degree. Normalize their masses to sum to one. When two atoms occur, the two labels eventually stay near separate fixed atoms, by uniqueness and continuity on fixed boundary tests. With one atom and two labels the mass fractions $p_{n,i}$ change by $o(1)$ per step. Indeed they are multiplied by the normalized branch evaluations of $G^*B_0$ and renormalized, as at the end of \Cref{hyperbolic}. These evaluations are bounded and tend to $\gamma_0$ whenever the fraction stays bounded below. On intervals with both fractions in $[1/5,4/5]$ the ratios are exactly constant in rational rank one. In rank two the left eigenform of $M$ normalized to be one on the limiting weight vector gives an exactly constant ratio of its values on the two order vectors, since both divide by the same local degree. The eigenvalues are distinct by the derivative estimate. Each value divided by its boundary order tends uniformly to one on these intervals. Thus passages between fractions $1/3$ and $2/3$ are impossible arbitrarily late, and some fixed label eventually has mass at least $1/4$. Its normalized orders converge to the atom, contradicting the preceding paragraph. This proves \eqref{dir}.
\end{proof}

%% file: sections/reduction.tex
\section{Reductions for a general open surface}\label{reduction}

\begin{theorem}\label{Dmain}
Let $U$ be a normal integral nonprojective quasi-projective surface over $\C$ with only constant global functions. A dominant endomorphism with a dense orbit has no recurrent curve.
\end{theorem}

We work towards a contradiction. We can already invoke the projective case and the case of a nonconstant regular function by \Cref{A,B,C} and the affinization argument of \Cref{strategy}. We explain two other ways of reaching these cases or obtaining a direct contradiction. The rest of the proof, ending in \Cref{assembly}, will treat
\begin{equation}\label{remaining}
        B_0\text{ negative definite},\qquad
                    1<\sqrt\delta<\lambda\le\delta .
\end{equation}

\subsection{Two types of invariant fibration}

\begin{lemma}\label{twofib}
Recurrence is impossible if a power preserves a rational fibration with complete generic fibre on the normalized graph over $U$, or with fibre degree $a$ strictly larger than base degree $b$. The same test applies on a generically finite dominant equivariant cover to which the orbit lifts.
\end{lemma}
\begin{proof}
Take the relative algebraic closure of the base field of functions in $\C(U)$, preserved by pullback, and its smooth projective base curve $B$. Take the closure of the graph in $U\times B$ and normalize. The product map preserves this closure and lifts to its normalization by dominance. The map to $U$ is proper surjective and birational. We have an actual morphism $t:U'\to B$ with geometrically integral generic fibre and $tf=gt$ in the new notation. The lifting rule in \Cref{chains} applies.

If the generic fibre is complete, take a relative projective completion $Y$ of $U'$. The boundary lies over a finite set $S\subset B$ which we take to be its exact image. Let $B^\circ=B\setminus S$. The map
\[
          Y|_{B^\circ}\longrightarrow Y\times_{B,g}B^\circ
\]
induced by $f$ is proper because the source is proper over $B^\circ$ and the target separated. The target is integral by flatness over the smooth curve and geometric integrality of the generic fibre. Indeed flatness follows from torsion freeness before base change and ensures injection into the generic fibre locally afterwards. The map is dominant, hence surjective. Its image lies over $U'$ on the first factor, so $g(B^\circ)\subset B^\circ$. If $S$ is empty use \Cref{A}. Otherwise a tail stays over the affine curve $B^\circ$ and has a nonconstant regular function available there.

Suppose $a>b$ and the generic fibre is incomplete. If the genus and mark count are $q,r$, then $(a-1)(2q-2+r)\le0$ as in \Cref{open}, so $q=0$. Tsen's theorem \cite[Tag 03RD]{Stacks} gives a rational coordinate over $\C(B)$. In product coordinates $(t,y)\mapsto(g(t),R_t(y))$ let $m_j,l_j$ be the degrees of $L_j$ over $B$ and the second line. The base orbit has no repetition, hence $m_j>0$. As in \Cref{comparison},
\[
      k_jm_{j-1}=b m_j,\qquad |k_jl_{j-1}-a l_j|\le C m_j .
\]
The same resultant calculation works over any $B$, since poles of each fixed coefficient or Bézout identity pull back with degree multiplied by $m_j$. Thus $l_j/m_j\le (b/a)l_{j-1}/m_{j-1}+C/a$ and $e_j\asymp m_j$ for $j\ge0$. The coefficient pole divisors of the $n$-step homogeneous expressions can be bounded by $D_{n+1}=aD_n+(g^n)^*D_1$, giving degree $O(a^n)$. The fibre degree $a^n$ gives the lower bound, so $\lambda=a>\sqrt{ab}$. A general fibre class $L$ satisfies $A^\dagger L=aL$ in the full space, since a general fibre and its image avoid any fixed finite list of blowup centres in the product. Thus $\Xi$ is proportional to $L$ by \eqref{spectral}. But $(\beta_j,L)=m_j/e_j$ is bounded below, contradicting \Cref{direction} and $L^2=0$.
\end{proof}

\begin{corollary}\label{forwardfamily}
Under \eqref{remaining}, for a wandering sequence $R_i=\overline{f^iR}$ of distinct curves in $U$, infinitely many restriction degrees $\deg(R_{i-1}/R_i)$ are less than $\lambda$.
\end{corollary}
\begin{proof}
Otherwise a tail has bounded degree since for any fixed starting curve the product of the first $n$ restriction degrees times $(H,R_n)$ is at most $((A^nH)_X,R)$, which is $O(\lambda^n)$ by \eqref{spectral}. Here the pullback on the graph is nef, so discarding the exceptional part of the total transform of $R$ gives the inequality.

Apply the invariant-family construction in \Cref{inc} to this forward sequence. Both directions of the sequence used there give the same stabilized-closure argument since removing the first member does not change that closure. As $\delta>1$ the parameter dimension is one. On a cycle of length $h$ the general restriction degree $a$ of the composite is at least $\lambda^h$. Indeed on each maximal component the moving prime coefficient in the norm formula is the general restriction degree and agrees with the actual coefficients on a dense set of the sequence, off the fixed primes. One can avoid all exceptional parameter sets for $h$ steps since the parameter transitions are finite dominant. Close the incidence over the smooth open part in $U\times Y$ with $Y$ the normalized parameter curve of \Cref{inc}. Its normalization is proper surjective and generically finite over $U$, and the product of $f^h$ with the parameter map lifts to it. The general fibre over $Y$ is geometrically integral. Its base degree is $\delta^h/a<a$, contradicting \Cref{twofib}.
\end{proof}

\subsection{Isotropic classes and moving curves}

Here is a numerical observation also needed when the limiting class has infinitely many nonzero coefficients.

\begin{lemma}\label{moving}
Let $L$ have nef traces, $L^2=0$, $(L,H)=1$, and $L=L_X-\sum a_z E_z$ with $a_z\ge0$, $\sum a_z<\infty$. If
\[
                       K_X L_X+\sum_z a_z<0 ,
\]
then on some smooth model $L$ is proportional to the class of a fibre of a morphism to a curve. The same conclusion holds if $L$ is Cartier and infinitely many integral curves on a model realizing it are orthogonal to it. If $AL=cL$, this gives an invariant rational fibration of base degree $c$.
\end{lemma}
\begin{proof}
For the last geometric criterion use the negative quotient as in \Cref{orthogonal}. Infinitely many primes are numerically proportional to $L$, hence disjoint. By Bogomolov--Pirutka--Silberstein \cite[Theorem 1.1]{BPS}, already $\rho(Y)+1$ such disjoint connected divisors on the smooth model $Y$ (with Picard number $\rho(Y)$) are vertical for a fibration with connected fibres. Its fibre class is proportional to $L$ by the index theorem.

For the strict inequality take integers $q_i\to\infty$ making the distance to the integer lattice of each fixed coordinate of $q_i L$ tend to zero. This follows by simultaneous approximation on finite tori and diagonalization, as the nonzero coefficients are countable. Use an integral numerical lattice basis on $X$. Round each coordinate to the nearest integer to obtain a class $D_i=q_i L+u_i$ on a finite model $Y_i$. Only finitely many rounded exceptional coordinates are nonzero. The absolute errors there, including coordinates rounded to zero, are bounded by $\min(1/2,q_i a_z)$. Dominated convergence gives
\[
 (L,u_i)=o(1),\quad \sum_z(|u_{i,z}|+|u_{i,z}|^2)=o(q_i),\quad
 D_i^2=o(q_i),\qquad
 K_{Y_i}D_i=q_i\Big(K_XL_X+\sum_z a_z\Big)+o(q_i).
\]
For the first limit dominate by $a_z/2$, and for the second divide by $q_i$ before taking limits. As $H(K_{Y_i}-D_i)<0$ eventually, Riemann--Roch and birational invariance of $\chi(\cO)$ give $h^0(D_i)\gg q_i$ for any integral representatives.

Remove the fixed part to get $M_i$. Then $0\le(L,M_i)=o(1)$ and $(H,M_i)=O(q_i)$. Decomposing in the plane of $H,L$ and its negative perpendicular gives $0\le M_i^2\le2(L,M_i)(H,M_i)=o(q_i)$. A surface image after resolving base points would have degree at least $h^0(D_i)-2$, by the degree bound for a nondegenerate projective variety (cut by general hyperplanes down to a spanning finite set). This exceeds the moving square. Hence the system is composed with a pencil. On resolving it and taking Stein factorization, the moving class on $Y_i$ is numerically a multiple of the pushed-down general fibre $L_i$, with multiplier at least $h^0(D_i)-1$ by the same degree bound for curves. Thus $1\le(H,L_i)=O(1)$, $L_i^2\ge0$ and $(L,L_i)\to0$.

Pass to a constant degree $l=(H,L_i)$. Then
\[
         \|L_i/l-L\|_H^2=2(L,L_i/l)-(L_i/l)^2\longrightarrow0 .
\]
The integral lattice in the direct limit is discrete in this norm by the finite lattice on $X$ and the orthogonal integral exceptional coordinates. Thus the class stabilizes, has square zero, and two general members are disjoint. There are no base points left for the fibre pencil on that model. Finally $AL=cL$ sends general fibres into fibres by projection formula on a graph. Connected fibres give the factorization on function fields and pullback gives the base degree.
\end{proof}

\subsection{Boundary and neutral growth}

Let $L$ now be a nonzero nef class realized on $X$, orthogonal to the boundary and the resolution curves over the interior singularities, with $AL=cL$ in the complete space. On a smooth graph $\pi,\psi:Z\to X$ for $f$ we have $\psi^*L=c\pi^*L$. Hence
\begin{equation}\label{ramL}
      0\le R_\psi\cdot\pi^*L=(1-\delta/c)K_X\cdot L .
\end{equation}
If $L^2=0$ and infinitely many primes are orthogonal, \Cref{moving} gives a fibration with vertical boundary. Its general fibre is complete on the normalized graph over $U$ since the general fibres on $X$ avoid the boundary and all resolution curves. Apply \Cref{twofib}. Otherwise only finitely many primes are orthogonal (also true for $L^2>0$ by negative definiteness and the separated-sphere argument).

Delete the corresponding actual curves in $U$. Every curve contracted by $f$ is orthogonal, as is every curve dominating a deleted one, by the graph equation and orthogonality over interior points. Outside the contracted curves $f$ is quasi-finite. At such a point above a deleted curve a branch of the inverse curve passes through the point, by going down in a finite normal local cover. Here and below one obtains the finite germ at a quasi-finite point by Zariski's main theorem and the local factor of the finite normal completion. Thus the remaining open set $V$ is forward invariant, a dense orbit eventually stays there and $f|_V$ is quasi-finite. If equality holds in \eqref{ramL}, it has no divisorial ramification.

\begin{lemma}\label{noR}
On a normal quasi-projective surface with a dominant quasi-finite self-morphism unramified in codimension one a dense orbit has no recurrent curve.
\end{lemma}
\begin{proof}
Over a smooth target point each local finite germ is étale by purity \cite[Tag 0BMB]{Stacks}, so the finite singular set maps into itself. A tail of the dense orbit avoids it. A smooth point can nevertheless lie above a singularity. We give the residue argument to cover this possibility.

Let $Q$ be the finite set of points admitting no finite surjective germ from a smooth surface. Then $f^{-1}Q\subset Q$ by composition. Move the starting point off $Q$. At any periodic point outside $Q$ the finite return germ has degree one. Indeed if its degree were $d>1$, its $n$th iterate would give a connected unramified cover of the punctured normal germ of degree $d^n$. Pull back along a fixed smooth finite germ of degree $b$. It splits on the punctured smooth germ by simple connectedness, equivalently by purity in a strict henselian local ring. One sheet gives a lift of the smooth germ to the iterated cover by normalization, forcing $d^n\le b$. A finite degree-one germ is an isomorphism by normality.

Spread the finite singular table, its images, the inverse inclusion for $Q$, the initial avoidance and étaleness over the smooth target to a good unramified local field as in \Cref{avoid}. Keep distinct table entries separate. A residue cycle either stays smooth and étale or is the reduction of an actual singular cycle outside $Q$. In the latter case retain invertibility on tangent spaces for the finite list of return germs. In both cases the interpolation argument of \Cref{interpolate} below rules out recurrence. That argument uses only the indicated local invertibility.
\end{proof}

\paragraph{The intersection matrix at infinity.} If the boundary has a positive-square class, replacing coefficients by absolute values and approximating rationally gives a big effective integral boundary divisor, hence a nonconstant regular function. If the intersection matrix is negative semidefinite and singular, a degenerate connected block has a positive integral kernel vector by irreducibility and nonnegative off-diagonal entries. It gives a nef boundary divisor $L$ of square zero. All such vectors are numerically proportional by the index theorem. The pullback is again supported at infinity and has square zero. Boundary blowups add only negative directions, so $AL=cL$ for some $c>0$. Both $c$ and $\delta/c$ are positive integers by taking the primitive numerical ray on $X$ and the integral traces of pullback and pushforward. If $K_XL<0$, Riemann--Roch gives unbounded $h^0(nL)$ and a nonconstant function. Otherwise \eqref{ramL} is an equality, and \Cref{noR} applies after deletion.

\paragraph{The normalized pullback.} It remains to discuss negative definite boundary with $\lambda=d=\sqrt\delta$. Use $T=A/d$ and the pullback $H_0$ of an ample divisor of $X_0$. If $(T^nH_0,H_0)$ is unbounded, the normalized weak-limit calculation at the start of \Cref{equal} gives a nonzero fixed isotropic $L'$. If bounded, a weak limit of Cesàro averages gives a fixed $L'$ of positive square, as in that section. Both calculations use only the cone and \eqref{ineq}. The traces are nef and orthogonal to all exceptional classes over interior points by regularity into $X_0$.

Let $\mathcal W$ be the closed negative space of the boundary and all exceptional directions above it. Its negative intersection norm is equivalent to the ambient norm on this subspace by finite dimensionality of the initial boundary block. We have $T\mathcal W\subset\mathcal W$. For the orthogonal projection $w$ of $L'$ to $\mathcal W$,
\[
             (w,Tw)=(L',Tw)=(TL',Tw)=(w,w),
\]
so $Tw=w$. The class $L=L'-w$ is realized on $X$. It is nef, since the boundary coefficients of $w_X$ are nonpositive by inversion of the negative matrix and the resulting class is orthogonal to the boundary. In the unbounded case $w=0$, since a positive-square fixed class would give an equivalent norm making $T$ isometric. If $d=1$ or $K_XL=0$, use \eqref{ramL} and \Cref{noR}. For $d>1$ we have $K_XL\le0$. If the square vanishes and the inequality is strict, the proof of \Cref{moving} on the fixed model $X$ gives complete general fibres as before.

\subsection{Contracting the null curves in the positive-square case}

Suppose $L^2>0$ and use the open $V$ above. Write $B$ for all orthogonal primes of $X$, including the boundary and interior resolution curves. Then $X\setminus B=V_{\rm sm}$. Their matrix is negative definite. Indeed a relation could be split into numerically equivalent effective divisors without common components, giving a nonnegative square in $L^\perp$, impossible for a nonzero effective class.

The regular two-forms on $X\setminus B$ form a finite-dimensional space. For a polar divisor $D$ supported on $B$ we have $-D^2\le K_XD$ by intersecting the effective zero divisor with $D$, so the coefficients are bounded. Quasi-finiteness on $V$ makes pullback preserve this space by regularity at every codimension-one point and extension over smooth isolated points. If nonzero, take an eigenform. The closure in $V$ of its zero divisor contains the divisorial ramification and contains its own inverse image, by the ramification formula and going down as above. Delete it and use \Cref{noR}.

Otherwise we construct a projective contraction. If $B$ is nonempty choose an effective integral $Z$ with support $B$ and strictly negative intersection with each component. Also choose an integral $L_0$ equal to a very ample class plus an effective divisor on $B$, orthogonal to $B$. Both follow by solving with the negative matrix and clearing denominators. For large $m$, $mL_0-Z$ is ample by Nakai--Moishezon, since its boundary part added to the ample summand is effective and its degrees on $B$ are positive.

By duality $H^2(X,\cO_X(-nZ))=0$ for every $n>0$. Hence $H^1(\cO_X)\to H^1(\cO_{nZ})$ is onto. The latter dimensions are bounded and nondecreasing by the restriction sequences in dimension one. The transition maps are eventually isomorphisms. The analytic exponential sequence gives surjectivity of $\Pic^0(X)\to\Pic^0(nZ)$ and eventual isomorphisms under restriction between the thickenings. Indeed the underlying topological space is fixed, and $H^2(nZ,\Z)$ detects precisely the degrees on all reduced components by normalization. The kernel of the degree map is the quotient of $H^1(\cO_{nZ})$ by the image of $H^1(nZ,\Z)$. By GAGA we may work with algebraic line bundles. Twist $L_0$ once by a bundle in $\Pic^0(X)$ to obtain $L_1$ trivial on every $nZ$. Now
\[
  0\longrightarrow\cO_X(n(mL_1-Z))\longrightarrow\cO_X(nmL_1)
                  \longrightarrow\cO_{nZ}\longrightarrow0
\]
and Serre vanishing give a base-point-free system for large $n$ which separates points off $B$ by very ampleness of the first term there. Its Stein factor contracts precisely $B$ to a normal projective surface $Y$.

Use the identity if $B$ is empty. On the graph for $f$ each prime contracted on the source side to $Y$ has zero intersection with $\pi^*L$, hence also with $\psi^*L$. It is contracted on the target side as well. Connected fibres and normality give an everywhere regular self-map of $Y$ by taking the image graph. A tail in $V_{\rm sm}$ now gives a dense orbit in $Y$ visiting the closure of a curve infinitely often, contradicting \Cref{A}. This completes the reduction to \eqref{remaining} by \Cref{direction}.

%% file: sections/mass.tex
\section{Limiting intersections and separated predecessors}\label{masssec}

Assume \eqref{remaining} and $(H,\Xi)=1$. By \Cref{bounded,direction,sumcoeff}, using a subsequence of degrees tending to infinity,
\begin{equation}\label{canonicalmass}
           \Xi=\Xi_X-\sum_z a_z E_z,\qquad
           a_z\ge0,\qquad \sum_z a_z\le-K_X\Xi_X .
\end{equation}
Also $\Xi\perp\mathcal W$. Indeed $(\Xi,w)=\lambda^{-n}(\Xi,A^nw)$ for $w\in\mathcal W$, and $A/\sqrt\delta$ acts there by isometric embedding for negative intersection. We make no such orthogonality assumption over the interior. For every fixed positive power $f^k$ the same normalized $\Xi$ works by \eqref{spectral} and \Cref{direction}. Its two dynamical degrees are $\lambda^k$ and $\delta^k$. Whenever we use a new chain for that power we first select a time class with infinitely many visits.

\subsection{Intersections with strict transforms}

Use primitive integral orders for divisorial valuations $v$ of the surface field. Write $w=f_\bullet v$ for the primitive restriction along $f^*$ and set
\[
   v\circ f^*=c_v w,\qquad b_v=[\kappa(v):\kappa(w)],\qquad
              \sum_{f_\bullet v=w}c_v b_v=\delta .
\]
The last equality follows by normalizing a model realizing $w$ in the source field and computing the rank over the target discrete valuation ring. We add subscripts for other maps. For a compatible class $\alpha$ with nef traces set
\[
        m_\alpha(v)=\inf_Y(\alpha_Y,D_{v,Y}),\qquad m(v)=m_\Xi(v),
\]
where $D_{v,Y}$ is the strict prime on any model above one realizing $v$. The intersections decrease under blowup by nonnegative multiplicity products. We call $m(v)$ the limiting intersection. We write $m(D)$ for an actual prime curve in $U$, as distinguished from exceptional primes above points. At infinity $m$ vanishes. Below we call a prime positive or zero according as its limiting intersection is positive or zero. This convention applies to primes above closed points as well as to curves on $U$. A positive path means that each prime on it is positive.

\begin{lemma}[Transfer of limiting intersections]\label{transfer}
For a generically finite dominant rational map $p$ between surfaces,
\[
             m_{p_*\alpha}(w)=\sum_{p_\bullet v=w}c_{p,v}m_\alpha(v).
\]
In particular
\begin{equation}\label{transferformula}
                    \lambda m(w)=\sum_{f_\bullet v=w}c_v m(v).
\end{equation}
\end{lemma}
\begin{proof}
Resolve over a target model on which $w$ is the order of a prime $D$. All extensions appear as primes over $D$, by properness over the finite normalization. Other terms of $p^*D$ are effective and have nonnegative intersection with the source trace. This proves the lower bound on every target refinement. The same argument gives nefness of the pushed traces.

For the reverse bound fix a smooth source model $T$ mapping to this target, so high that all the finitely many predecessor intersections are within $\eta$ of their infima. Let $V_0$ be the full vertical part of $p^*D$, including multiplicities, with image the finite set $S$. If it is nonzero choose $N$ large enough that
\[
       \mathcal J=\mathcal I_D+\mathcal I_S^N,\qquad
                  \mathcal J\cO_T\subseteq\cO_T(-V_0).
\]
It suffices to check orders at the generic points of the components of $V_0$ since the right ideal is invertible on a smooth surface. Principalize $\mathcal J$ on $\pi:Y\to X$ with divisor $J$, and resolve the lift by $\tau:Z\to T$, $q:Z\to Y$. Since $J$ is over $S$, we have $\pi^*D\ge D_Y+J$ and $q^*J\ge\tau^*V_0$. Thus
\[
                  q^*D_Y\le\tau^*(p^*D-V_0).
\]
Intersect with $\alpha_Z$ and let $\eta$ tend to zero. This controls even the exceptional curves introduced in resolving the lift. When $V_0=0$ no refinement is required.
\end{proof}

Positive limiting intersection persists forward, including through a contraction. A prime of zero limiting intersection has only zero predecessors. We will prove finiteness of the actual zero curves in \Cref{isotropic}. First we control positive ones by counting paths.

\subsection{Counting with the local degree}

\begin{lemma}\label{paths2}
Fix $h\ge1$, $s=\lceil\lambda^h\rceil$. For each $n\ge h$ there exist a smooth projective surface $T$, a class $\alpha$ on its complete intersection space with nef traces, and generically finite dominant morphisms $p_{l,t}:T\to X$, $1\le l\le s$, $0\le t\le n$, such that
\begin{align}
  p_{l,t}&=f^t p_{l,0},\quad p_{l,n}=\Pi,\quad
              p_{l,n-h}\ne p_{l',n-h}\ (l\ne l'),\label{paths2a}\\
  (p_{l,t})_*\alpha&=\lambda^t\Xi,\qquad
            K_Z\alpha_Z\le0\quad\text{for all smooth }Z\to T
                       \text{ birational}.\label{paths2b}
\end{align}
The map identities are rational. Distinctness is at the generic point.
\end{lemma}
\begin{proof}
At large strict record indices $i$ of $e_i$ one has $k_i\cdots k_{i-h+1}\ge s$. Indeed the product times $e_{i-h}/e_i$ tends to $\lambda^h$, so the integer product is eventually greater than $s-1$. Choose $s$ distinct points above a general point of $L_{i-h}$ in $L_i$, then lift each another $n-h$ steps to $L_{i+n-h}$. Work on the open of the surface where these trajectories stay in the smooth interior for $n$ steps and the composite is quasi-finite at the start. The excluded locus for this fixed depth consists of finitely many curves and points. Hence the general points in question are allowed for all sufficiently large records.

The space of these tuples is quasi-finite over each initial coordinate and the common endpoint. Its dimension is at most two, and one integral surface component contains infinitely many distinct resulting tuple curves. Resolve its projective closure and the finitely many maps to get $T$. Every coordinate is dominant by the distinct projected curves. Choose one dominating ordered component for each retained index and let $W_i$ be its smooth projective model. By \Cref{tuplebound} with $D=\delta^n$, its degree over the common endpoint curve is at most $D^s$ and its genus at most $1+D^{s+1}$ by the ramification calculation there. The field degree of definition is at most $D^s$, since conjugates are distinct components over the same field and the fibre product has that degree bound. We may first enlarge the field to include the fixed surface and resolution. Composition with a degree at most two function on the endpoint gives degree at most $2D^s$.

Divide the pushforward cycles of $W_i$ by their degree against $p_{1,0}^*H$. This is a positive multiple of $e_{i+n-h}$, with multiplier bounded by $D^s$, and tends to infinity by \eqref{dir} for the fixed number of intervening steps. It is comparable to ample degree since the pullback is big and nef. Take a simultaneous trace limit as in \Cref{limits}, obtaining $\alpha$. By \Cref{sumcoeff} the canonical inequalities hold. The degrees onto the different initial curves are identical since the degree to the common endpoint is the same. At time $t$ the projection degree has picked up the product of the first $t$ restriction degrees. Applying \eqref{dir} for those steps proves the pushforward identity on every fixed model.
\end{proof}

For a divisorial valuation $V$ of $\C(T)$ write $v_{l,t}=(p_{l,t})_\bullet V$. If $m_\alpha(V)>0$, all these valuations have positive limiting intersection. Conversely for each $m(v)>0$ and any prescribed $t$ we can select such $V$ with $v_{1,t}=v$, since
\begin{equation}\label{masssupply}
     \sum_{v_{1,t}=v} c_{p_{1,t},V}m_\alpha(V)=\lambda^t m(v).
\end{equation}
Fix one such $V$, and write $w=\Pi_\bullet V$. Then, over the distinct valuations $u$ actually occurring among the $v_{l,n-h}$,
\begin{equation}\label{localcount}
                    \sum_u c_{f^h,u}b_{f^h,u}\ge s .
\end{equation}
Indeed the $s$ distinct embeddings into $\C(T)$ extend to embeddings into its completion at $V$ over the completed common field at $w$. For each $u$ they factor through its completion of degree $c_{f^h,u}b_{f^h,u}$. This degree follows from the finite extension of discrete valuation rings after completion in residue characteristic zero. It bounds the number of embeddings factoring through that field. The formula therefore counts distinct generic paths even when their specializations coincide. Counting residue points alone would lose the ramification factor.

\begin{lemma}[Ramification comparison]\label{comparepaths}
Fix a separation length $h$, an earlier distance $j\ge h$ from the endpoint, and $v$ with $m(v)>0$. Put $a=c_{f^j,v}$. It is impossible that for arbitrarily large $n\ge j$ every $V$ with $v_{1,n-j}=v$ and $m_\alpha(V)>0$ has some path $l$ with $c_{f^n,v_{l,0}}\le B<a$, for a fixed $B$.
\end{lemma}
\begin{proof}
For any finite set of primes $V$ and each $p=p_{l,0}$,
\begin{equation}\label{ramcap}
                \sum_V(c_{p,V}-1)m_\alpha(V)\le-K_X\Xi_X .
\end{equation}
Realize them on a smooth $Z$ above $T$. In $K_Z-p^*K_X$ the coefficient at $V$ is at least $c_{p,V}-1$. If its centre is a point, first realize the target valuation on a blowup and resolve the map further. The ordinary ramification formula there adds only the pullback of an effective relative canonical divisor. The coefficient at the strict prime is unchanged. Intersect with the nef trace and use \eqref{paths2b}.

For the indicated path, multiplicativity gives
\[
    a c_{p_{1,n-j},V}=c_{\Pi,V}
          =c_{f^n,v_{l,0}}c_{p_{l,0},V}.
\]
Consequently $c_{p_{l,0},V}-1\ge(a/B-1)c_{p_{1,n-j},V}$. Allow a different path for each $V$, and sum using \eqref{masssupply} and \eqref{ramcap}. This gives
\[
          (a/B-1)\lambda^{n-j}m(v)\le -sK_X\Xi_X ,
\]
impossible for unbounded $n$.
\end{proof}

\subsection{The critical orbits}

\begin{proposition}\label{critfinite}
A divisorial ramification curve in $U$ with positive limiting intersection either eventually contracts or has only finitely many forward curve images. On a periodic curve of positive limiting intersection whose cycle contains ramification, the return map has degree greater than one on the complete normalization.
\end{proposition}
\begin{proof}
Suppose $R_i=\overline{f^i R}$ are distinct curves for such a ramification curve $R$. For all sufficiently large $j$, $R_j$ is not a one-step branch value curve and its only predecessor among forward curve images of ramification curves is $R_{j-1}$. Indeed there are finitely many such forward sequences, and two that meet coincide thereafter. Choose such $j$ with $\deg(R_{j-1}/R_j)<\lambda$ by \Cref{forwardfamily}.

Use \Cref{comparepaths} with $h=1$, $v=\ord_R$. All positive paths ending at $R_j$ consist of actual curves, since boundary primes have zero intersection and a point of $U$ can never map to a curve. All last-step indices are one. By \eqref{localcount} at least one path has penultimate prime different from $R_{j-1}$. This path is unramified throughout, by the two choices of $j$ concerning branch values. But $c_{f^j,v}\ge2$, giving the contradiction with $B=1$.

For the second assertion let $F=f^l$ fix the curve $D$ with transverse index $c>1$. If its degree on the complete normalization is one, the induced automorphism $g$ permutes the missing points and preserves the open normalization $D^\nu$ in both directions. Let $I_j$ be the ideal of $C_j$ on $U$. The sum of the orders of $I_j$ on $D^\nu$ is bounded for $j\ge0$, since $F^*I_{j-l}\subseteq I_j$ and $g$ is an automorphism there. On resolving $D$ this bounds its intersections with the strict curves over the interior, since each generator vanishes on the strict transform.

Arrange that at every missing point the resolved $D=(s=0)$ meets exactly one boundary component $(t=0)$ transversely. Write $r,m$ for the two orders on a branch of $C_j$ there. For $r/m$ sufficiently large the next centre is the corresponding point under $g$, with
\[
                         r'/m'=c\,r/m+b_p
\]
for a fixed integer $b_p$. Indeed factor the $s$-powers out of the numerators and denominators of the target parameters. The residual order of the first along $D$ is $b_p$, that of the second is one since $g$ is an automorphism. The remaining terms divisible by $s$ have higher order. The same test on finitely many target chart generators verifies the centre even at indeterminacy. Normalizing divides both orders by the same local degree. Above one common threshold the ratio strictly increases and stays above the threshold. Following the branch to one of $C_0,\ldots,C_{l-1}$ now bounds every such ratio. Since $\Xi\perp\mathcal W$, the sum of the $m$ at infinity is $o(e_j)$ by \eqref{dir}. Thus the total intersection is $O(1)+o(e_j)$. Along records this contradicts $m(D)>0$.
\end{proof}

\begin{corollary}\label{arrive}
Use a fixed power $F=f^k$, writing $\Lambda=\lambda^k$, $\Delta=\delta^k$. Suppose $F_\bullet v=v$, $m(v)>0$, $c=c_{F,v}>1$ and $b=b_{F,v}$. Assume that along positive paths first arriving at $v$ the product of indices up to first arrival is bounded by $M$. Then $cb\ge\Lambda$. If another positive predecessor exists, $c<\Lambda$ and $b>1$.
\end{corollary}
\begin{proof}
If $cb<\Lambda$, choose $L$ with $M<c^L$ and $h>L$ with $(cb)^{h-L}\Delta^L<\lceil\Lambda^h\rceil$. Among length-$h$ paths ending at $v$, all distinct initial valuations already at $v$ by step $L$ account for at most $(cb)^{h-L}\Delta^L$ in \eqref{localcount}. Thus one of the actual paths has still not reached $v$ at that step of its last $h$ steps. Its entire index, including the arbitrary prefix, is at most $M c^{h-L}<c^h$. Apply \Cref{comparepaths} with $j=h$ to $F$, rebuilding the recurrent chain in one time class. The other assertion follows from \eqref{transferformula} for $F$.
\end{proof}

%% file: sections/support.tex
\section{Directions above points of the open surface}\label{supportsec}

We continue under \eqref{remaining}. For $p\in U$ denote by $Z_p$ the effective divisor of the maximal ideal on a principalization, viewed by full pullback. Set
\[
                \tau(p)=(\Xi,Z_p),\qquad T=\{p:\tau(p)>0\}.
\]
The two descriptions of $\Xi$ by inverse curves and by direct images of a fixed class have complementary uses here.

\subsection{Two descriptions of one measure}

\begin{lemma}\label{pointtable}
The set $T$ is finite and forward invariant. If $m(R)>0$ for a curve contracted by $f$, then $f(R)\in T$.
\end{lemma}
\begin{proof}
If $p\in T$, every sufficiently late $C_j$ passes through $p$ by \eqref{dir}. For every sufficiently large $j$, $f^{j-1}p\in C_0\cap C_1$ by using both $C_j$ and $C_{j-1}$. Thus $p$ is preperiodic. If $\tau(p)=0$, the trace pairs to zero with every prime above $p$, since its pullback on a common resolution is bounded by a multiple of $Z_p$. The claim for a contracted curve follows by \eqref{transferformula}. Also $\lambda\tau(f(p))\ge\tau(p)$ by pulling back the ideal of $f(p)$.

Choose a big nef rational class $H_0$ on $X$ orthogonal to the boundary and the resolution curves above interior singularities, strictly positive on actual curves. Add to a very ample class effective rational combinations of the two disjoint negative definite blocks by solving the intersection equations. For some $a>0$, $a\lambda^{-n}(f^n)_*H_0\to\Xi$ by \eqref{spectral}. For any Cartier exceptional divisor $D$ over $p$, its pairing with the approximant is
\begin{equation}\label{directmeasure}
 a\lambda^{-n}\!\!\sum_{\substack{L\subset U\ {\rm prime}\\ f^n(L)=p}}
 (H_0,\overline L)\,c_{f^n,L}\,\ord_{(f^n)_\bullet L}(D).
\end{equation}
This follows on the resolved graph since only actual curves contribute on the source. Taking $D=Z_p$ shows that $T$ lies on the forward orbits of the images of the finitely many curves contracted in one step. The quasi-finite locus is dense, so this list is finite. Only preperiodic orbits in that list can contribute.
\end{proof}

Use the compact space $\mathcal V_p$ of real semivaluations on the completed local ring, trivial on the ground field and normalized by $\nu(\mathfrak m_p)=1$, with the topology of pointwise convergence. Values may be infinite. We use the resolution description of \cite[\S2]{GR} recalled in \Cref{angular}. For $v$ primitive above $p$ put $r_v=v(\mathfrak m_p)$ and $\hat v=v/r_v$. Exceptional divisor tests $\nu(D)$ are bounded continuous functions by the graph description. For a dominant return germ $F$ we use $G=F_\bullet$ on this space, restriction followed by normalization. At a contracted curve end the continuous extension is the divisorial ray obtained from the order along the contracted branch \cite[Propositions 4.3 and 4.4]{GR}. On primitive divisorial orders the symbol $F_\bullet$ will still mean primitive restriction.

Place each coefficient of \eqref{directmeasure} preceding $\ord_v(D)$, multiplied by $r_v$, at $\hat v$. The resulting positive measures have masses tending to $\tau(p)$. A weak star cluster measure $\sigma_p$ satisfies
\begin{equation}\label{sigma}
                 (\Xi,D)=\int\nu(D)\,d\sigma_p(\nu).
\end{equation}
Its support lies in the closure of finitely many forward divisorial orbits over $p$. Indeed at the first contraction the curve then present is one of finitely many primes, and the remaining trajectory is determined. The assertion holds also with any chosen power in place of $f$. For nonperiodic $p$ each orbit visits above $p$ at most once, giving finite support.

These tests determine the measure. The constant one comes from $Z_p$. For a local function $l$, $\min(\nu(l),N)$ is the test of $(l)+\mathfrak m_p^N$ after principalization, and formal functions can be replaced by algebraic jets. Thus tests separate points. Rational combinations are closed under minimum and maximum after refinement. To take a minimum clear denominators, add the two invertible fractional ideals with the specified orders on a common model and principalize their sum, first clearing poles by the same exceptional divisor if necessary. The lattice form of Stone--Weierstrass gives uniform density. Equivalently one may take limits on the compact space of functionals using subnets throughout.

For a divisorial point we have
\begin{equation}\label{atom}
                   \sigma_p(\{\hat v\})=r_v m(v).
\end{equation}
Indeed test with successive strict transforms of its prime. These decrease, have value $1/r_v$ at $\hat v$, and eventually vanish at each other point. To see the last assertion take coordinates $x,y$ at a putative persistent closed centre with the prime given by $x=0$. The value of $x$ is finite since the maximal ideal is principalized there. As long as the centre remains on the strict transform, the new parameter pair is $x/y,y$. The same strictly positive value of $y$ cannot be subtracted indefinitely. Infinite value separates at once. To justify the infimum, on the compact complement of any neighbourhood of $\hat v$ take a finite subcover and a common refinement making the tests uniformly small. Then shrink the neighbourhood by regularity of the measure.

Now on $C_j$ use all branches over $p$, placing their maximal ideal orders divided by $e_j$ at their normalized semivaluations. Their masses tend to $\tau(p)$, and by \eqref{dir} their limits satisfy \eqref{sigma}. Hence they converge to $\sigma_p$. Every open set meeting its support contains an actual branch for all sufficiently large $j$.

\begin{lemma}[Terminal branches]\label{terminal}
Let $F=f^h$ fix $p$. If all curve branches in a weak open set $O$ are sent by $G^n$ away from the finite list of branches of $C_0$ at $p$, uniformly for all sufficiently large $n$, then $O$ misses $\supp\sigma_p$. In particular this applies to a forward invariant open set disjoint from the terminal list and to all its finite inverse images.
\end{lemma}
\begin{proof}
Otherwise a branch of $C_{nh}$ in $O$ must map to a terminal branch after $n$ steps. None of the intermediate curves is contracted.
\end{proof}

\subsection{Nonfinite return germs}

\begin{proposition}\label{nonfinite}
Let $p\in T$ be periodic, $F=f^h$ fix $p$ and its germ there be nonfinite. Put $\Lambda=\lambda^h$. Then $\sigma_p$ is supported on finitely many divisorial points, each eventually reaching a fixed prime $E$ of positive limiting intersection. Its transverse index $c$ and residue degree $b$ for $F$ satisfy $c>b$. If an actual curve with positive limiting intersection reaches $p$ under an iterate of $f$, then
\begin{equation}\label{gapcb}
                            1<b<c<\Lambda .
\end{equation}
\end{proposition}

\begin{proof}
Apply \Cref{attract} to the return germ, which contracts a branch through $p$. By \eqref{directmeasure} for $F$, possible support consists of finitely many divisorial trajectories and their common weak limit $\nu_*$. Once a trajectory reaches a direction over $p$, it stays above $p$. If $\nu_*$ is nondivisorial it has an invariant weak neighbourhood avoiding the terminal branches. Indeed a fixed curve end cannot be a terminal branch since that would give a periodic curve. For an irrational point choose the interval in \Cref{attract} avoiding the finitely many rational ratios. Every possible support point enters that neighbourhood, contradicting \Cref{terminal} and $\tau(p)>0$.

Realize $\nu_*=\widehat{\ord}_E$ on a smooth good resolution $Y$ principalizing $\mathfrak m_p$. Write $g:E\to E$ for the induced morphism of the smooth complete curve of degree $b$, even if the surface lift is indeterminate at some points of $E$. We prove $c>b$. In the exceptional configuration take the effective rational divisor $D$ with intersection $-1$ on $E$ and zero on the others. All coefficients are positive by connectedness and matrix inversion. On a smooth graph $\pi,\psi:Z\to Y$ for $F$ compare
\[
                         N=\psi^*D-c\pi^*D
\]
over $p$. The coefficient on $\widetilde E$ is zero. Outside the exceptional set over $p$, $N$ is effective and includes the strict transform of every contracted branch through $p$. For each exceptional prime $L\ne\widetilde E$ over $p$ one has $NL\le0$ by projection formula. Solving on each block after removing $\widetilde E$ gives nonnegative coefficients, strictly positive throughout any block meeting a contracted branch. At least one contracted branch meets the exceptional set. Hence $N\widetilde E=c-b>0$.

\paragraph{Directions near the generic point of $E$.}
Consider a divisorial trajectory approaching $\hat v=\widehat{\ord}_E$ without landing there. Its late centres lie on $E$ since evaluation on $E$ tends to $1/r_v$. At a fixed centre $s$ take regular parameters $x,y$ with $E=(x=0)$ and $y|_E$ a parameter at $s$. Along the subsequence with centre $s$ the ratio $\rho=\nu(y)/\nu(x)$ tends to zero, by testing the blowup at $s$. For sufficiently small positive ratios the next centre is $g(s)$ and, in similarly chosen target parameters,
\begin{equation}\label{nearE}
    \nu(F^*x')=c\nu(x)+k_s\nu(y),\qquad
    \nu(F^*y')=d_s\nu(y),\qquad d_s=e_s(g)\le b .
\end{equation}
Here the pullbacks use the rational lift. Factor the $x$-power from each numerator and denominator. What remains is $y^j U+xV$ with $U$ a unit and $V$ regular. The residual order differences give $k_s\in\Z$ and $d_s$. Do the same for finitely many generators of a target affine chart, subtracting their values at $g(s)$ to check the centre. Away from a finite set the lift is regular with $x'=x^c U$ and étale restriction to $E$. Thus all late centres follow $g$, since the finite set only requires the fixed-centre calculation.

If the centres are eventually periodic, small positive ratios around the cycle decrease by a common factor less than one, by $d_s<c$. The corresponding open sets may be chosen to avoid the terminal branches. They are weak open by the point ideal and truncated local order tests. By \Cref{terminal} no point of this trajectory can be in the support.

\paragraph{A local degree bound.}
We record the following fact for this and the finite case. At a quasi-finite point $s$ over a normal point $t$, the sum of $c_u b_u$ for extensions of a given target divisorial valuation centred at $t$ with centre $s$ is at most the degree of this one finite germ. Indeed complete the map to a finite normal cover by Zariski's main theorem. Over the henselization at $t$ split it by points of the fibre \cite[Tag 04GH]{Stacks}. The factor for $s$ has generic rank the local degree, also read after completion. The henselian map to the completed valuation ring exists by the universal property. The induced map of henselization is injective, as the normal local henselization is a domain algebraic over the base at its generic point. After tensoring with the completed valuation field the extensions give factors of dimensions $c_u b_u$. The idempotent selecting $s$ picks exactly those with that centre, proving the bound.

If the centres wander, they eventually avoid every fixed exceptional chart condition. Any point of this trajectory in the support is an atom, since in a finite union of convergent sequences only the common limit need not be isolated. Thus all later points $v_i$ have $m(v_i)>0$. Eventually the only positive predecessor of $v_{i+1}$ is $v_i$. Other trajectories over $p$ coalesce after meeting, and the extra limit is fixed. Any other point of $T$ mapping to $p$ under $F$ is nonperiodic with finite support. Actual curves contracted by $F$ are finite in number. There are no positive predecessors at infinity.

Apply \eqref{localcount} for $F$ at separation length one, using \eqref{masssupply} to prescribe the endpoint. It gives $c_{F,v_i}b_{F,v_i}\ge\lceil\Lambda\rceil$. On the other hand the regular germ at the late centre has local degree $c$, from $x'=x^c U$ and the unramified tangential parameter. Thus $c\ge\Lambda$. Since the maximal ideal of $p$ pulls back there to $(x^{r_v})$ at both ends,
\[
      c_{F,v_i}r_{v_{i+1}}=c r_{v_i},\qquad
      r_{v_{i+1}}m(v_{i+1})\ge (c/\Lambda)r_{v_i}m(v_i)
\]
by \eqref{transferformula}. This gives infinitely many distinct atoms bounded below in mass, impossible.

Only trajectories arriving at $E$ can contribute. There are finitely many such primes and $m(E)>0$ by forward persistence. If $f^k(L)=p$ with $m(L)>0$, choose $0\le a<h$ with $h\mid k+a$. By \eqref{transferformula} take $a$ positive predecessor steps from $L$. Each is an actual curve since an interior point cannot map to a curve. Thus an actual curve reaches $p$ for the chosen power $F$, and following its divisorial images gives a positive predecessor of $E$ distinct from itself. On any positive path first reaching $E$, the point-centred part has no repetition and draws from the finite list over $p$ and the finite lists over nonperiodic points of $T$ eventually mapping to $p$. The actual curve part cannot repeat either and only finitely many ramified or contracted curves have index different from one. The product up to first arrival is therefore bounded. Apply \Cref{arrive} to get \eqref{gapcb}.
\end{proof}

%% file: sections/isotropic.tex
\section{Finiteness of the zero curves}\label{isotropic}

\begin{proposition}\label{zerofinite}
Under \eqref{remaining} and recurrence, there are only finitely many actual prime curves $D\subset U$ with $m(D)=0$.
\end{proposition}

\begin{proof}
If $\Xi^2>0$ choose $\eps>0$ so that $\Xi-\eps H$ still has positive square and positive pairing with $H$. Every finite trace is big by the index theorem and Riemann--Roch. Choose a model $Y$ leaving a tail sum less than $\eps/2$ in \eqref{canonicalmass}. All infinitely near multiplicities of an integral curve on $X$ are bounded by its $H$-degree, by taking a hyperplane through the initial point and using nonincrease under blowup. Thus
\[
          m(D)\ge(\Xi_Y,D_Y)-(\eps/2)(H,D).
\]
Off the finite support of an effective part of the big class $(\Xi-\eps H)_Y$, written as ample plus effective, this is positive.

Suppose $\Xi^2=0$. By \eqref{ineq} we have $A\Xi=\mu\Xi$. If $K_X\Xi_X+\sum a_z<0$, \Cref{moving} gives an invariant fibration with base degree $\mu$ and fibre degree $\lambda>\mu$, excluded by \Cref{twofib}. Thus the sum is zero. We claim that for every divisorial $v$,
\begin{equation}\label{isoid}
      (c_v-1)m(v)=0,\qquad \mu m(v)=b_v m(f_\bullet v).
\end{equation}
Realize $w=f_\bullet v$ on a target model $Y$ and $v$ on a smooth source graph $Z$. Then
\[
  0\le(c_v-1)m(v)
       \le K_Z\Xi_Z-\lambda K_Y\Xi_Y\le-\lambda K_Y\Xi_Y .
\]
As $Y$ increases the right side tends to zero by the sum equality. For the second relation fix a source model realizing $v$. Pull back the nef trace $\Xi_Y$ and project to that source model. Its intersection with the prime there is at least $b_v(\Xi_Y,D_{w,Y})$, because on the higher graph the total transform dominates the strict transform. The projected classes converge to the trace of $A\Xi$ by norm continuity. Take the infimum over source models to get $\mu m(v)\ge b_v m(w)$. The $c_v$-weighted sum of the differences is zero by \eqref{transferformula} and $\sum c_v b_v=\delta$. Thus equality holds term by term. Both identities hold also for each power with updated degrees.

\paragraph{Exceptional classes of a finite germ.}
By \Cref{nonfinite} and the first identity, every return germ at a periodic $p\in T$ is finite. Choose $F=f^h$ fixing all these periodic points and write $\Lambda=\lambda^h$, $\Delta=\delta^h$. Let $\mathcal H_p$ be the closed space of exceptional classes above $p$ with norm from negative intersection. Project $\Xi$ to $z\in\mathcal H_p$. Pullback by the local finite germ defines an operator $B$ on this space. If its local degree is $d_p$, then
\[
        (BD,BD')=d_p(D,D'),\qquad d_p\le\Delta.
\]
Indeed take the normalized base change of a target resolution by the finite germ and then a resolution of the source. Exceptional intersections on this proper modification over the local base satisfy the projection formula with that degree. The classes obtained agree on refinement, giving the operator by completion. For primitive $v$ over $p$ let $Z(v)$ represent the functional $D\mapsto v(D)$ for the intersection pairing. It is the full pullback of the dual divisor on any model realizing $v$. Evaluation gives
\[
                  B^\dagger Z(v)=c_{F,v}Z(F_\bullet v).
\]

We have
\begin{equation}\label{solvez}
       \Lambda z=B^\dagger z+u,\qquad
       u\in\operatorname{span}\{Z(w_1),\ldots,Z(w_l)\}
\end{equation}
for finitely many primitive $w_i$ above $p$. Here is the contribution from outside the finite germ. Test $\Lambda(\Xi,D)=(\Xi,F^*D)$ on an exceptional Cartier $D$ over $p$. Near $p$ the pullback is purely exceptional since no curve through $p$ is contracted there, giving $(z,BD)$. The projections to the mutually orthogonal spaces over other interior points vanish off $T$ by \eqref{sigma}. Of these only points mapping to $p$ can contribute. They are nonperiodic, so each projection is a finite combination of dual divisors by \eqref{sigma} and finite support. After subtracting the interior projections, what remains is realized on $X$ and orthogonal to every interior exceptional and boundary class, since $\Xi\perp\mathcal W$. Its pairing comes only from the finitely many actual curves contracted to $p$ by $F$.

More explicitly, realize the other contributing dual divisors on one fixed model. The trace of $F^*D$ there has on each actual prime $L$ contracted to $p$ coefficient $c_{F,L}(F_\bullet L)(D)$. The same coefficient rule holds for each of the finitely many exceptional primes on that model mapping to $p$. All other terms pair to zero with the classes in question. Pairing the entire trace, including the strict curves, therefore gives a fixed finite linear combination of such evaluations. This proves \eqref{solvez} even when a contracted curve passes through another predecessor point.

Since $\|B^\dagger\|=\sqrt{d_p}\le\sqrt\Delta<\Lambda$,
\[
                 z=\sum_{n\ge0}\Lambda^{-n-1}(B^\dagger)^n u .
\]
This series represents a measure converging in total variation as well. For each initial $Z(w)$ its $n$th unscaled term is one evaluation of total mass
\[
           c_{F^n,w}r_{F_\bullet^n w}
            =((B^\dagger)^nZ(w),Z_p)\le C_w d_p^{n/2}
\]
by Cauchy--Schwarz. Thus the possibly signed sum defines a finite measure, equal to $\sigma_p$ by uniqueness in \eqref{sigma}. In particular it is purely atomic on finitely many divisorial trajectories.

If infinitely many atoms have positive mass, one such trajectory is not preperiodic. Far enough along it, the positive predecessor is unique by the same coalescence argument as in \Cref{nonfinite}. The second identity in \eqref{isoid} makes \emph{all} predecessors positive. Thus the local degree bound there gives $d_p=\Delta$. In this case $F^{-1}(p)$ contains no other point of $U$. Otherwise a small neighbourhood of $p$ supplies $\Delta$ sheets over general nearby points, while a disjoint neighbourhood of another predecessor contains full-rank points arbitrarily close to it by dominance. Their open images would give additional sheets over some of those same general points. Consequently $u=0$ in \eqref{solvez}, as no actual curve or other interior point maps to $p$. This implies $z=0$, a contradiction.

Each $\sigma_p$ now consists of finitely many divisorial atoms. The corresponding dual classes are realized on finite models. Since $T$ is finite and no extra coordinates occur at infinity, $\Xi$ is Cartier. On a model realizing it, the limiting intersections are already the actual intersections with the strict primes. Infinitely many zero curves would give the second case of \Cref{moving} and again an invariant fibration of fibre degree $\lambda>\mu$, a contradiction.
\end{proof}

%% file: sections/finite.tex
\section{Equivariant modifications of finite return germs}\label{finite}

We now prepare the local part of the argument. We always take the finite germ at one specified point of a fibre. Its local degree can be smaller than the global degree. We work over $\C$ with germs of algebraic maps. We use good resolutions, with smooth exceptional components meeting with simple normal crossings. A pair with reduced boundary is log canonical if all exceptional log discrepancies are nonnegative, and a surface without boundary is klt if they are positive. In the formulas below a log discrepancy is the coefficient in the difference between the canonical divisor plus the full reduced boundary upstairs (including exceptional primes) and the pullback of the log canonical divisor downstairs.

\begin{proposition}\label{extract}
Let $F$ be a finite endomorphism germ of local degree $d>1$ at a normal surface point $p$. Assume one of the following.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is divisorial ramification and a reduced forward invariant algebraic curve germ $B$ containing all branch values.
\item There is no divisorial ramification and $F=f^h$ is a return germ at $p\in T$ in the setting of \Cref{pointtable}. Take $B$ empty.
\end{enumerate}
There is a projective modification, an isomorphism off $p$, with reduced exceptional fibre $E$ (possibly empty in \textup{(i)}). Near the fibre the surface is klt and the pair with the reduced union of $E$ and the strict boundary is log canonical. Some power of $F$ lifts to a regular finite map of the fibre germ, preserving that boundary with branch values in it. When $E$ is nonempty, its components are individually invariant and for this power $F^m$ the lift $G$ satisfies
\begin{equation}\label{extractformula}
   G^*E_i=aE_i,\qquad \deg(G|_{E_i})=a>1,\qquad a^2=d^m .
\end{equation}
In \textup{(ii)} the fibre is nonempty.
\end{proposition}

We use Wahl's and Favre's classification in the form of \cite[Theorem 4.42]{GR}. A noninvertible finite germ has log canonical underlying surface, klt exactly in the ramified case. For quotient singularities, rationality, contraction and finite covers of pairs we use \cite[Theorems 1.13.10 and 1.13.21, Propositions 1.13.15--16 and Lemma 1.13.17]{Kaw}, with numbering in the indicated draft. The classification and resolution graphs of the strictly log canonical germs are given in \cite[\S\S3.1--3.2]{GR}. We prove the needed inverse invariance in case (i). An assertion of total invariance for general finite ramified germs as in \cite[Theorem 4.41(2)(a)]{GR} would be problematic. For instance $(x,y)\mapsto(x^2,xy+y^3)$ fixes the ordinary order, by independence of the initial forms. The monomial order with weights $1,3$ on $y,u=x+y^2$ also maps to the ordinary order, since the initial forms are $y^4,uy$. These two different rays cannot both belong to a set fixed pointwise by the square. We do not use that assertion.

\subsection{Selecting exceptional primes in the ramified case}

On a log resolution $S$ of the pair write $D_i$ for the exceptional primes over $p$ and $M$ for their intersection matrix. Put
\[
 L_B=K_S+\widetilde B+\sum D_i,\qquad b_i=L_BD_i .
\]
Decompose $L_B=P_B+N_B$ with $N_B=\sum n_iD_i$, $n_i\ge0$, $P_BD_i\ge0$ and $n_i P_BD_i=0$. This is the unique minimizer on the nonnegative orthant of $\frac12 n^t(-M)n+b^tn$. It is rational by solving on the positive coordinates. It is also the coordinatewise least feasible vector for $n\ge0$, $b-Mn\ge0$. Indeed for another feasible $n'$ take $w=(n-n')_+$. Where $w_i>0$ we have $(M(n-n'))_i\ge0$, hence $(Mw)_i\ge0$ by the signs off the diagonal. Negative definiteness forces $w=0$.

Let $\mathcal S_B$ consist of the divisorial rays with $P_BD_i>0$. Blowing up a point on $r\le2$ branches of the total boundary adds $(2-r)$ times the new exceptional to the pullback of $L_B$. Add that correction to the pulled-back negative part. The conditions remain true, so this selection is independent of resolution. It is empty precisely for a log canonical pair. Indeed if empty, $P_B$ is the pullback of $K_X+B$ by orthogonality and the exceptional difference has nonnegative coefficients. Conversely in the log canonical case this pullback gives the decomposition. Here $X$ denotes the underlying germ, which is a smooth point or a quotient singularity and is $\Q$-factorial.

Adding branches to $B$ can only enlarge $\mathcal S_B$. On a common resolution $b$ increases, so $N_{B'}\le N_B$ for $B'\supset B$. At a selected vertex both negative parts have coefficient zero, and
\[
       P_{B'}D_i=P_BD_i+(\widetilde{B'-B}+N_B-N_{B'})D_i>0 .
\]
On the other hand, for $B'=(F^{-1}B)_{\rm red}$,
\begin{equation}\label{selection}
                  \mathcal S_{B'}=F_\bullet^{-1}\mathcal S_B .
\end{equation}
To see this, normalize the base change of the target resolution by the finite germ. Branching is confined to the total boundary, including the exceptional fibre. At a crossing, the complement of the axes in a small bidisc has fundamental group $\Z^2$. Thus each connected finite cover there comes from a finite-index sublattice, equivalently from taking coordinate roots and then a finite diagonal quotient. For one axis only its root is needed, and for no axes use purity. Normalization gives the unique normal extension. A given axis has just one prime preimage in a connected local sheet, since the corresponding ray is unchanged in the sublattice.

Resolve these toric charts by regular subdivisions to obtain $q:S'\to S$. The reduced inverse boundary consists of the strict $B'$ and all source exceptional primes. Logarithmic top forms pull back by a nonzero constant determinant in monomial coordinates, hence $L_{B',S'}=q^*L_{B,S}$ with compatible canonical divisors. By projection formula $q^*P_B,q^*N_B$ give the required decomposition. A positive intersection occurs exactly over a selected prime, and all extensions occur by finite normalization at its generic point. This proves \eqref{selection}, also for a finite map between two different germs with the stated branching property. Consequently $F_\bullet\mathcal S_B\subseteq\mathcal S_B$.

\paragraph{Contraction.}
Contract on $S$ all exceptional components outside $\mathcal S_B$. For a rational singularity every effective exceptional cycle $Z$ has $H^1(\cO_Z)=0$, by the restriction sequence, vanishing of $R^1p_*\cO_S$ for the resolution and fibre dimension one. This applies in particular to the fundamental cycle of every connected subconfiguration, which has arithmetic genus zero (equivalently use the lower bound in \cite[Theorem 1.13.10]{Kaw} and $h^0\ge1$). Its matrix is negative definite, so the cited contraction theorem contracts it algebraically to a rational singularity. The same argument permits keeping any single prime. These modifications over the germ can be performed on an algebraic resolution near $p$ and glued to the identity elsewhere. They are projective over the original surface. Indeed the remaining matrix is negative definite by the Schur complement, so one can prescribe all degrees on the remaining components to be one with a rational exceptional divisor. A common Cartier multiple exists by rationality and $\Q$-factoriality, extends by zero and is relatively ample by positivity on the only positive-dimensional fibre.

For the selected extraction $\eta:S\to Y$, put $\mathcal D=\widetilde B_Y+E$ with reduced structure. We have
\[
     \eta^*(K_Y+\mathcal D)=P_B,\qquad L_B=\eta^*(K_Y+\mathcal D)+N_B
\]
by pushdown and orthogonality on contracted components. Thus the pair is log canonical. Removing the boundary strictly increases log discrepancies with point centre on the fibre, so $Y$ is klt there. This also holds for the identity extraction by classification.

\subsection{Why the selected primes have unique predecessors}

We first suppose the underlying germ smooth and the selection nonempty. Our aim is to find a power fixing each selected ray with no additional predecessor in this local germ. The exceptional graph on $S$ is a tree of rational curves and its matrix is unimodular by using total transforms. After contractions every remaining prime is unibranch at each point, since two attachments to a connected contracted subtree would give a cycle.

\paragraph{The two axes of a quotient chart.}
At each point of $Y$ take a smooth quotient chart unramified off its centre. The reduced inverse boundary is log canonical by the finite-cover formula of \cite[Lemma 1.13.17]{Kaw}, so consists of at most two smooth transverse branches. Indeed a plane boundary of multiplicity at least three fails the first blowup test. In multiplicity two with doubled tangent, blowing up gives a coefficient-one exceptional and either multiplicity at least three in the reduced total boundary or tangency with that exceptional, which gives the same obstruction after another blowup.

We claim that two axes upstairs cannot both belong to the same selected prime $E_i$. Otherwise the group acts transitively on them by unibranchness. The kernel of the permutation gives a connected double cover of the germ, unramified off its centre, split along the punctured branch of $E_i$. There is no other selected component there. On $S$ the contracted subtree $D$ at this point meets $\widetilde E_i$ once on a component $D_l$. Write the cover by adjoining $\sqrt a$ for a meromorphic function. Its divisor on the resolution is $A+2L$ with $A$ a reduced sum supported on $D$. If $A=0$, the normalized pullback is étale since units locally have square roots. It splits over the tree of projective lines, contradicting connectedness of the fibre of the proper birational map to the normal double cover over its unique central point. If $D_l$ occurs in $A$, the local equation after removing a square is a square root of its parameter, contradicting splitting on the punctured transverse branch. Thus $A\widetilde E_i=0$. Its intersections with $D$ are even by the principal divisor identity and with other exceptional primes zero. This gives a nonzero kernel modulo two for the whole unimodular matrix, impossible.

For any power $G=F^m$ form the normalized finite base change of $Y$ by $G$. Its exceptional primes are the predecessors of the selected primes. Two intersecting primes there cannot map to the same selected prime. At the image take the smooth quotient chart above and the normalized pullback of the specified finite local sheet. A dominating local factor maps finitely onto the sheet and thus covers every prime through the point. Over the smooth chart the branch values are on the axes, since the branch values of $G$ are in $B$ off the exceptional set. A single axis has just one inverse branch in this factor by the sublattice calculation, and different axes cannot represent the same selected prime.

\paragraph{Comparison using a single exceptional prime.}
For $G_\bullet E=D$ use the extractions retaining only $E$ and only $D$. On a common smooth graph let $\pi$ map to the first and $\psi$ to the second. Then
\begin{equation}\label{singleprime}
               \psi^*D=c_E\pi^*E+N,\qquad N\ge0
\end{equation}
where $c_E=c_{G,E}$. In fact $N$ is $\pi$-exceptional by finiteness downstairs and has nonpositive intersection with each $\pi$-exceptional component. Matrix inversion gives effectivity and strict positivity throughout any connected contracted block with one strict inequality. For $D=E$, with residue degree $b_E$,
\[
                   b_E E^2=c_E E^2+N\widetilde E .
\]
Thus $b_E\le c_E$, and equality excludes every additional predecessor. Indeed such a prime can be realized on the graph, would have negative intersection with $N$, and its block meets $\widetilde E$.

For two primes $A,E$ let $m(A\mid E)$ be the coefficient at $A$ of the total pullback from the single extraction of $E$. This notation is local to this comparison. Solving the orthogonality equations gives $m(A\mid E)=\Gamma_{AE}/\Gamma_{EE}$ with $\Gamma=-M^{-1}$ on a common smooth model. Then
\[
       \rho(A,E)=-\log\big(m(A\mid E)m(E\mid A)\big)
\]
is positive for distinct vertices and additive along the tree. Indeed for a separating vertex $V$ the two columns on the block of $A$ after deleting $V$ solve the same homogeneous equations with proportional boundary values, giving $\Gamma_{AE}\Gamma_{VV}=\Gamma_{AV}\Gamma_{VE}$. Reading \eqref{singleprime} at $A$ on a graph realizing both images gives
\[
                c_A m(G_\bullet A\mid G_\bullet E)\ge c_E m(A\mid E).
\]
Exchange $A,E$ and multiply to see that distance does not increase.

\paragraph{Fixed vertices.}
Choose $m$ so $G_\bullet$ sends the whole finite selection into its periodic part and fixes the latter pointwise. If this part is a single vertex $E$ and another selected $A$ exists, choose one closest to $E$. Both are retained in the normalized base change by forward invariance. They map to $E$, so cannot meet. On the path in a common resolution there must be another vertex retained on the base change between them, since otherwise their images there meet. For the first such $V$ from $E$, $G_\bullet V$ is selected and different from $E$ by the intersection exclusion. But its distance to $E$ is at most $\rho(V,E)<\rho(A,E)$, impossible. With only $E$ selected, connectedness of the exceptional fibre after base change and the same exclusion give a single predecessor.

Suppose there are distinct fixed vertices $A,E$. The two coefficient inequalities force $c_A=c_E$ and equality at $A$ in \eqref{singleprime} for the extraction of $E$. Thus $N$ vanishes over the centre $s$ of $A$ on this extraction, by positivity on whole blocks. Every component of that fibre maps to a point, so the lifted rational map is regular there and fixes $s$, by connectedness and normality. Take $t$ vanishing at $s$ with nonzero restriction to $E$. For every such function $l$,
\[
                  \ord_A l\le C\ord_{s^\nu}(l|_E).
\]
Indeed on a fixed resolution the exceptional coefficients of $l$ over $s$ have nonpositive intersection vector. At the unique attachment to $\widetilde E$ the coefficient is bounded by the order on its normalization. Each adjacent coefficient is bounded by the preceding one times the absolute self-intersection of the preceding component. Follow the finite path to $A$. Applying this to $t\circ G^n$ bounds $c_A^n\ord_A t$ by a constant times $b_E^n$, since the restriction has degree $b_E$. Hence $c_E\le b_E$. Equality excludes additional predecessors. This works for every fixed vertex, so all selected vertices are fixed and have unique predecessors.

\paragraph{Descent from the smooth germ.}
For a quotient germ use a finite smooth cover $\sigma$ unramified on the punctured germ. There is a finite lift $H$ with $\sigma H=F\sigma$ by \cite[Proposition 6.1]{GR}, or by lifting on the punctured smooth germ and extending. The pulled-back boundary is forward invariant and contains all branch values, and \eqref{selection} for $\sigma$ identifies its selection with the full inverse selection. The smooth proof applies to it. For the resulting power all selected vertices downstairs are fixed. Any additional predecessor lifts to a vertex upstream of the upstairs selection, contradicting its unique-predecessor property. This completes the ramified case of the valuation assertion.

\subsection{The zero-discrepancy skeleton}

Consider now case (ii) of \Cref{extract}. By \cite[Theorem 4.42 and Lemma 6.2]{GR} the point is log canonical but not klt. In the normalized space $\mathcal V_p$ the zero log discrepancy set $S$ is a point, a segment or a circle, $G=F_\bullet$ has $G^{-1}S=S$ and acts by a surjective isometry on $S$. These last conclusions use the unramified discrepancy formula, surjectivity for finite germs and nonexpansion, which also follows from \eqref{idealratio}. We must exclude infinite-order motion on the circle.

Let $r:\mathcal V_p\to S$ be the retraction obtained by projecting to a graph over the minimal good resolution and collapsing the attached trees. By the graph description in \cite[\S\S2.5 and 3.2]{GR} the complementary branches attach at single points of $S$, and $r$ is locally constant off $S$ (separate a point from $S$ on a high graph). Since the image of a connected branch misses $S$ and its closure meets the image of the attachment point, $rG=Gr$, including for curve ends. The angular topology on $S$ is the graph topology.

Let $R$ be the finite set of projections of the terminal branches of $C_0$ at $p$. For all sufficiently large $n$ the curve $C_{nh}$ has a branch over $p$, and every such branch $\nu$ satisfies $G^n r\nu\in R$. Fix any point of $\supp\sigma_p$, which is nonempty by $\tau(p)>0$, and let $z$ be its projection. For every $\eps>0$ and all large $n$ such a branch can be chosen with $\rho(r\nu,z)<\eps$, by the second description of \eqref{sigma}. Thus $\operatorname{dist}(G^n z,R)\to0$. Every point of a compact space under a surjective isometry is recurrent, as one may shift arbitrarily close pairs with arbitrarily large index differences back to time zero. Hence each $G^jz$ belongs to $R$, so $z$ is periodic. A power fixing $z$ and preserving orientation must act trivially on a segment or on a circle cut at $z$. Otherwise a nonfixed orbit is strictly monotone and cannot recur.

Realize $S$ on the minimal good resolution. By the surface graphs of \cite[\S\S3.1--3.2, Figure 1 and Theorem 3.6]{GR}, the zero vertices form the elliptic vertex, the cusp cycle, or the central vertex or segment of the quotient configurations. The other components are attached rational chains with positive log discrepancies. Indeed the core discrepancies are nonpositive by that theorem, hence zero by log canonicity, and the equations on each tail give positive values by matrix inversion starting from its free end. Subdivide zero edges if necessary to separate nodes. Each omitted chain has self-intersections at most $-2$, hence its reduced sum is its fundamental cycle and has arithmetic genus zero. Contract the chains as before. Write $S_0$ for the resolving surface, $\eta$ for this contraction and $E$ for the remaining reduced exceptional divisor. Then
\[
             \eta^*(K_Y+E)=K_{S_0}+\sum_i D_i-\sum_i\alpha_i D_i ,
\]
where $\alpha_i$ are the numerical log discrepancies on $S_0$. The equality follows by pushdown and orthogonality on the omitted chains. It needs no Cartier assumption on the original canonical divisor. The pair is log canonical with klt underlying surface, as in case (i). By total invariance of the skeleton, each retained vertex has only itself as predecessor for the chosen power.

\begin{proof}[Completion of the proof of \Cref{extract}]
If no extraction was made there is nothing further to prove. Otherwise take the normalized graph of the lift of the chosen power. A positive-dimensional fibre of its first projection must have a curve image by the second projection, as normalization of the graph is finite. That curve is a retained component and would have an additional predecessor. Hence the lift is regular along the whole fibre by normality. It maps each component dominantly to itself and contracts no other curve near that fibre by finiteness below. On the germ of the whole compact fibre it is finite, by taking the inverse image of a sufficiently small finite representative downstairs and using properness of the modification. The strict boundary is preserved and all branch values off the fibre are already in it.

Write $G^*E_i=a_i E_i$ and let $b_i$ be the degree on the component. The projection formula gives $a_i E_i^2=b_i E_i^2$ with $E_i^2<0$ by negative definiteness. Since the prime has a unique predecessor in the germ, $a_i b_i=d^m$. This gives \eqref{extractformula}.
\end{proof}

\subsection{Coordinates after extraction}\label{charts}

At a fixed point of a returning power on the log canonical model, denote the finite return by $T$ and its reduced boundary by $D$. Use a smooth quotient chart $\sigma$ étale off the centre. The boundary upstairs consists of at most two transverse axes as proved above. Lift $T$ to $H$ as in the descent argument. The local degrees of $H,T$ are equal, and the branch values of $H$ lie on the axes by the identity $\sigma H=T\sigma$ in codimension one. Each target axis has one inverse branch by the local cover calculation. The source axes map into the target axes, so they give all these inverse branches and are permuted. Without axes the lift is unramified by purity and has degree one. In degree greater than one, taking at most a square and switching the axes if needed, the two possible forms are
\begin{align}
 H(x,y)&=(x^a u(x,y),g(y)+xh(x,y)),\quad a>1,\quad g'(0)\ne0,\label{oneaxis}\\
 H(x,y)&=(x^a u(x,y),y^b v(x,y)),\quad a,b>1 .\label{twoaxes}
\end{align}
The factors $u,v$ are units. With one axis the cover is a root in the normal coordinate and the restriction is unramified. Two axes with one exponent one are included in \eqref{oneaxis}.

We specify the algebraic meaning of these charts. An analytic quotient presentation gives isomorphic completed local rings, hence a common pointed étale neighbourhood by \cite[Lemma 37.39.7, Tag 0CAT]{Stacks}. Pull back the finite linear quotient to this neighbourhood. In the strict henselization of the smooth source one lifts the base map first to the chosen target neighbourhood. Normalizing the pullback of the quotient gives an étale map away from the centre, hence everywhere by purity. Choose one sheet to get a lift. The branches of a normal crossing in the chart separate étale locally, and parameters for them can be taken there. Indeed the quotient chart is unramified in codimension one, and the origin is the only point over the origin in the finite local model. The lift is finite since its composite with the quotient is finite. All maps, units and identities involve finitely many elements and equations of henselizations, so descend to finitely many pointed étale neighbourhoods. The single-variable series $g$ simply denotes restriction in these coordinates. Thus no infinite sequence of analytic coefficients has to be put in a field of definition. In particular the charts providing coordinates and the map to the surface may be taken quasi-finite by shrinking. All calculations of exceptional components above can be made on algebraic resolutions, since the boundary branches come from algebraic curves and further point blowups and the indicated contractions are algebraic.

%% file: sections/returns.tex
\section{Compatible limits and finite local returns}\label{returns}

We will make a single choice of place after describing all the finite geometric data. This section explains what can be required of it. Fix a finitely generated field $K/\Q$ containing these data. Use an embedding into a finite unramified extension $P/\Q_\ell$, $\ell>2$, preserving specified nonzero elements as units and specified finite diagrams under reduction. Such embeddings are obtained by the smooth parameter construction of \Cref{avoid}. We call the resulting conditions good reduction conditions. Enlarge the field of local points finitely when lifting a point, keeping the original unramified field for interpolation.

Spread the morphism and starting point over one model, so that every iterate is integral. Integral points of a separated finite type model over the local integer ring form a compact space. A finite affine cover suffices since any open containing the closed image of a section contains the whole section, and affine integral solutions are compact. Every accumulation point is periodic modulo each power of the maximal ideal, by finiteness of the corresponding sets. Hence a strictly preperiodic algebraic point cannot be an accumulation point, since a sufficiently high congruence distinguishes it from its finite cycle. If a subsequence tends to a fixed point of a chosen power, restrict to a class modulo that power retaining the subsequence. The whole tail of that class then converges to the point by preservation of all congruences.

\begin{lemma}[Interpolation]\label{interpolate}
A periodic residue cycle in the smooth étale locus, or a residue ball at a fixed algebraic point with isomorphic return germ and good reduction of its tangent map, cannot support infinitely many visits to a curve by a dense orbit.
\end{lemma}
\begin{proof}
At smooth residues use étale coordinates and compose the integral series along the cycle. At a possibly singular fixed point take an affine embedding and represent the return by ambient regular fractions. Extend its invertible tangent map to an invertible linear map of the ambient space. The differences of the rows annihilate the tangent space and are combinations of the differentials of defining equations. Adding the corresponding combinations to the coordinate lifts realizes the extension. Preserve this finite computation under reduction. In either case translate by a lift and scale by $\ell$. On the unit ball the return reduces coefficientwise to an invertible affine map, as terms of degree at least two are divisible by $\ell$. Taking its order over the residue field gives the identity modulo $\ell$ coefficientwise. Poonen \cite[Theorem 1]{Poonen} gives analytic interpolation of the iterates on the time disc, since $1>1/(\ell-1)$. On a class with infinitely many visits the equations of the curve vanish identically in time by the identity principle. This contradicts density of that arithmetic subsequence.
\end{proof}

\subsection{A degree bound before taking a direction}

Fix an iterate as the time step, of topological degree $\Delta$. In a class with infinitely many visits start a chain anew as in \Cref{chain}. Along the nested subsequences take simultaneous limits $z_j\in L_j(P)$ of the actual points at $j$ preceding steps, after lifting smooth hits to the complete normalizations. At each fixed depth only finitely many singular hits need be discarded. Compactness and diagonal extraction give $F_jz_j=z_{j-1}$. The same construction works on an algebraic modification if the points lift uniquely and the iterates used are regular at the successive limiting centres. At each depth one may first pass to a subsequence on the complete normalized curve, without assuming that the map of the ambient modification is globally regular. Use strict curves there. The fields of functions and degrees are unchanged, and each rational restriction extends on its complete normalization.

\begin{lemma}\label{limitdegree}
Suppose all $z_j$ are algebraic over $K$ and positive integers $r_j$ satisfy, eventually,
\begin{equation}\label{branchineq}
                e_{z_j}(F_j)r_{j-1}\ge2r_j .
\end{equation}
Then $[K(z_j):K]\le2\Delta$ for every $j$. If their centres $q_j$ lie on a finite union of invariant curves with restriction degrees greater than one and $q_j$ maps to $q_{j-1}$, then $q_0$ is periodic. Here the maps must be regular at these centres and induce the indicated maps on normalizations.
\end{lemma}
\begin{proof}
The fields form an increasing sequence. Once a degree exceeds $2\Delta$, no later $z_j$ can ramify because the ramification divisor defined over $K$ has degree at most $2\Delta$. Then positive integers decrease geometrically, impossible.

Lift each $q_j$ to the complete normalization of any component containing it and follow it forward to a lift of $q_0$. There are finitely many endpoints and the degrees of these lifts are uniformly bounded by the first assertion and the finite normalization fibres, after fixing fields for the components. For a restriction map $g$ of degree $d>1$ and an ample height, $h(gx)\ge c h(x)-O(1)$ for any fixed rational $1<c<d$, since $g^*H-cH$ has positive degree. Thus the initial lifts have bounded height, so Northcott in \Cref{chains} gives finitely many possibilities. A repetition gives periodicity. The same height argument applies to any backward sequence of bounded field degree on one smooth projective curve.
\end{proof}

For example $r_j$ may be the order on the branch of an ideal whose pullback is contained in its square. For a $\Q$-Cartier divisor use a fixed Cartier multiple. Neither the points nor all the inverse curves must be specified in advance at the place.

\subsection{Return to a log canonical point}

\begin{lemma}\label{lcpoint}
Suppose a finite ramified return on a log canonical model has the charts of \Cref{charts}. For sufficiently good reduction there cannot be infinitely many visits to a fixed curve tending to the central point in one return class of a dense orbit. This applies also to a lift along the exceptional fibre in \Cref{extract}.
\end{lemma}
\begin{proof}
Fix the power giving the chart and a time class retaining infinitely many visits. Its tail converges to the centre. Require the maps, coordinate Jacobians and units in \Cref{charts} to have good reduction, and $\ell$ prime to the exponents. Each pointed étale chart lifts uniquely in the indicated residue ball by Hensel's lemma and has integral series in local smooth coordinates. For the finite smooth cover take one lift of an initial point over a finite extension. The fibre above the central point has one point, and we preserve this support statement on reduction. Properness of the finite map puts the lift in the desired ball. Subsequent lifts follow $H$ in that same local field. Their limits over the centre can only be the origin. An orbit on an invariant coordinate axis projects into an algebraic set of dimension at most one, excluded by density. Here and below one may take the strict transform of the target on a modification. Algebraic curves on the chart have finitely many branches, parametrized near the point by their normalizations after finite extension.

\paragraph{One contracting coordinate.}
In \eqref{oneaxis} the integral series $g$ has isometric inverse on the open unit ball. Write $H^n=(X_n,Y_n)$ and $W_n=g^{-n}(Y_n)$. On each closed bidisc of radius $r<1$ the Gauss norm satisfies
\[
              \|W_{n+1}-W_n\|_r\le\|X_n\|_r\le r^{a^n},
\]
by integrality of the inverse series and the error term $X_n h(X_n,Y_n)$. The limit $W$ is analytic with $W(0,y)=y$ and $WH=gW$. Its absolute value is constant on an orbit, hence zero on the convergent tail. By the implicit function theorem this zero locus is one smooth analytic graph near the origin. The equations of the target pulled back to it vanish at infinitely many points tending to zero, hence on the graph. This puts the whole tail in the target.

\paragraph{Two contracting coordinates.}
In \eqref{twoaxes} the ratio of coordinate valuations is multiplied by $a/b$ each step. On a fixed nonaxis branch through the origin it tends to the ratio of two positive orders. Thus $a=b=d$ is necessary for infinitely many visits. The valuation ratio is now constant, say $r/s$ in lowest terms. We need periodicity of a leading coefficient, which we obtain before changing analytic coordinates.

Take the compatible limits on the base of the smooth cover for the current power. The reduced boundary has a local Cartier multiple whose equation upstairs is a unit times $(xy)^m$ since the quotient is unramified in codimension one. Its pullback by the return downstairs is $d$ times the same divisor, by testing on the cover. This identity is local at the point. No recurrent curve can be one of the boundary components, which have only finitely many forward curve images or are exceptional. All $z_j$ are over the prescribed algebraic point and are algebraic. Taking their orders on the Cartier multiple gives \eqref{branchineq}, hence the field-degree bound of \Cref{limitdegree}.

For each fixed $j$, along the lifted actual orbit take also a compatible choice of limiting branch on the smooth chart. More explicitly, use the disjoint union of complete normalizations of the geometric components lying over and dominating the $j$th curve, including all conjugates. This union descends to $K$. Its total degree to $L_j$ is at most a fixed bound for the size with multiplicity of the generic fibres of the quasi-finite chart, obtained for instance by a finite completion and a finite stratification. At a general point of the curve this also follows by counting distinct geometric points in the chart in characteristic zero. Exclude finitely many bad points for each fixed $j$ before taking the diagonal subsequence. The lifts of the actual sequence to this union are unique on the smooth disjoint open and hence in the common local field. Each limiting branch is among a bounded number of points above $z_j$, so has bounded degree over $K$ even if its individual component is defined over an extension.

On any such branch the coordinate orders have ratio $r/s$ by the actual valuation ratio. Thus $t=y^r/x^s$ takes a finite nonzero value $\alpha_j$ on its normalization. The chart is algebraic, so these values have uniformly bounded field degree. Passing to the limit in the actual relations gives
\[
             \alpha_{j-1}=c\alpha_j^d,\qquad c=v(0)^r/u(0)^s.
\]
By the height argument of \Cref{limitdegree}, $\alpha_0$ is periodic for $t\mapsto ct^d$.

Put $U=u/u(0)$ and define
\[
                    X=x\prod_{i\ge0}(U\circ H^i)^{1/d^{i+1}} .
\]
Take roots with constant term one. The binomial coefficients are integral since the exponents are $\ell$-adic integers. On each closed ball of radius $\rho<1$, the norm of the $i$th factor minus one is at most $\rho^{d^i}$. Hence $X\circ H=u(0)X^d$. Define $Y$ similarly using $v$. The linear part is the identity, giving analytic coordinates near zero. Then $z=Y^r/X^s$ satisfies $z\circ H=cz^d$ exactly and $z/t\to1$ on the tail. It approaches $\alpha_0$ on the visit subsequence. This periodic value is a unit since $c$ is a unit. For its period $l$, the $l$th iterate preserves distance to $\alpha_0$ on its residue ball, by factoring a difference of powers with $\ell\nmid d$. In a class modulo $l$ with infinitely many such visits the values must thus eventually equal $\alpha_0$.

The equation $Y^r=\alpha_0 X^s$ gives a single analytic branch since $r,s$ are coprime. Over a finite extension use $X=w^r$, $Y=b_0 w^s$, $b_0^r=\alpha_0$, with unique inverse parameter off zero by Bézout. Pulling back the target equations to this branch gives identically zero by the same identity principle. This contradicts density of the arithmetic subsequence.
\end{proof}

\subsection{From an exceptional fibre to a point}

\begin{proposition}\label{finitereturn}
At a point covered by \Cref{extract}, finitely many good reduction requirements exclude infinitely many visits tending to that point. If an exceptional fibre is extracted, even an entire return class reducing to that point has all its accumulation points downstairs equal to it. Without extraction, a nonisomorphic return in its residue ball either tends to the point or has all accumulation points on the projection of an invariant axis with transverse ramification.
\end{proposition}
\begin{proof}
In the identity case use \Cref{lcpoint} for visits tending to the point. The alternatives for a residue ball follow from \eqref{oneaxis} and \eqref{twoaxes}, since the valuation of each contracting coordinate grows geometrically. The image of the contracting axis lies on a periodic curve with transverse ramification, as can be checked at its generic point on the algebraic chart.

If an extraction is made, fix the power of \eqref{extractformula}. Spread regularity on the whole exceptional fibre, the equality for a Cartier multiple of the reduced fibre and its support over the base point. Actual points off the centre lift uniquely by properness. In the indicated residue ball the lifts reduce to the fibre. The positive order of the Cartier multiple grows by the factor $a$ each step, so every accumulation point lies on the exceptional set and projects to the centre.

A subsequence of visits has lifted limit $o$ on the intersection of the strict transform of the target with the exceptional fibre. Take compatible limits as in \Cref{limitdegree}. Each centre lies in the finite intersection of a strict curve with the fibre, so is algebraic, as are its normalized lifts. Orders on the Cartier multiple satisfy \eqref{branchineq} by \eqref{extractformula}. The restriction degrees are $a>1$, so $o$ is periodic. Before choosing the place we may list all periodic points of this finite intersection, their cycles and the needed charts and return powers. At such a point the return is ramified since a component through it has transverse index greater than one. Pass to a time class tending to $o$, and use \Cref{lcpoint}, rebuilding the inverse chain for its power if needed. The lifted maps only have to be regular near the indicated fibre, since the strict curves and their function fields come from the original system.
\end{proof}

%% file: sections/exceptional.tex
\section{Returns near an attracting exceptional divisor}\label{exceptional}

Let $p$ be a periodic point reached by a positive-intersection actual curve contracted under iteration. Suppose $F=f^h$ fixes $p$ and has a nonfinite germ there. Use \Cref{nonfinite}, the smooth model $Y$ realizing the attracting prime $E$ and principalizing $\mathfrak m_p$, the rational lift $G:Y\dashrightarrow Y$ and $g:E\to E$ of degree $b$, with transverse index $c>b>1$. All these properties persist on taking powers. We can and do choose a power with
\begin{equation}\label{super}
                       F^*\mathfrak m_p\subset\mathfrak m_p^2 .
\end{equation}
Indeed the order at $E$ of the pullback under the $n$th iterate grows as $c^n\ord_E(\mathfrak m_p)$. In the complete local ring the ideals of order at least $k$ along $E$ have zero intersection, since the prime still defines a discrete valuation on the resolution after completion at the normal point. Their images modulo each fixed power of the maximal ideal stabilize by finite length. The stabilized images map onto one another by taking a common sufficiently large $k$ for adjacent levels. A nonzero stabilized image would lift by completeness to a nonzero element in every ideal, as ideals are closed. Thus sufficiently high orders imply membership in $\mathfrak m_p^2$, which descends by faithful flatness.

It follows that with good reduction a return class reducing to $p$ converges to $p$. We take a branch $\gamma$ of a recurrent target $C$ at $p$ and consider infinitely many visits whose lifts to its normalization tend to that branch point. The image branches $\gamma_i=F^i\gamma$ are on distinct actual curves by recurrence. For each fixed $i$ the visits shifted by $i$ steps lift on $Y$ with limit the centre of $\gamma_i$. This follows by extending the composite map from the original complete normalization to $Y$, even if an intermediate surface lift is undefined at the limiting centre.

\subsection{An exceptional set independent of the iterate}

\begin{lemma}\label{endpoints}
There is a finite $S\subset E$ such that for every $n\ge1$, if $s,g^n(s)\notin S$, the map $G^n$ is regular at $s$ and its finite germ in smooth parameters has the form
\begin{equation}\label{endpointchart}
             (x,y)\longmapsto(x^{c^n}u(x,y),v(x,y)),\qquad
                      u(0,0)\partial_y v(0,0)\ne0,
\end{equation}
where the first coordinate cuts out $E$ at both ends. The intermediate points may belong to $S$.
\end{lemma}
\begin{proof}
Include in $S$ the crossings with other exceptional components, the indeterminacies on $E$ of $G$, the ramification points of $g$, and the following closed points on $E$.
\begin{itemize}
\item Include intersections with strict transforms of the zero curves of \Cref{zerofinite} and the closed centres of positive-intersection divisorial valuations above $p$ on this model. These centres are finite by \eqref{atom} and \Cref{nonfinite}.
\item Include intersections with the strict transforms of all forward curve images, starting at step one, of positive divisorial ramification curves of $f$. Stop each sequence at contraction. This is finite by \Cref{critfinite}.
\end{itemize}
Fix the endpoints $s$ and $t=g^n(s)$ outside this set. On a smooth graph $\pi,\psi:Z\to Y$ of $G^n$ let $\tilde s$ be the point of $\widetilde E$ over $s$. Its image is $t$. The two composites to the original completion, using $\psi$ or $F^n$ following $\pi$ and blowdown, agree above the original open surface by regularity there.

Let $W$ be the connected component of $\psi^{-1}(t)$ containing $\tilde s$. Then $\pi(W)=s$. Otherwise its image contains a curve through $s$ other than $E$, necessarily the strict transform of an actual curve. By the source exclusions it has positive limiting intersection. Its image valuation under $F^n$ is positive by \eqref{transferformula} and centred at $t$, contrary to the target exclusions.

Factor $\psi$ by Stein factorization as $\kappa:Z\to Z'$ followed by a finite map to $Y$. Then $W=\kappa^{-1}(z')$ for some $z'$. In the finite normal germ at $z'$ only $E$ can be a branch value. Indeed a ramification prime over any other branch has strict transform meeting $W$, so its $\pi$-image passes through $s$. If this image is a point or is $E$, its image under $\psi$ lies in the exceptional fibre, which near $t$ has only $E$. Otherwise it is an actual curve of positive limiting intersection. Its last image is still an actual curve, so all intermediate images are actual curves, and one step has divisorial ramification by multiplication of indices. The last image is in the second exclusion above, a contradiction.

The one-axis finite cover calculation of \Cref{finite} shows that $Z'$ is smooth at $z'$ and there is only one reduced inverse branch of $E$. Consequently only $\widetilde E$ among the primes meeting $W$ can dominate $E$. If a component of $\pi^{-1}(s)$ maps to a curve by $\psi$, follow the connected fibre from $\tilde s$ to the first such component. The preceding part lies in $W$ and its image is $t$, forcing this component to dominate $E$, a contradiction. Thus $\pi^{-1}(s)=W$. In the closed image of $(\pi,\kappa)$ both projections have singleton fibres at the corresponding points, hence are local isomorphisms by properness, birationality and normality. The lift has the specified finite germ, and its transverse exponent is $c^n$ by multiplicativity.
\end{proof}

\subsection{Wandering centres and a simultaneous choice of place}

Suppose an algebraic centre $s_0$ of one of our image branches is wandering for $g$ and its entire forward orbit avoids $S$. We may have finitely many such choices on different curves $E$. Require at one place that the respective residue orbits avoid the reductions of all periodic points in $S$ and their cycles. This is the simultaneous version of \Cref{avoid} on projective curves. For clarity, in that proof choose the same auxiliary place, take the integer $m$ larger than all the residue point counts and take the compositum of the splitting fields of the finite predecessor tables. A single lift of the auxiliary Frobenius has no fixed point on any of those tables, by properness on each curve. Use the same conjugacy class and separate the finite initial segments on every curve. For a parameter field choose the second specialization in the common auxiliary ball avoiding the union of the finitely many bad closed loci, then a local generic point at the final place. Thus the construction needs no avoidance for deep inverse images in $U$.

Separate the distinct points of $S\cup g(S)$ under reduction and spread \eqref{endpointchart} for $1\le n\le |S|+1$ only. For each such $n$ the required regularity, local equation up to a unit and tangential étaleness hold on the quasi-compact set $E\setminus(S\cup g^{-n}S)$. A finite cover by charts and the absence of points missed by the cover spread after localization. This makes the formula valid for all lifts of good residue endpoints, even when some intermediate residues are bad.

\begin{lemma}\label{wandercentre}
With these finite requirements, infinitely many shifted visits converging on $Y$ to $s_0$ are impossible.
\end{lemma}
\begin{proof}
The eventual residue cycle of $s_0$ contains a point outside $\bar S$. Otherwise separation of $S\cup g(S)$ identifies the cycle with a genuine cycle in $S$, excluded by avoidance. Shift by a fixed $t$ to $s_1=g^t(s_0)$ reducing to such a good point on the cycle. The shifted visits converge to $s_1$ by regularity along those finitely many characteristic-zero centres. Let $r$ be its residue period. In the cycle mark all positions outside $\bar S$. Consecutive marked positions are separated by at most $|S|+1$ since the cycle has distinct points. Starting at a sufficiently late shifted visit we can apply \eqref{endpointchart} across each gap directly. It computes the actual lift at the end of the gap by blowdown and uniqueness off the exceptional set, after discarding a finite prefix. Thus at intervals of $r$ steps the lifts stay in the ball of $\bar s_1$ and the positive valuation of $E$ is multiplied by $c^r$.

Select a class modulo $r$ with infinitely many shifted visits and rebuild the chain for $F^r$ with the shifted curve as target. All compatible limits lie on $E$ and in the strict curves, so are algebraic. The intermediate marked centres have good reduction and the gap formulas compose at the characteristic-zero limits. For orders $a_j$ along $E$ we get $e_{z_j}(F_j)a_{j-1}=c^r a_j$. The restriction $g^r$ has degree greater than one, so \Cref{limitdegree} makes $s_1$ periodic, impossible. The numbers $t,r$ can be chosen after the place.
\end{proof}

\subsection{The closure of the forward branches}

\begin{proposition}\label{touch}
Let $W$ be the weak closure in $\mathcal V_p$ of the normalized semivaluations $\nu_i$ of $\gamma_i$. If $\widehat{\ord}_E\in W$, finitely many good reduction and projective avoidance requirements exclude infinitely many visits along $\gamma$ tending to $p$.
\end{proposition}
\begin{proof}
All the centres on $E$ lie over one finitely generated field after adjoining the initial branch point. Each is obtained by evaluating a morphism from the same normalization at that point. If infinitely many distinct centres occur there, choose one wandering and avoiding $S$ at every future step. Indeed the preperiodic points of $g$ and all predecessors of $S$ over this field form a finite set by the expanding height inequality of \Cref{limitdegree} and Northcott. The chosen trajectory then follows $g$ by \Cref{endpoints}, and \Cref{wandercentre} applies.

If the centres on $E$ are finite in number, approach to the divisorial point gives arbitrarily small positive ratios $\nu_i(y)/\nu_i(x)$ at one of them. This follows by testing $E$ and the blowups of the finitely many centres, as in \Cref{nonfinite}. Choose parameters there and at their immediate images. Equation \eqref{nearE} sends a sufficiently small positive ratio to
\[
                  \rho'=\frac{d_s\rho}{c+k_s\rho}.
\]
It stays small and decreases by a fixed factor less than one since $d_s\le b<c$. Thus the centres enter a cycle in the finite set, with arbitrarily small positive ratios.

Preserve the finitely many leading terms used in \eqref{nearE} on this cycle, including the chart generators and the separation of its centres from distinct original branch centres. For actual local points with positive parameter valuations and sufficiently small ratio, the term $y^j U$ strictly dominates $xV$ in every factored expression. Hence the same laws hold for local valuations, and the first valuation grows by a factor bounded below by a number greater than one. Fix one iterate $i$ with image branch already in this interval on the cycle. Along visits shifted by $i$ the actual valuation ratios tend to this branch ratio by parametrization. From one sufficiently late shifted visit all subsequent ratios therefore tend to zero and the residues follow the cycle. A further subsequence along $\gamma$ tending to $p$ must lift to its original centre. If that centre is on this cycle its ratio tends to a positive number or is infinite, since $\gamma$ is not in $E$. Otherwise the residue balls are separated. Both possibilities are contradictory.
\end{proof}

It remains possible that $W$ misses the attracting divisorial point. In this case every element of $W$ has infinite skewness by forward invariance and \Cref{attract}. The next argument deals with precisely this case.

%% file: sections/truncation.tex
\section{Comparing two visits by finite truncations}\label{truncation}

Retain $F,p,\gamma_i,\nu_i,W$ from \Cref{exceptional}, with \eqref{super} and $W$ consisting of infinite-skewness semivaluations. Use the same initial parameter $t$ on the normalization of $\gamma$ in every composite $\gamma_i(t)$. These parametrizations need not be primitive.

\begin{proposition}\label{twovisits}
In this case finitely many good reduction requirements exclude infinitely many visits along $\gamma$ converging to $p$.
\end{proposition}

The point is that one cannot reserve good reduction for all coefficients of all the iterated branches. We first bound the number of possible initial expansions through any fixed relative order. Two actual visits will then force very high contact between two formal arcs for every subsequent time. The change of parameter needed to compare them can vary with time.

\subsection{Finiteness at each relative order}

Choose linear ambient coordinates $x,y_2,\ldots,y_d$ at $p$ on an affine embedding such that $\nu(x)=1$ for all $\nu\in W$ and every $(x,y_j)$ defines a finite germ to the plane. Indeed on a fixed smooth principalization of $\mathfrak m_p$ each centre is closed since $W$ has no divisorial point. The sets of semivaluations centred at individual closed points are open by testing their point ideals. Compactness gives finitely many centres. Choose $x$ a unit after removal of the maximal-ideal factor there. For each $y_j$ avoid the finitely many components of $x=0$ and choose a basis in the ambient linear space. Write
\[
 X_i(t)=x(\gamma_i(t)),\qquad r_i=\ord_t X_i,\qquad
 Y_{i,j}(t)=y_j(\gamma_i(t)).
\]
The orders of the latter are at least $r_i$. Using $X_i^{1/r_i}$ as a formal parameter gives Puiseux expansions $Y_{i,j}=\psi_{i,j}(X_i)$. We always include all conjugate choices of root.

\begin{lemma}\label{jets}
For each fixed integer $H\ge1$ only finitely many truncations through exponent $H$ occur among all $\psi_{i,j}$ and their conjugates.
\end{lemma}
\begin{proof}
Fix $y=y_j$. Put $A=\C[[x,y]]$, $B=\widehat{\cO}_{U,p}$. The normal domain $B$ is finite over $A$. Let $w_k$ be the extensions of plane ordinary order to $\Frac B$ in primitive scale, and $f_k$ their residue degrees. These divisorial valuations are realized over the point by resolving the normalized pullback of the plane blowup. Use the exceptional dual divisors of \Cref{angular}. On a common resolution $\pi$ the divisor $T_\pi=\sum_k f_k Z_\pi(w_k)$ pulls back unchanged on refinements. For each fixed $\nu\in W$ put $C=-Z_\pi(\nu)T_\pi>0$, independent of refinement. By infinite skewness we can take a refinement with
\[
                     -Z_\pi(\nu)^2>(H+2)C .
\]
Approximate $Z_\pi(\nu)$ by a relatively ample rational exceptional divisor preserving this strict inequality in the linear comparison against $Z_\pi(\nu)$ and $T_\pi$. A large divisible multiple is negative in coefficients and relatively generated. Its pushdown ideal $I$ is primary, and evaluating the generated sheaf gives
\[
                      \nu(I)>(H+2)\sum_k f_k w_k(I).
\]
Choose a general linear combination $a$ of generators realizing the minimum at all the $w_k$. Its norm $P$ to $\Frac A$ belongs to $A\cap aB$ by normality of $A$ and the characteristic polynomial. The discrete valuation norm formula gives $\ord_0 P=\sum_k f_k w_k(a)$. Thus $\nu(P)>(H+2)\ord_0P$. A sufficiently high polynomial truncation keeps this strict inequality, since $\nu(x),\nu(y)\ge1$. It holds in a weak neighbourhood, so finitely many nonzero polynomials suffice by compactness.

For such a polynomial put $m=\ord_0P>0$ and $Q(X,Z)=X^{-m}P(X,XZ)$. Its reduction at $X=0$ is nonzero of degree at most $m$ in $Z$. Factor over the Puiseux field. Indeed every finite extension of $\C((X))$ is totally ramified, and extracting a root of the unit in the expression for $X$ in a uniformizer gives such a field. The Gauss order of $Q$ is zero. At an integral $Z$ its order is therefore the sum of orders of differences from the integral roots, counted with multiplicity. The nonintegral roots contribute constants cancelled by the leading coefficient. There are at most $m$ integral roots by reduction. At $Z=\psi_{i,j}(X)/X$ for a polynomial chosen for $\nu_i$, the order exceeds $(H+1)m$. Some difference thus has order greater than $H$, determining the required truncation from a fixed root. This argument includes every conjugate, proving the lemma.
\end{proof}

\subsection{Good reduction on the whole open parameter ball}

The function $\nu\mapsto\nu(F^*\mathfrak m_p)$ is bounded on $W$. An infinite value would give a contracted branch, whose image is divisorial. By \eqref{super} choose a fixed integer $B_*$ with
\begin{equation}\label{ordersgrowth}
                        2\le r_{i+1}/r_i\le B_* .
\end{equation}
On substituting the Puiseux expansions into the regular expression $x\circ F$, its first exponent is $r_{i+1}/r_i$. Its first coefficient and exponent have finitely many possibilities by \Cref{jets} at any precision greater than $B_*$, since all coordinate orders in $X_i$ are at least one. The same finiteness holds for any specified finite truncations of a fixed finite set of regular functions.

Work over a finitely generated field enlarged once to contain the required finite coefficients and charts. Preserve integrality of the ambient coordinate expressions, invertibility of denominators and the initial normalization chart with its étale parameter. Preserve as units the initial leading coefficient of $X_0$, all possible nonzero first coefficients above, and all nonzero coefficients and differences needed in the chosen finite truncations. Exclude primes dividing $r_0$ or the numerators or denominators of the finitely many ratios in \eqref{ordersgrowth}. Then every $r_i$ is a local unit.

The power series $X_i,Y_{i,j}$ have integral coefficients by iteration of the fixed regular expressions with zero constant term. The leading coefficient of every $X_i$ is a unit by induction using the finite list of first terms of $x\circ F$ in $X_i$. In the completed algebraic closure of the local field each $\phi_i(t)=X_i(t)^{1/r_i}$ has integral series with unit linear term and integral inverse. Indeed extract a root of the leading unit and use the binomial expansion with $\ell$-integral exponent. Thus all expansions in the root parameters are integral on the open unit ball. The roots need not all lie in one finite extension. The identities may be transported by extending the embedding to the algebraic closure, since roots and inverse series are obtained algebraically coefficient by coefficient.

Write $v$ for the local additive valuation. For $0<|t|<1$ we have
\begin{align}
             v(X_i(t))&=r_i v(t),\label{radial}\\
 \min\{M,v(l(\gamma_i(t)))/v(X_i(t))\}
                    &=\min\{M,\nu_i(l)\}\label{jettest}
\end{align}
for every regular function $l$ and integer $M$ whose truncation through $M$ we have reserved. The first nonzero term through that order strictly dominates all later ones. If the truncation vanishes, both sides of \eqref{jettest} are $M$. Two visits along the initial branch give, for some $N>0$ and $0<|a|,|b|<1$,
\begin{equation}\label{twoarc}
                  \gamma_{i+N}(a)=\gamma_i(b)\qquad(i\ge0).
\end{equation}
In particular every reserved truncated test is periodic from the start with period $N$.

\subsection{Critical branches in the limit}

Let $W_\infty=\bigcap_k\overline{\{\nu_i:i\ge k\}}$. By compactness and continuity the action on it is onto. If it contains a branch of the critical locus, including contracted curves, it contains a periodic curve branch. To see this, a branch there cannot be contracted under any iterate, since a divisorial point would enter $W$. For an actual critical curve of positive limiting intersection, some step of the composite $F$ is ramified along a positive-intersection curve. Its forward curve images are finite by \Cref{critfinite}, and there are only finitely many branches at $p$ on each. For a zero curve take arbitrarily deep predecessors in $W_\infty$. Each is a branch of an actual inverse curve, since a nonzero algebraic equation vanishing identically pulls back to such an equation and no branch is contracted. Its limiting intersection is zero by \eqref{transferformula}. Finiteness in \Cref{zerofinite} gives periodicity.

If $W_\infty$ contains a periodic branch, let $\mathfrak p_j$ denote the finitely many kernels in its cycle in the complete local ring. All differ from the initial branch kernel $\mathfrak p_\gamma$ by nonperiodicity of the image curves. Take $u_j\in\mathfrak p_j\setminus\mathfrak p_\gamma$, $u=\prod u_j$ and an integer $M>\nu_0(u)$. Approximate $u$ modulo $\mathfrak m_p^M$ by an algebraic local function $l$. Its truncated test has value less than $M$ initially and $M$ on the entire cycle. Reserve this one test. If \eqref{twoarc} holds, take a subnet tending to the periodic branch and with one fixed index modulo $N$. For each forward shift the limit of the test is $M$. Periodicity of the sequence of tests now gives $M$ in every residue class, a contradiction.

Otherwise $W_\infty$ misses all critical branches. Delete a fixed prefix so that the new closure misses them, by compactness and the finite branch list. Replace $\gamma$ by the corresponding composite with the original parametrization. The visits shift by the same amount, and \eqref{twoarc} remains valid. All these choices, including whether to use a periodic branch, precede the place.

\subsection{Different changes of parameter at successive steps}

Combine the ambient coordinate expressions of $F$ and local defining equations of $U$ into a map $\mathcal F$ with source dimension $d$. Let $P_j$ be its maximal minors of size $d$. Where source and image are smooth their common vanishing detects rank less than two on the surface. The other positive-dimensional possibilities are contracted curves mapping to a singular point. Thus the common zero germ lies in the critical branches and isolated points. On the chosen closure there is a uniform integer bound
\[
                         \min_j\nu_i(P_j)\le D .
\]
Indeed a semivaluation annihilating every minor would have nonzero kernel, hence be one of the excluded curve branches. Compactness gives the bound. Choose $H>B_*+D+2$ once and reserve the coordinate truncations of \Cref{jets} through $H$, with their nonzero coefficient differences units.

Assume \eqref{twoarc}. By \eqref{radial}, $A=r_{i+N}/r_i=v(b)/v(a)$ is independent of $i$. It is a positive integer, since $A^k r_0=r_{kN}$ is integral for every $k$. Define
\[
    \zeta_i=\frac{\phi_i(b)}{\phi_{i+N}(a)^A}\in\mu_{r_i},\qquad
    s_i(t)=\phi_i^{-1}\big(\zeta_i\phi_{i+N}(t)^A\big).
\]
These are integral series of order $A$ with unit leading coefficients, and
\begin{equation}\label{samex}
           X_i(s_i(t))=X_{i+N}(t),\qquad s_i(a)=b .
\end{equation}
All leading coefficients have the same reduction by division of the last equality by $a^A$. Put
\[
   R_i=r_{i+N},\qquad
   M_i=\ord_t\big(\gamma_{i+N}(t)-\gamma_i(s_i(t))\big),
\]
taking the minimum of the coordinate orders. These contacts are finite since the image curves differ. In fact
\begin{equation}\label{highcontact}
                         M_i>H R_i .
\end{equation}
Use the common horizontal coordinate in \eqref{samex} and its root $\phi_{i+N}$. Since $r_i\mid r_{i+N}$, both series are ordinary integral series in this root, with $\zeta_i$ already included among the conjugate choices. If the truncations through $H$ differed, the first difference would have unit coefficient, so could not vanish at $t=a$ as required by \eqref{twoarc}.

We next estimate the effect of replacing $s_i$ by $s_{i+1}$. Applying $x\circ F$ to the two arcs gives
\[
             \ord_t\big(X_{i+1}(s_{i+1})-X_{i+1}(s_i)\big)\ge M_i>R_{i+1}.
\]
Thus the leading coefficients of $s_i,s_{i+1}$ have ratio an $r_{i+1}$th root of unity reducing to one. Since $\ell\nmid r_{i+1}$, they are equal. Hence $L_i=\ord_t(s_{i+1}-s_i)-A>0$, possibly infinite. For finite $L_i$ the horizontal difference just displayed has order exactly $R_{i+1}+L_i$, by expanding the first nonzero power in characteristic zero. Thus $L_i\ge M_i-R_{i+1}$. For the contact $M_i'$ using $s_{i+1}$ instead of $s_i$ on the input we get
\[
       M_i-B_*R_i\le M_i'=\min(M_i,R_i+L_i)\le M_i .
\]
Indeed the parameter change alters every coordinate in order at least $R_i+L_i$ and the horizontal one in exactly that order when finite. The old horizontal difference was zero, so even equal minima cannot cancel in all coordinates.

Choose a square submatrix of the differential of $\mathcal F$ along the first arc with determinant order at most $DR_i$. The adjugate identity bounds the order of its action on the difference vector by $M_i'+DR_i$. The Taylor remainder has order at least $2M_i'$, strictly higher by \eqref{highcontact}. The defining equations vanish on both arcs, so the upper bound must be realized by an output coordinate of $F$. Consequently
\[
                     M_{i+1}\le M_i'+DR_i\le M_i+DR_i .
\]
Since $R_{i+1}\ge2R_i$, we obtain $M_n/R_n\le M_0/R_n+D$, contradicting \eqref{highcontact} for large $n$. This proves \Cref{twovisits}. In particular the comparison used no bound on the multiplicities of the image branches and reserved no coefficients beyond one fixed precision.

%% file: sections/assembly.tex
\section{One place for the whole orbit}\label{assembly}

We finish the proof of \Cref{Dmain}. We are in \eqref{remaining}, under the assumption of a recurrent curve $C$ for a dense orbit. The local results give exclusions for particular algebraic points. We explain why determining the relevant points and branches requires only finite data before choosing the place.

\subsection{Curves and points to retain}

Let $N$ be the union of the actual zero curves of \Cref{zerofinite}, and $J$ the union of the curves of positive limiting intersection contracted in one step. Let $T^+$ consist of the image points of $J$ and all their successors. By \Cref{pointtable} it is a finite forward invariant subset of $T$. If necessary replace $C$ by a sufficiently late forward image so it is not a component of $N$. Its forward images are distinct recurrent curves. As in \Cref{noR} let $Q$ be the finite set of points with no finite surjective germ from a smooth surface. Then
\begin{equation}\label{firstentry}
                   f^{-1}(N\cup Q)\subseteq N\cup Q\cup J .
\end{equation}
Indeed every contracted curve is already listed on the right. Elsewhere we have a finite local germ. For $Q$ use composition, and above a zero curve take a curve predecessor through the chosen point by going down and apply \eqref{transferformula}. In particular, simply removing $N$ need not give an invariant open set.

Let $B$ be the reduced union of forward curve images, starting at step one, of positive ramification curves that never contract. It has finitely many components by \Cref{critfinite} and forward invariant. Let $P_0$ be the union of $J$, the positive ramification curves that eventually contract and all their images before contraction. Each component of $P_0$ enters $T^+$ after a fixed number of steps by positivity along its orbit. Define
\[
              \Sigma=\Sing U\cup\Sing B .
\]
Among periodic components of $B$, let $D$ be the union of the cycles containing a divisorial ramification curve, and $A$ the remaining cycles. The restriction degrees on the complete normalizations for a common return on $D$ exceed one by \Cref{critfinite}. For a common multiple $l$ of the cycle lengths,
\begin{equation}\label{expandD}
                        (f^l)^*D\ge 2D
\end{equation}
where both ends are smooth, by multiplication of the transverse indices. Empty lists are allowed.

Put $Z=N\cup Q\cup P_0$. On $U\setminus Z$ all germs are finite and all divisorial branch values from those germs lie in $B$. Indeed a ramification curve through such a point is positive and never contracts. We have
\begin{equation}\label{sigmaprop}
 f(\Sigma\setminus Z)\subseteq\Sigma,\qquad
 f((A\cap R_f)\setminus Z)\subseteq\Sigma ,
\end{equation}
where $R_f$ denotes the divisorial ramification support on the quasi-finite locus, with closure understood. If the image lies outside $\Sigma$, it is smooth with at most one smooth branch of $B$. By purity or the single-axis calculation of \Cref{finite} the source is smooth and there is at most one smooth inverse branch of $B$. Any branch of $B$ at the source must be in this inverse branch by forward invariance. If the point is on $A$ and ramified, that unique branch would be both a component of $A$ and ramified, a contradiction. These statements impose no condition at points of $Z$.

\subsection{Preparations before reduction}

Move the initial point to a point outside $N\cup Q$ by density. Keep the finite lists just obtained, with all incidences, nonincidences, inclusions and required point separations. In particular a listed point off $C$ must stay off it. In particular keep the distinct points of $T^+\cup(C\cap(N\cup D))$ separate, and the distinct points of $\Sigma\cup f(\Sigma)$ separate. The intersections listed are finite since $C$ is not a component of $N$ and is not periodic. Prepare the following periodic points, including their cycles.

\begin{enumerate}
\item For each periodic $p\in T^+$, take a return power. For nonfinite germs use \Cref{nonfinite} in the form of \eqref{gapcb} and choose the power for \eqref{super}. For each branch of $C$ at $p$ decide geometrically whether the orbit closure of its semivaluation contains the attracting prime. In that case reserve the finite chart data or one wandering starting centre of \Cref{touch}. Otherwise reserve the finite truncations of \Cref{twovisits}. The alignment of a contracted curve with any chosen return phase is part of \Cref{nonfinite}.
\item For a finite germ at such a point $p$, an isomorphism needs only the tangent calculation of \Cref{interpolate}. In degree greater than one without divisorial ramification, $\tau(p)>0$ gives case (ii) of \Cref{extract}. In the ramified case there is a finite forward invariant boundary of branch values. To verify this, any actual zero curve through $p$ has arbitrarily deep inverse curve branches through $p$ for the finite return germ. They belong to actual algebraic inverse curves, all zero by \eqref{transferformula}. By finiteness of $N$ the original curve is periodic under the return. A positive ramification curve of the return through $p$ cannot contract under any iterate of that return by local finiteness. Along the constituent steps some positive curve is ramified, hence the forward curve list is finite by \Cref{critfinite}. Each listed algebraic curve has finitely many branches at $p$. Taking the resulting branch images gives case (i) of \Cref{extract}. This local use of zero curves needs no lower bound on their restriction degrees.
\item Among periodic points of $\Sigma$ and of $C\cap D$, also prepare those whose cycles avoid $Z$. At these points the return germs are finite, with all branch values in the invariant germ of $B$ by composition along the cycle. In the absence of divisorial ramification they are isomorphisms by the punctured-cover argument of \Cref{noR} since they avoid $Q$. Otherwise use case (i) of \Cref{extract}.
\item In each finite construction retain the whole modification over the centre and, when exceptional curves occur, the periodic points among their intersections with the strict transform of the target, together with their cycles. Retain the required log canonical charts and powers of \Cref{finitereturn}, including the projection of each contracting axis into its algebraic curve.
\end{enumerate}

This list is finite, as summarized in \Cref{choiceorder}. Deciding which of finitely many specified points are periodic here means taking the corresponding subsets, with no algorithm required. Put all data over one finitely generated field. Spread the initial avoidance, \eqref{firstentry}, the eventual inclusions for $P_0$, the forward point and curve relations, \eqref{expandD} as an ideal inclusion on the indicated smooth open, and \eqref{sigmaprop}. Keep smoothness and étaleness where invoked, and all the good reduction requirements of the local arguments. These are finitely many algebraic conditions on finite type models. For a fibre or a chart cover the assertion that no point is missed spreads by constructibility after shrinking the parameter base. Choose one embedding and place as in \Cref{returns,exceptional}, applying auxiliary avoidance only on the finitely many projective curves $E$ with their chosen wandering points. Neither a time period of the reduced orbit nor an infinite chain of inverse points on $U$ is specified in this choice.

\subsection{A residue orbit entering the contraction table}

If the residue orbit ever enters $\overline{N\cup Q}$, its first entry must be preceded by a point of $\bar J$ by \eqref{firstentry} and initial avoidance. It therefore enters $\overline{T^+}$. The same conclusion follows from any visit to $\bar P_0$. Here bars denote reduction. We first treat all residue orbits entering $\overline{T^+}$. Their eventual cycle is the reduction of an actual cycle there. Fix a phase retaining infinitely many visits, with algebraic point $p$ on that cycle, and refine the class as necessary for the chosen return power.

For a nonfinite germ, \eqref{super} doubles the positive maximal-ideal order at each step. The actual orbit in this class tends to $p$. On the normalization of $C$ a subsequence thus approaches a branch at $p$. This is excluded by \Cref{touch,twovisits}. For an isomorphism use \Cref{interpolate}. For every other finite return with extraction, \Cref{finitereturn} forces convergence and excludes the visits. Without extraction the only remaining possibility is accumulation on a projected contracting axis. The corresponding periodic algebraic curve has transverse ramification under a return. Its cycle either has zero intersection throughout or is positive throughout by \eqref{transferformula}. It therefore belongs to $N$ or $D$. An accumulation point of the visits belongs to $C\cap(N\cup D)$ and reduces to $\bar p$. Separation of that table from distinct points of $T^+$ makes the limit $p$ itself. This contradicts \Cref{lcpoint}.

\subsection{A residue orbit avoiding the excluded locus}

It suffices to consider residue orbits always avoiding $\bar Z$. If the eventual cycle misses $\bar\Sigma$ and the ramification support, \Cref{interpolate} applies. If it misses $\bar\Sigma$ but meets ramification, it enters $\bar B$ and then $\bar A\cup\bar D$. A cycle meeting $\bar A$ stays in $\bar A$, impossible by \eqref{sigmaprop} at the ramified step. Thus the whole cycle lies on $\bar D$. Applying \eqref{expandD} in the smooth charts gives growth by at least two of the positive order along $D$ every $l$ steps. Hence all accumulation points are on $D$.

If the residue cycle meets $\bar\Sigma$, \eqref{sigmaprop} and separation of $\Sigma\cup f(\Sigma)$ show it is the reduction of an actual algebraic cycle. That cycle avoids $Z$. Fix a visit phase and its prepared return power. Local isomorphisms are excluded by interpolation. In the remaining cases \Cref{finitereturn} either gives the contradiction at the periodic point or puts every accumulation point of this class on a periodic curve with transverse ramification. Since the algebraic cycle avoids $N$, this curve lies in $D$.

In either remaining situation take a further class for $F=f^h$ with $l\mid h$ retaining infinitely many visits and let $q_0\in C\cap D$ be a limit of them. If periodic, its cycle avoids $Z$ since its reductions do, so it was prepared. Pass to its return class and use \Cref{interpolate,finitereturn}. A strictly preperiodic accumulation point was excluded at the start of \Cref{returns}.

Finally suppose $q_0$ wanders. Take compatible limits $z_j$ for this time step with centres $q_j$ on $D$ and $F^j q_j=q_0$. Their intermediate forward images all avoid $Z$ since their reductions do, and are all wandering. None belongs to $\Sigma$, by \eqref{sigmaprop} and finiteness of $\Sigma$. This assertion in characteristic zero does not require their reductions to avoid $\bar\Sigma$. Each $z_j$ is algebraic over the common field, since its centre is in the finite intersection of its recurrent curve with $D$. Take $r_j$ to be the order on the branch of the local equation of $D$ in the smooth surface. Then \eqref{expandD} gives \eqref{branchineq}. The restriction degrees on $D$ exceed one, so \Cref{limitdegree} forces $q_0$ to be periodic after all. This contradiction completes the proof of \Cref{Dmain}.

%% file: sections/conclusion.tex
\section{Conclusion and remaining questions}\label{end}

\surfaceDML*

\begin{proof}
Use the tail-closure and normalization argument of \Cref{strategy}. In dimension two a proper closed target on the normal integral surface would have to contain a recurrent curve to account for infinitely many visits of a dense orbit. The projective case is excluded by \Cref{A}. With a nonconstant function use \Cref{C} or apply \Cref{B} to the two-dimensional affinization. The remaining surface is covered by \Cref{Dmain}. In dimension at most one a proper closed subset of an integral component is finite. Restoring the finitely many initial times and undoing the finite changes of time classes gives \eqref{times}.
\end{proof}

\paragraph{Dependence on curve estimates.}
The projective proof uses the unmarked bound \boundG\ on tuple surfaces and in the multisection tests. The proofs for affine surfaces and surfaces with a nonconstant function need only the multiplicative multisection test, for which \boundG, \boundL\ and \radicalD\ give alternatives. In the general case the additional estimate is \eqref{canineq} on fixed smooth models, including resolutions of ordered tuples. Here bounded genus and bounded degree of a map to the line are available at every fixed depth. A direct intersection-theoretic proof for these particular sequences would be of interest.

\paragraph{Regularity and effective bounds.}
The argument uses regularity on the given open surface both to propagate integral points at a single place and to prevent an interior point from having a curve as its next image. The latter fact enters the count of positive predecessors even when the chosen lift has indeterminacy. General rational self-maps with well-defined individual orbits remain outside the statement. The proof also gives no bound for the last isolated visit. Among other noneffective steps, the choice of local data distinguishes periodic from wandering branches and uses compactness of spaces of valuations. Quantitative versions of these steps would be needed for an algorithm based on this approach.

%% file: sections/incidence.tex
\section{Bounded degree and the incidence correspondence}\label{inc}

We prove \Cref{bounded}. We adapt Xie's argument \cite[\S8]{XiePlane} to a surface of arbitrary irregularity and include the birational case. Take a smooth projective model $X$ containing the smooth locus of $U$, resolving the interior singularities. Write $F:X\dashrightarrow X$ for the induced map. Every fixed iterate is defined along the sufficiently late orbit, since all the points of a tail avoid the finitely many interior singularities.

\paragraph{The class of the condition of passing through a point.}
Assume the degrees are bounded for a very ample $H$. There are finitely many numerical classes, by testing against ample $mH\pm D_i$ for divisors spanning the numerical space. Thus Riemann--Roch gives finitely many Hilbert polynomials. Effective Cartier divisors in each Hilbert scheme form an open subscheme \cite[Theorem 3.7]{Kleiman} which here is also closed. Over a discrete valuation ring the horizontal closure of a generic divisor in the smooth relative surface is Cartier by regularity, contains no special fibre and restricts to a Cartier divisor there. Its flatness and separatedness of the Hilbert scheme identify every such limit. The curve criterion gives closedness.

On any integral projective parameter subvariety $Y$ write $\ell_Y$ for the numerical class of the universal divisor restricted to $\{z\}\times Y$ as a line bundle. It is independent of $z\in X$ by algebraic equivalence. It is ample. Indeed the members of any positive-dimensional integral closed $V\subset Y$ cover $X$, since supports in a finite union of curves would allow only finitely many multiplicity vectors. For general $z$, passage through $z$ cuts out a nonempty proper effective Cartier divisor on $V$. Induction on dimension gives $\ell_Y^{\dim V}\cdot V>0$, so Nakai--Moishezon applies. We use the same class on the normalization by pullback.

\paragraph{Norm of a divisor.}
Resolve the graph by $p,q:\Gamma\to X$ with $p$ birational and $q=Fp$. On the normalization of $Y$ there is a morphism to the divisor scheme with value
\[
                          N(D)=q_*p^*D .
\]
To see this first resolve the parameter space. Over the smooth parameter space pull the universal divisor back by $p$ and push its cycle forward by $q$, taking products with the parameter space. The result is Cartier on the smooth product, and its support on any fibre is contained in $q(p^{-1}|D|)$, of dimension at most one. It is therefore a relative effective divisor. Its fibre multiplicities can be tested off finitely many points of $X$ where $q$ is finite flat (remove the images of contracted curves and use flatness over a regular surface). There the norm is the determinant of multiplication by a local equation, which commutes with base change and counts the pushforward multiplicity by length over a discrete valuation ring. This proves the formula on every fibre. The morphism descends to the normalization since it is constant on resolution fibres, by taking the image graph and using finiteness and normality.

Over general $z$, the norm equation is the product of evaluations at the $\delta$ inverse points. Hence $N^*\ell\equiv\delta\ell_Y$, with $\ell$ the passage class on the image. In particular $N$ is finite onto its image. The morphism $i_{c,D_0}:D\mapsto cD+D_0$ for $c>0$ and fixed effective $D_0$ is injective on geometric points, finite onto its image and pulls the class back to $c\ell_Y$.

\paragraph{An invariant family.}
Take the stabilized closure of the tail of the curve parameters and its components of maximal dimension $r\ge1$. Their general members are geometrically integral by openness. On the given sequence,
\[
               N(C_j)=k_j C_{j-1}+D_0,
\]
where the additional divisors have support in the finitely many images of exceptional divisors of $p$ and bounded degrees by numerical finiteness. Thus there are only finitely many choices. By irreducibility and preservation of dimension, the norm image of each maximal component equals $i_{c,D_0}(Y')$ for another maximal component $Y'$. The general moving prime is distinct from all fixed components, so this assignment is unique and agrees generically with strict image. Every maximal component is reached, since shifting the sequence preserves its tail closure and lower-dimensional images cannot account for a dense subset of one. The assignments form a permutation. In characteristic zero $Y'^\nu$ normalizes $i_{c,D_0}(Y')$, so the induced maps between normalizations are finite morphisms.

Around a cycle of length $h$ obtain a normal projective $Y$, a finite surjection $T:Y\to Y$, and $G=F^h$. A general member $C_y$ maps with degree $c$ to $C_{Ty}$, where $c$ is the product of the step degrees. With $D=\delta^h$,
\[
                 T^*\ell_Y\equiv(D/c)\ell_Y,\qquad
                 \deg T=(D/c)^r .
\]
For $D=1$ the map $T$ is an automorphism. For $D>c$ a general point of a general member has at least $c\deg T$ inverse points, because the finitely many inverse members are distinct and their pairwise intersections can be avoided. Thus $r=1$. If $D=c>1$ and $r>1$, fix $l$ with $D^l$ greater than the self-intersection of the member class. Through a general point take two distinct general members. This is possible since the incidence has dimension $r+1$, dominates $X$, and the bad parameters have incidence of dimension at most $r$. We may also avoid on each member the finitely many bad points for the degree-$D^l$ map from its unique inverse member under $T^l$, by the same dimension count. The good condition is constructible by projecting the incidence with $D^l$ distinct predecessors, so the complement has dimension at most $r$. Both inverse members would contain all $D^l$ distinct inverse points, contradicting their intersection number.

\paragraph{The actual orbit.}
The reduced incidence $\mathcal I=\{(z,y):z\in C_y\}$ is irreducible. It is cut out by a Cartier equation with one-dimensional fibres over $Y$, and the general member is integral. The pair $(G,T)$ preserves incidence wherever $G$ is defined, by closure. Put $S_z=\{y:z\in C_y\}$. Exclude the finite common base locus (intersect two distinct integral members), require $G$ defined and $Gz$ outside the same base locus. On this open set we claim
\[
                              T(S_z)=S_{Gz}.
\]
For $D=1$ this holds generically by the birational inverse on incidence, since $T$ is invertible and $G$ birational. For $D>1$ we have $r=1$. For general $(Gz,y')$ on incidence all $D$ preimages of $Gz$ lie on inverse members since $c\deg T=D$ and the earlier point count is exact. This gives the claim generically, including all members over a general $z$, since the incidence over $X$ is generically finite. To extend it, the image under $(z,y)\mapsto(z,Ty)$ is closed over the specified open set. The target incidence $Gz\in C_{y'}$ is a Cartier equation with all fibres of dimension $r-1$ over $z$. Every component therefore dominates that open set, proving equality throughout.

Choose a member of the original sequence on this component and one representing parameter $y$. In a residue class modulo $h$ retaining infinitely many visits start at a sufficiently late point $z$ to avoid the finite exceptions forever. Then $y\in T^n(S_z)$ infinitely often. For $r=1$, $S_z$ is finite and one starting parameter returns to $y$ infinitely often, hence periodically after the first such visit. Otherwise $T$ is invertible and Bell--Ghioca--Tucker applied to $T^{-1}$ and $S_z$ gives a whole progression. Both alternatives put an arithmetic subsequence in one curve, contrary to density.

%% file: sections/angular.tex
\section{Angular estimates for germs contracting a curve}\label{angular}

We give details of the metric input to \Cref{supportsec}. We use the resolution and semivaluation theory of Gignac--Ruggiero \cite[\S\S1--2, Propositions 4.3 and 4.4]{GR}. In particular, in the weak topology, the space of normalized semivaluations is the inverse limit of the compact dual graphs on good resolutions principalizing the maximal ideal \cite[Proposition 2.26 and Theorem 2.27]{GR}. A graph is embedded by the monomial valuations. We take enough subdivisions to distinguish multiple edges. The maps $r_\pi$ to these graphs retain the exceptional trace and are retractions. We include the metric argument to specify precisely where a limiting intersection is needed.

\subsection{From ideals to angular distance}

For a semivaluation $a$ let $Z_\pi(a)$ be the exceptional divisor with $Z_\pi(a)\cdot D=a(D)$ for every exceptional divisor, with the sign of the intersection form. Write
\[
 k(a,b)=\lim_\pi -Z_\pi(a)Z_\pi(b),\qquad
 \alpha(a)=k(a,a),\qquad
 \rho(a,b)=\log\frac{\alpha(a)\alpha(b)}{k(a,b)^2}.
\]
The last expression is used for finite skewness $\alpha$. The pairings increase under refinement by nonnegative multiplicity products and stabilize for distinct normalized points once centres separate \cite[Proposition 2.13]{GR}. Distinct points separate by resolving ideals on which their normalized values differ and then subdividing. All the pairings are positive by connectedness and negative definiteness. For a divisorial point the dual divisor pulls back unchanged once the prime is realized.

We need
\begin{equation}\label{threepoints}
                \alpha(a)k(b,z)\ge k(a,b)k(a,z).
\end{equation}
For $a$ divisorial take a model realizing its vertex $i$. With $M$ the exceptional matrix and $\Gamma=-M^{-1}$,
\[
               \Gamma_{jl}-\Gamma_{ji}\Gamma_{il}/\Gamma_{ii}\ge0 .
\]
Indeed the Schur complement outside $i$ is the inverse of the corresponding principal submatrix of $-M$, with nonnegative entries. Sum against the nonnegative evaluation coordinates of $b,z$ and refine. For general $a$ of finite skewness we may suppose $a$ distinct from $b,z$. On a high graph put $p=r_\pi a$. Then
\[
        -Z_\pi(a)^2\le\alpha(p)\le\alpha(a),\qquad k(a,p)=\alpha(p).
\]
At a vertex this follows by pullback. For rational edge weights blow up crossings by the Euclidean algorithm until the projected point is divisorial, with the same exceptional trace as $a$ there. Irrational weights determine the valuation uniquely by the least monomial. Thus $\alpha(p)\to\alpha(a)$. Approximate $p$ on the graph by rational edge weights. The intersection values are continuous there by the edge formula \cite[Corollary 2.18]{GR}. Cross terms with already separated centres stay fixed. This proves \eqref{threepoints} by passage to the limit. Cases of coincident finite points follow directly. This gives the triangle inequality, and equality in Cauchy--Schwarz for the negative exceptional form gives separation since normalization fixes the scale and traces determine semivaluations. The graph approximations also show that divisorial points are dense for $\rho$ among points of finite skewness.

For distinct normalized $a,b$,
\begin{equation}\label{idealratio}
                \sup_I\frac{a(I)}{b(I)}
                            =\frac{\alpha(a)}{k(a,b)}
\end{equation}
over maximal-ideal-primary ideals, including the infinite value when $\alpha(a)=\infty$. On principalizing $I$ write $I\cO_\pi=\cO_\pi(D)$ with $D$ relatively nef, hence a nonnegative combination of the dual exceptional basis. Apply \eqref{threepoints} with $z$ each corresponding vertex. Pairings with these vertices are already exact on the model. This gives the upper bound. For the reverse inequality approximate $Z_\pi(a)$ by relatively ample rational exceptional divisors (perturb by one with all exceptional intersections positive). A sufficiently divisible multiple is relatively generated and its coefficients are negative by matrix inversion. It gives a primary ideal by pushdown. The ratios approach $-Z_\pi(a)^2/k(a,b)$ on models separating the centres. Now refine.

This proves the ratio formula of \cite[Proposition 2.19]{GR} in the form needed here. Replacing the numerator on the right by the square on a fixed resolution can give too small a bound. For instance blow up the plane origin and then the direction $y=0$. At the crossing write $x=uv$, $y=uv^2$. The old exceptional order $b$ has weights $(1,0)$ and take $a$ of weights $(1/2,1/2)$. The ideal $(x^2,y)$ is principalized with ratio $3/2$, whereas the matrix $\Gamma$ has rows $(1,1),(1,2)$, giving finite-model ratio $5/4$.

For finite skewness points the ratios in both directions lie between one and $\exp\rho(a,b)$, by testing the maximal ideal. This gives continuity of $\alpha$ and $k$ in the angular metric. For a curve order $u$, \eqref{threepoints} gives
\[
       k(a,b)/\alpha(a)\le k(b,u)/k(a,u)\le\alpha(b)/k(a,b),
\]
which gives the requisite mixed continuity. For a dominant germ $F$ put $G=F_\bullet$, $c(a)=a(F^*\mathfrak m)$. This is positive and finite on finite skewness points, since a nonzero kernel would be a curve end of infinite skewness. Ratios for pullbacks of primary ideals are bounded by \eqref{idealratio} by adding high powers of the source maximal ideal and taking limits. Compare first with a divisorial point, whose image is divisorial, to get finiteness of the image skewness. Comparing in both directions and multiplying cancels $c(a),c(b)$ and shows that $G$ is nonexpanding.

\subsection{A strict inequality and compatible fixed points}

Suppose $F$ contracts a curve branch $C$ to the centre. Let $u$ be its unnormalized intersection order and $w$ the primitive divisorial image of the order along $C$. For distinct normalized divisorial $a,b$, realize $Ga,Gb,w$ on the target, resolve the graph realizing also $a,b$ on the source, and resolve $C$. For the resulting morphism $\psi$ write
\[
                   \psi^*(-Z(Ga))=P+H
\]
with $P$ point-exceptional and $H$ the remaining effective part. The strict branch $C'$ occurs with coefficient $h_C=c_{F,C} k(w,Ga)>0$. For each source exceptional component $D_i$,
\[
       u_i=-P D_i\ge H D_i\ge h_C C'D_i,
                 \qquad P=-\sum_i u_i Z(\ord_{D_i}),
\]
by the projection formula. Evaluation at $a,b$ gives $a(P)=c(a)\alpha(Ga)$ and $b(P)=c(b)k(Ga,Gb)$, reading the coefficients of the exceptional part. Summing \eqref{threepoints} for the $D_i$ and retaining the contribution of $C'$ yields
\begin{align*}
  \alpha(a)c(b)k(Ga,Gb)-k(a,b)c(a)\alpha(Ga)
   &\ge h_C\big(\alpha(a)k(b,u)-k(a,b)k(a,u)\big)\\
   &\ge0 .
\end{align*}
Here $C'D_i$ are the evaluation coordinates of $u$. Angular approximation extends the inequalities to all finite skewness points by the continuity just proved, including that of $c$ by the ideal comparison. Exchanging $a,b$, the two parentheses cannot both vanish, since this would give equality in Cauchy--Schwarz. Multiplication of the two comparisons gives $\rho(Ga,Gb)<\rho(a,b)$.

When $r_\pi a\ne r_\pi b$,
\begin{equation}\label{graphadd}
 \rho(a,b)=\rho(a,r_\pi a)+\rho(r_\pi a,r_\pi b)+\rho(r_\pi b,b).
\end{equation}
Indeed subdivide until the two projections have separate centres. The cross pairing then equals that of the projections and $k(a,r_\pi a)=\alpha(r_\pi a)$, as in \cite[Lemma 2.43]{GR}. Each retraction is therefore nonexpanding. On each compact graph $r_\pi G$ has a unique fixed point $p_\pi$, by minimizing displacement and using strict decrease. If $\pi'\ge\pi$, put $y=p_{\pi'}$ and $p=r_\pi y$. If $r_\pi Gp\ne p$, then $r_{\pi'}Gy=y$ gives
\[
         \rho(Gy,Gp)\ge\rho(Gy,p)+\rho(p,r_\pi Gp)>\rho(y,p),
\]
a contradiction. Thus $r_\pi y=p_\pi$. These compatible points give a semivaluation $\nu_*$, fixed since both $p_\pi$ and $Gp_\pi$ converge weakly to it and $G$ is continuous. This also proves uniqueness of a fixed point of finite skewness.

\begin{lemma}\label{attract}
For a germ contracting a curve, every finite skewness orbit converges weakly to $\nu_*$. If $\nu_*$ is not a graph point on any resolution, it has arbitrarily small forward invariant weak open neighbourhoods. If it is irrational monomial, one can take such neighbourhoods cut out by open intervals of weight ratios.
\end{lemma}
\begin{proof}
If $\nu_*$ lies on a graph, use any higher graph. For $x_i=G^i x$, $y_i=r_\pi x_i$, \eqref{graphadd} and nonexpansion give
\[
 \rho(\nu_*,x_i)-\rho(\nu_*,x_{i+1})
          \ge\rho(\nu_*,y_i)-\rho(\nu_*,Gy_i).
\]
The left side tends to zero. On the compact graph the right side is a continuous function of $y_i$, positive away from $\nu_*$. This gives convergence on each graph. At an irrational crossing the least-monomial calculation of \Cref{irr} applies to the local rational lift and chart generators. For every branch with ratio in a sufficiently small interval the image ratio is the same fractional linear function as on the edge. On the edge the projection of $G$ strictly decreases distance to the fixed point. The component containing it of a sufficiently small open angular ball in the edge therefore maps into itself by connectedness. Taking the inverse image under retraction gives the assertion.

Otherwise there are arbitrarily high free centres $q$ of $\nu_*$, by the Euclidean algorithm at crossings. Work on a model principalizing both $\mathfrak m$ and $F^*\mathfrak m$ with $q$ off the contracted strict branches. This is possible since a contracted end has divisorial image. Write $O$ for the weak open set centred at $q$, $p=r_\pi\nu_*$ for its attachment vertex, and $b=Gp$. We have $b\ne p$ since a fixed vertex would be fixed on every refinement. Also $r_\pi b=p$ and $b\in O$. Otherwise realize $b$ on a refinement also blowing up $q$. Its fixed graph point $y$ is in the direction of $q$, so $\rho(Gp,Gy)\ge\rho(b,y)=\rho(b,p)+\rho(p,y)$ by projection and separation of the two directions, impossible.

For $x\in O$ one has $x\ge p$ on local functions by factoring the unique exceptional component, and $c(x)=c(p)$ by principalization. Thus $Gx\ge b$ and \eqref{idealratio} gives $k(Gx,b)=\alpha(b)$, also for curve ends. Outside $O$ separation instead gives $k(Gx,b)=k(Gx,p)\le\alpha(p)<\alpha(b)$. Hence $GO\subset O$. If a finite skewness $x$ has $Gx\notin O$, distance to $b$ passes through $p$, so $\rho(p,Gx)\le\rho(p,x)-\rho(p,b)$. Every such orbit enters $O$ in finite time. These neighbourhoods shrink to the end by the inverse-limit description.
\end{proof}